%% file: countable_crystalline_measures_v3 2/main.tex
\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,0,175}
\definecolor{citegreen}{RGB}{0,115,0}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue,breaklinks]{hyperref}
\usepackage{url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}[introthm]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\NN}{\mathbb N}
\newcommand{\F}{\mathcal F}
\newcommand{\Sc}{\mathcal S}
\newcommand{\M}{\mathcal M}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\cc}{\mathfrak c}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\pfl}[1]{\lfloor #1\rfloor_{+}}
\newcommand{\lo}[1]{\pfl{(#1-4)/18}}
\newcommand{\Zak}{\mathcal Z}

\begin{document}

\title[Countable-dimensional spaces of Fourier quasicrystals]{Countably infinite-dimensional spaces of Fourier quasicrystals and crystalline measures}

\author{Jamie Martin}
\date{8 October 2026}


\begin{abstract}
Meyer asked what the dimension of the space of crystalline measures with support and
spectrum in a given locally finite set $\Lambda\subset\R$ can be. We construct a set
$\Lambda$ on which the Fourier quasicrystals with support and spectrum in $\Lambda$
form a space of countably infinite Hamel dimension: every such Fourier quasicrystal
is a finite combination of a fixed sequence, and the layers of fixed polynomial
growth are finite-dimensional, with unbounded dimensions. This determines the
Fourier quasicrystals on $\Lambda$, not all of its crystalline measures. The blocks
of the construction are Poisson formulas on zero sets of Lee--Yang exponential
polynomials, with masses that grow polynomially at near-crossings of their sheets;
every finite union of blocks is determined by a uniqueness theorem for measures on
cones and an algebraic splitting on $\mathbb P^1\times\mathbb P^1$, and the infinite
union by compactness. We also construct a symmetric locally finite set $\Lambda$ for
which the space $\M_\Lambda$ of all crystalline measures has dimension $\aleph_0$, with
finite-dimensional layers of fixed Hermite--Sobolev order. Its blocks use clusters
of atoms that imitate derivatives of Dirac masses, placed at random scales, and no
nonzero element is a Fourier quasicrystal. The existence of sets with each of these
two properties (for the second, without the symmetry) has been formalised and
machine-checked in Lean~4, as recorded in Palomar \cite{PalStr,Pal26}.
\end{abstract}

\maketitle

\input{sec1_intro}
\input{sec2_literature}
\input{sec3_prelim}
\input{sec8_fqcount}
\input{sec4_blocks}
\input{sec5_exhaustion}
\input{sec6_pairs}
\input{sec7_fq}
\input{sec9_questions}

\appendix
\input{appD_fq}
\input{appA_rapid}
\input{appB_lift}
\input{appC_sec5}

\input{appE_lean}

\section*{Provenance and use of AI tools}
The result on all crystalline measures (Theorem~\ref{thm:A}, Part~II) was obtained
by GPT-5.6 Sol, working in Codex, on 15 September 2026. It was found mostly
autonomously, using a custom auto-research harness that the author developed to make
autonomous discovery more efficient. The Lean formalisation of its existence
assertion (Theorem~\ref{thm:A}(i), without the symmetry of $\Lambda$) was updated five
days later, on 20 September 2026, and was submitted to Palomar on 30 September 2026
\cite{Pal26}. The results on Fourier quasicrystals (Part~I, the main result,
Section~\ref{sec:fqcount}) were obtained with
the same harness on 3 October 2026, and the formalisation of the existence statement
of Theorem~\ref{thm:D} was registered in Palomar on 8 October 2026 \cite{PalStr}.
The paper was written by Claude Opus 5.5.

The author is not a professional mathematician. The author has reviewed the paper
as carefully as possible but, as a non-specialist in this area, has limited
ability to check it beyond the verification tooling described in
Appendix~\ref{app:lean}. The author takes full responsibility for its content.

\input{refs}
\end{document}

%% file: countable_crystalline_measures_v3 2/sec1_intro.tex
\section{Introduction}\label{sec:intro}

\subsection{Fourier quasicrystals and Meyer's question}
The Poisson summation formula $\sum_{n\in\Z}\varphi(n)=\sum_{n\in\Z}\widehat\varphi(n)$
says that the Dirac comb $\delta_\Z=\sum_{n\in\Z}\delta_n$ is its own Fourier
transform. Following Meyer \cite{Mey16,Mey17a}, a \emph{crystalline measure} is a
locally finite complex Radon measure $\mu=\sum_\lambda c_\lambda\delta_\lambda$ on
$\R$ with locally finite support, which is a tempered distribution and whose
distributional Fourier transform $\widehat\mu$ is again a measure with locally
finite support. Each crystalline measure is a generalized Poisson summation
formula,
\begin{equation}\label{eq:summation}
 \mu(\widehat\varphi)=\sum_{s}\widehat\mu(\{s\})\,\varphi(s)\qquad(\varphi\in C_c^\infty(\R));
\end{equation}
the right-hand side is a finite sum, and the left-hand side is the distributional
pairing, equal to $\lim_{R\to\infty}\sum_\lambda\chi(\lambda/R)c_\lambda\widehat\varphi(\lambda)$
for any $\chi\in C_c^\infty$ equal to $1$ near $0$ (Lemma~\ref{lem:atomic}). Such
formulas go back to Kahane--Mandelbrojt \cite{KM58} and Guinand \cite{Gui59},
and were revived by the theory of mathematical quasicrystals
\cite{Lag00,BG13,Dys09} and by Meyer's work \cite{Mey16,Mey17a,Mey17b,Mey21,Mey22}.
Only $\mu$ itself is required to be tempered. If $|\mu|$ and $|\widehat\mu|$ are
also tempered, that is, if the total variations of $\mu$ and $\widehat\mu$ grow at
most polynomially, $\mu$ is a \emph{Fourier quasicrystal}
\cite{LO17,KS20,OU20b}; this is the class in which much of the theory takes place
\cite{LO17,KS20,OU20b,ACV24,Fav24a}, and every crystalline measure whose support
and spectrum are separated at a polynomial rate belongs to it \cite[Theorem~1]{Fav24a}.

For a locally finite set $\Lambda\subset\R$, let $\M_\Lambda$ be the space of
crystalline measures with support and spectrum ($=\supp\widehat\mu$) in
$\Lambda$, and $\M^{\mathrm{str}}_\Lambda\subseteq\M_\Lambda$ the subspace of Fourier
quasicrystals. Meyer asked: ``what is the dimension of $\M_\Lambda$?''
\cite[Section~6]{Mey17a}. Kulikov, Nazarov and Sodin \cite[Section~2.3]{KNS25}
consider the two-set version
\begin{equation}\label{eq:N}
 \Ncal(A,B)=\{\mu:\ \mu\text{ crystalline},\ \supp\mu\subseteq B,\ \supp\widehat\mu\subseteq A\},
\end{equation}
so that $\M_\Lambda=\Ncal(\Lambda,\Lambda)$; as they do, we put the spectrum
first. The known answers are small or very large. The integers carry one
crystalline measure up to scalars, $\M_\Z=\C\delta_\Z$; so does
$\{0\}\cup\{\pm\sqrt n:n\ge1\}$, by the interpolation theorem of Radchenko and
Viazovska \cite{RV19} (see \cite[Section~1]{LR21a}); for the shifted square roots
$\{\pm\sqrt{n+\theta}:n\ge0\}$, $0<\theta<1$, about which Meyer also asks
\cite[Section~6]{Mey17a}, the dimension is $2$, $1$ or $0$, according as
$\theta\le\frac18$, $\frac18<\theta\le\frac38$ or $\theta>\frac38$ \cite{PalSSR};
uniformly discrete supports and spectra allow only generalized Dirac combs
\cite{Cor89,LO13,LO15};
and Kulikov, Nazarov and Sodin proved that $\Ncal(\Lambda,M)$ is
finite-dimensional for their subcritical pairs and infinite-dimensional for
their supercritical pairs \cite[Section~2.3, Remark~7.5]{KNS25}. For the
supercritical pairs that are separated at a polynomial rate, these
infinite-dimensional spaces consist of Fourier quasicrystals by Favorov's theorem
(Section~\ref{sec:literature}).

\subsection{Three possible sizes}
``Infinite-dimensional'' hides two different possibilities. For Fourier
quasicrystals the natural grading is by growth. For an integer $N\ge0$ let the
\emph{strong layer} $X_N(\Lambda)$ consist of the $\mu\in\M_\Lambda$ with
\[
 \sum_{x\in\Lambda}\frac{|\mu(\{x\})|}{(1+|x|)^N}
 +\sum_{\xi\in\Lambda}\frac{|\widehat\mu(\{\xi\})|}{(1+|\xi|)^N}<\infty,
\]
so that $\M^{\mathrm{str}}_\Lambda=\bigcup_NX_N(\Lambda)$. The strong layers are Banach
spaces, and a classical argument of Mackey \cite{Mac45} shows
(Proposition~\ref{prop:strongtrichotomy}) that the Hamel dimension of
$\M^{\mathrm{str}}_\Lambda$ is
\begin{enumerate}[label=(\roman*)]
\item finite, if the dimensions of the $X_N(\Lambda)$ are bounded;
\item $\aleph_0$, if they are all finite but unbounded;
\item $\cc=2^{\aleph_0}$, if some $X_N(\Lambda)$ is infinite-dimensional.
\end{enumerate}
(Countable dimension does not mean countably many measures: the coefficients are
complex, so even a one-dimensional space has uncountably many elements. The
dimension counts linearly independent directions.) In case~(iii) one layer
contains infinitely many independent measures, and their convergent infinite
combinations produce continuum many. In case~(ii) every Fourier quasicrystal on
$\Lambda$ is a finite combination of a fixed sequence, each new member of which
grows faster than the previous ones. Constructing infinitely many Fourier
quasicrystals on one set cannot distinguish (ii) from (iii): one has to determine
\emph{all} of them. The question is whether case~(ii) occurs at all.

For the space $\M_\Lambda$ of all crystalline measures the same trichotomy holds with
the strong layers replaced by the layers of fixed Hermite order. Let
\[
 H_s=\Bigl\{\sum_{n\ge0}u_nh_n:\ \sum_{n\ge0}(n+1)^{2s}|u_n|^2<\infty\Bigr\}
 \qquad(s\in\R)
\]
be the Hermite--Sobolev scale built on the Hermite functions $h_n$, so that
$\Sc(\R)=\bigcap_pH_p$ and $\Sc'(\R)=\bigcup_pH_{-p}$ \cite{Sim71}. We say that a
tempered distribution has \emph{Hermite order at most $p$} if it lies in $H_{-p}$;
large Hermite order means large growth or low regularity. The layers
\[
 V_p(\Lambda)=\M_\Lambda\cap H_{-p},\qquad r_p(\Lambda)=\dim V_p(\Lambda),
\]
are closed subspaces of the Hilbert spaces $H_{-p}$, they exhaust $\M_\Lambda$, and
$\dim\M_\Lambda$ is finite, $\aleph_0$ or $\cc$ according as the $r_p$ are bounded,
finite and unbounded, or not all finite (Proposition~\ref{prop:trichotomy}). In
case~(ii) no series in the fixed sequence with infinitely many nonzero coefficients
converges in $\Sc'(\R)$ (Corollary~\ref{cor:nosums}).

\subsection{The main result}
\begin{introthm}\label{thm:D}
There exist a locally finite set $\Lambda\subset\R$, Fourier quasicrystals
$\nu_1,\nu_2,\dots$ with support and spectrum in $\Lambda$, and integers
$2\le s_1<s_2<\cdots$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every Fourier quasicrystal with support and spectrum in $\Lambda$ is a finite
      linear combination of the $\nu_k$, and the $\nu_k$ are linearly independent;
      in particular $\dim_\C\M^{\mathrm{str}}_\Lambda=\aleph_0$;
\item for every integer $N\ge0$,
      \[
       2\,\#\{i:\ s_i+3\le N\}\le\dim X_N(\Lambda)\le2\,\#\{i:\ s_i\le N\};
      \]
\item for every $i\ge1$, the measures $\nu_{2i-1}$ and $\nu_{2i}$ belong to
      $X_{s_i+3}(\Lambda)$ but not to $X_{s_i-1}(\Lambda)$.
\end{enumerate}
\end{introthm}

So case~(ii) occurs for Fourier quasicrystals: $\M^{\mathrm{str}}_\Lambda$ is a complete
space of summation formulas with polynomially growing masses that is
finite-dimensional at every fixed growth exponent and infinite-dimensional overall.
The existence assertion of part~(i) has been formalised in Lean~4
(Section~\ref{subsec:introlean}). Theorem~\ref{thm:D} determines
$\M^{\mathrm{str}}_\Lambda$, but not the space $\M_\Lambda$ of all crystalline measures on
$\Lambda$, which may be larger; we do not know whether $\M_\Lambda$ is also countably
infinite-dimensional (Question~\ref{q:both}).

\subsection{How measures imitate derivatives}\label{subsec:mechanism}
If derivatives of Dirac masses were allowed, case~(ii) would be easy. The
tempered distributions $T$ with $\supp T\subseteq\Z$ and $\supp\widehat T\subseteq\Z$
are the finite combinations of the $x^j\delta_\Z^{(k)}$, $j,k\ge0$
(Example~\ref{ex:Z}, a special case of a theorem of Lev and Reti
\cite[Theorem~1.1]{LR21b}); this space has countable dimension, and the
$k$-th derivatives enter at higher and higher order. A measure cannot
contain derivatives, and indeed $\M_\Z=\C\delta_\Z$.

The starting point of this paper is that clusters of atoms can imitate
derivatives. For $a\in\R$,
\begin{equation}\label{eq:toy}
 \frac{\delta_{a+\eps}-\delta_{a-\eps}}{2\eps}\ \longrightarrow\ -\delta_a'
 \qquad(\eps\to0)\quad\text{in }\Sc'(\R),
\end{equation}
since pairing with $\varphi$ gives the difference quotient
$(\varphi(a+\eps)-\varphi(a-\eps))/(2\eps)\to\varphi'(a)$. In the same way, $m+1$
atoms within distance $\eps$ of $a$, with masses of size $\eps^{-m}$ given by
divided differences, imitate $\delta_a^{(m)}$. Two features of \eqref{eq:toy}
matter below. The more atoms a cluster has, the higher the derivative it can
imitate, hence the higher the order. And the masses are large while the
distribution stays bounded: if the clusters tighten at a polynomial rate, the
masses grow polynomially and the measure can still be a Fourier quasicrystal; if
they tighten faster, the measure stays tempered but its total variation does not.
Meyer already observed, in a variant of Guinand's construction, that ``a
derivative of the Dirac mass at $\pm1/2$ peeps out from the Fourier transform''
\cite{Mey16}; Olevskii and Ulanovskii note that clustering zeros of exponential
polynomials produce derivatives and unbounded coefficients \cite{OU20a}.

Theorem~\ref{thm:D} is proved in Section~\ref{sec:fqcount}, with proofs of the
technical lemmas in Appendix~\ref{app:fq}. Its building blocks are Poisson formulas
on the zero sets of exponential polynomials, in the spirit of Kurasov and Sarnak
\cite{KS20} and Olevskii and Ulanovskii \cite{OU20a}. The atoms of a block lie on
$s$ sheets, the real zeros of
$\prod_{j\le s}p_{a_j}\bigl(e(x/\lambda),e(\beta x/\lambda-\frac14)\bigr)$, where
$p_a(z,w)=1-aw-z(w-a)$ is a Lee--Yang polynomial, $e(t)=e^{2\pi\ii t}$, the $a_j$ are
distinct numbers in $(0,1)$, and $\beta$ is a Liouville number. The sheets never
meet, but along a sequence of points they come within a distance of order
$|x|^{-1}$ of one another, and there the masses are of size $|x|^{s-1}$. These
clusters imitate derivatives at a polynomial rate, so the block measures are
Fourier quasicrystals whose growth exponent is determined by $s$ up to a bounded
error (Figure~\ref{fig:sheets}); the arithmetic of $\beta$ controls the
near-crossings from both sides. The blocks are placed at distinct prime scales and
overlaid with growing inner radii, a device of Kolountzakis \cite[Section~2]{Kol16},
so that the union stays locally finite. Infinitely many independent Fourier
quasicrystals give only a lower bound, and a union of sets may well support new
ones; the heart of the proof is to show that the union carries \emph{nothing else}.
Every finite union of blocks is determined completely, by a uniqueness theorem for
measures on cones at a scale whose square is a quadratic irrational and an algebraic
splitting of rational functions on $\mathbb P^1\times\mathbb P^1$, and the infinite
union is then handled by a compactness argument.

\input{fig_sheets}

\subsection{All crystalline measures}
None of the measures of Theorem~\ref{thm:D} needs masses that grow faster than a
polynomial. If arbitrary crystalline measures are allowed, the clusters can tighten
at any rate, and the countable case also occurs for the whole space $\M_\Lambda$, on
a set where every crystalline measure is determined.

\begin{introthm}\label{thm:A}
There exist a symmetric locally finite set $\Lambda\subset\R$ and nonzero
crystalline measures $\mu_1,\mu_2,\dots$ with support and spectrum in $\Lambda$
such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every $\mu\in\M_\Lambda$ is a finite linear combination of the $\mu_k$, and
      the $\mu_k$ are linearly independent; in particular $\dim_\C\M_\Lambda=\aleph_0$;
\item every layer $V_p(\Lambda)$ is finite-dimensional, and the dimensions grow
      linearly: for every integer $p\ge1$,
      \begin{equation}\label{eq:rankA}
       2\lo p\le r_p(\Lambda)\le 12p-2,
      \end{equation}
      where $\pfl x=\max\{0,\lfloor x\rfloor\}$;
\item the Hermite orders of the $\mu_k$ grow linearly: for every $i\ge1$, the
      measures $\mu_{2i-1}$ and $\mu_{2i}$ belong to $H_{-(18i+4)}$ but not to
      $H_{-i}$.
\end{enumerate}
\end{introthm}

No nonzero element of this space is a Fourier quasicrystal; in fact neither $\mu$ nor
$\widehat\mu$ is strongly tempered for any nonzero $\mu\in\M_\Lambda$
(Theorem~\ref{thm:nonstrong}). Single crystalline measures with this property were
constructed by Maz\'a\v{c}, Richard and Strungaru \cite[Theorem~4.11,
Remark~5.2]{MRS26}; here it holds for every element of an infinite-dimensional
space, as a consequence of the mechanism above: a cluster that imitates a derivative
of high Hermite order needs masses that are large compared with the distances
within the cluster. Theorems~\ref{thm:D} and~\ref{thm:A} thus show that the
countable case occurs both among Fourier quasicrystals and among crystalline
measures, on different sets, and in Theorem~\ref{thm:A} the whole space $\M_\Lambda$
is determined. The existence assertion of part~(i), without the symmetry of
$\Lambda$, has been formalised in Lean~4 (Section~\ref{subsec:introlean}). Adding the
point $0$ to $\Lambda$, as in Meyer's normalization, changes $\M_\Lambda$ by at most
two dimensions (Proposition~\ref{prop:covariance}).

The set $\Lambda$ of Theorem~\ref{thm:A} is a union of rescaled copies of
one-dimensional ``blocks'' (Figure~\ref{fig:overlay}), and $\mu_{2i-1},\mu_{2i}$ are
the two copies of the measure of the $i$-th block. In a block, the atoms
$n\pm\gamma_j$ have phases $\gamma_j\to\frac12$ at a doubly exponential rate, so that
near every half-integer the atoms of two adjacent cells form a cluster, and cells
farther out carry more atoms (Figure~\ref{fig:block}). We show that each block
carries exactly one crystalline measure up to scalars, that the speed of clustering
controls its Hermite order, and that the block can avoid an arbitrarily large
central interval (Section~\ref{sec:blocks}, with the proof of the main analytic
input in Appendix~\ref{app:rapid}). The blocks are again overlaid with growing inner
radii, and the exhaustion (Section~\ref{sec:exhaustion}) rests on a short
implication. If $T\in\M_\Lambda$ has Hermite order at most $p$, then its component on
each block has Hermite order at most a fixed multiple of $p$ (we obtain $6p$); since
the measure of the $i$-th block has Hermite order larger than $P_i$, this component
vanishes as soon as $P_i\ge6p$. As $P_i\to\infty$, only finitely many blocks
contribute at each order, while every block whose measure has Hermite order at most
$p$ does (this holds when $18P_i+4\le p$). The difficulty lies in the phrase ``the
component of $T$ on a block'': one has to show that restricting the spectrum of $T$
to one block gives a tempered distribution whose inverse Fourier transform lives on
the reciprocal block, with no additional distribution at the half-integer seams
where the atoms accumulate. Random scalings of the blocks, periodic annihilators and
the large gaps between the blocks are used for this. One feature of the
construction is forced: in any countably infinite-dimensional $\Ncal(A,B)$, the
elements of Hermite order at most $p$ are determined by their masses in a bounded
window, whose size tends to infinity with $p$ (Lemma~\ref{lem:window}), so new
elements must appear farther and farther out. What we do not supply, for
either theorem, is a general geometric characterization of the sets with
countably infinite-dimensional spaces (Question~\ref{q:geometry}).

\input{fig_block}
\input{fig_overlay}

The Hermite orders of the blocks can be prescribed, which gives any rate of growth
of the layer dimensions, and the construction has a natural consequence for pairs
of sets.

\begin{introthm}\label{thm:B}
For every nondecreasing unbounded $F:\NN\cup\{0\}\to\NN\cup\{0\}$ with $F(0)=0$
there is a symmetric locally finite $\Lambda$ with $\dim_\C\M_\Lambda=\aleph_0$ and
$F\bigl(\lo p\bigr)-1\le r_p(\Lambda)\le F(6p)$ for all $p\ge1$.
\end{introthm}

The same construction yields $\dim\M_\Lambda=\cc$ when the block orders stay
bounded (Corollary~\ref{cor:exhaust}). Together with $\M_{N^{-1}\Z}$, of
dimension $N^2$ (Example~\ref{ex:Z}), and the subsets considered below, the
dimensions $0$, $N^2$, every even integer, $\aleph_0$ and $\cc$ all occur for spaces
$\M_\Lambda$.

\begin{introcor}\label{thm:C}
There exist disjoint nonempty locally finite sets $A,B\subset\R$ with
$\dim_\C\Ncal(A,B)=\aleph_0$ and $\M_A=\M_B=\{0\}$. Moreover, for the set $\Lambda$
of Theorem~\ref{thm:A} and all $A',B'\subseteq\Lambda$, the space $\Ncal(A',B')$ is
spanned by the $\mu_k$ it contains, so every finite dimension and $\aleph_0$ occur
as $\dim\Ncal(A',B')$.
\end{introcor}

Taking products with the lattice $\Z^{d-1}$ gives the analogous sets in $\R^d$ for
every $d\ge2$, for Theorems~\ref{thm:D} and~\ref{thm:A} alike
(Proposition~\ref{prop:product}).

\subsection{Formal verification}\label{subsec:introlean}
The existence statements of Theorems~\ref{thm:D} and~\ref{thm:A} have been
formalised in Lean~4 with Mathlib and checked by Palomar, a public registry of machine-checked Lean results; each record
fixes a statement of record, a repository at a pinned commit, the toolchain and the
admitted axioms (\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}).
\begin{itemize}[leftmargin=2em]
\item \emph{Fourier quasicrystals} \cite{Mar26,PalStr}: there is a locally finite
$\Lambda$ with $\dim_\C\M^{\mathrm{str}}_\Lambda=\aleph_0$, with $\M^{\mathrm{str}}_\Lambda$
defined through the strong layers above and Mathlib's Fourier transform. This is the
existence assertion of Theorem~\ref{thm:D}(i). The formal witness is built from
blocks of the kind used in Section~\ref{sec:fqcount}, but with a different choice of
the primes, sheet numbers and parameters, and with radii selected by classical
choice; it is therefore not the set of Theorem~\ref{thm:fqcount}.
\item \emph{All crystalline measures} \cite{MS26,Pal26}: there is a locally finite
$\Lambda$ with $\dim_\C\M_\Lambda=\aleph_0$, every element of $\M_\Lambda$ being a unique
finite combination of a fixed sequence. This is the existence and finite-synthesis
assertion of Theorem~\ref{thm:A}(i), without the symmetry of $\Lambda$.
\end{itemize}
The explicit bounds in parts~(ii) and~(iii) of both theorems, the identification of
the bases, Theorems~\ref{thm:B} and~\ref{thm:nonstrong}, Corollary~\ref{thm:C}, and
Section~\ref{sec:pairs} are not part of either statement of record.
Appendix~\ref{app:lean} describes the two statements of record and indicates where
the main steps of the proofs are formalised.

\subsection{Organization}
The paper has two parts, which share the framework of Section~\ref{sec:prelim}:
the layers, and the trichotomies for Hermite layers and for strong layers.

\emph{Part~I, Fourier quasicrystals (Section~\ref{sec:fqcount} and
Appendix~\ref{app:fq}).} The logical chain is
\[
 \text{Lems.~\ref{lem:beta}--\ref{lem:fqparams}}\ \longrightarrow\
 \text{Prop.~\ref{prop:finiteunion}}\ \longrightarrow\
 \text{Cor.~\ref{cor:finitestrong}}\ \longrightarrow\
 \text{Thm.~\ref{thm:fqcount}}\ \longrightarrow\ \text{Thm.~\ref{thm:D}},
\]
where Proposition~\ref{prop:finiteunion} also uses the uniqueness theorem
Proposition~\ref{prop:noreturn} and the splitting Lemma~\ref{lem:splitting}; a more
detailed guide is given at the beginning of Section~\ref{sec:fqcount}.

\emph{Part~II, all crystalline measures (Sections~\ref{sec:blocks}--\ref{sec:fq}).}
Section~\ref{sec:blocks} constructs the blocks; its main analytic input,
Theorem~\ref{thm:rapid}, is proved in Appendix~\ref{app:rapid}.
Section~\ref{sec:exhaustion} proves Theorems~\ref{thm:A} and~\ref{thm:B}, with
technical lemmas in Appendices~\ref{app:lift} and~\ref{app:sec5}. The logical chain is
\[
 \text{Thm.~\ref{thm:rapid}}\ \longrightarrow\ \text{Prop.~\ref{prop:block}}
 \ \longrightarrow\ \text{Thm.~\ref{thm:exhaust}}\ \longrightarrow\
 \text{Cor.~\ref{cor:exhaust}}\ \longrightarrow\ \text{Thms.~\ref{thm:A}
 and~\ref{thm:B}}.
\]
Section~\ref{sec:pairs} derives Corollary~\ref{thm:C}, a reformulation in terms of
Schwartz space and the analogues in higher dimensions, and Section~\ref{sec:fq}
shows that no nonzero measure of Part~II is a Fourier quasicrystal.

Section~\ref{sec:literature} relates our results to the literature,
Section~\ref{sec:questions} collects open questions, and Appendix~\ref{app:lean}
describes the two formal developments.

%% file: countable_crystalline_measures_v3 2/fig_sheets.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.9]
 \begin{scope}
  \clip (-1.1,-1.6) rectangle (2.6,1.1);
  \draw[blue!70!black,thick] (-1.1,1.045) -- (2.6,-2.47);
  \draw[orange!85!black,thick] (-1.1,0.495) -- (2.6,-1.17);
  \draw[green!45!black,thick] (-1.1,0.132) -- (2.6,-0.312);
  \draw[gray!55!black] ({0.5-1.6/3.4},-1.6) -- ({0.5+1.1/3.4},1.1);
  \draw[gray!55!black] ({1.9-1.6/3.4},-1.6) -- ({1.9+1.1/3.4},1.1);
 \end{scope}
 \draw[->,gray] (-1.1,0) -- (2.7,0) node[right,font=\small,black]{$t$};
 \draw[->,gray] (0,-1.6) -- (0,1.2) node[above,font=\small,black]{$y$};
 \fill (0,0) circle (1.6pt);
 \node[font=\scriptsize,anchor=north east] at (-0.06,-0.06) {$(Z,W)=(1,1)$};
 \draw[dashed] (0,0) -- (0.460,-0.135);
 \node[font=\scriptsize] at (0.17,-0.15) {$\eta$};
 \foreach \p in {(0.391,-0.371),(0.442,-0.199),(0.483,-0.058)}
   \fill[red!80!black] \p circle (1.8pt);
 \foreach \p in {(1.485,-1.411),(1.678,-0.755),(1.835,-0.220)}
   \fill \p circle (1.8pt);
 \node[font=\scriptsize,anchor=east] at (-1.12,1.045) {$p_{a_1}=0$};
 \node[font=\scriptsize,anchor=east] at (-1.12,0.495) {$p_{a_2}=0$};
 \node[font=\scriptsize,anchor=east] at (-1.12,0.132) {$p_{a_3}=0$};
 \node[font=\scriptsize,anchor=south] at ({0.5+1.1/3.4},1.1) {$x\mapsto(Z(x),W(x))$};
 \node[font=\scriptsize,red!80!black,align=right,anchor=north east] (cl) at (-0.12,-0.6)
   {cluster of $s$ atoms within $O(\eta)$,\\ masses of size $\eta^{-(s-1)}$};
 \draw[->,red!80!black] (cl.east) -- (0.36,-0.40);
 \node[font=\scriptsize,align=left,anchor=west] at (2.0,-1.42)
   {separated atoms,\\ bounded masses};
\end{tikzpicture}
\caption{The mechanism of Theorem~\ref{thm:D} near the point $(Z,W)=(1,1)$, in the
coordinates $t=x/\lambda$ and $y=\beta x/\lambda-\frac14$ modulo $1$ (schematic,
$s=3$). All sheets $\{p_{a_j}=0\}$ pass through this point, with different slopes.
The real line is mapped to the line $x\mapsto(Z(x),W(x))$ of slope $\beta$, which
never meets the point but returns arbitrarily close to it. When it passes at
distance $\eta$, it crosses the $s$ sheets at $s$ atoms within distance $O(\eta)$ of
one another, and the masses, whose denominator $D_\beta P$ is of size $\eta^{s-1}$,
are of size $\eta^{-(s-1)}$. At these returns $\eta$ is of order $1/|x|$, from above
and from below, by the arithmetic of $\beta$ (Lemmas~\ref{lem:beta}
and~\ref{lem:sheets}).}\label{fig:sheets}
\end{figure}

%% file: countable_crystalline_measures_v3 2/fig_block.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.30cm,y=1cm]
 \fill[gray!15] (0,-0.02) rectangle (2.5,0.42);
 \node[font=\scriptsize] at (1.25,0.2) {no atoms};
 \draw[->] (0,0) -- (10.75,0) node[right,font=\small]{$x$};
 \foreach \n in {0,...,10} \draw (\n,0) -- (\n,-0.08) node[below,font=\scriptsize]{$\n$};
 \foreach \n in {3,...,10} {
   \foreach \b in {0.05,0.15,0.25,0.35,0.45} {
     \draw[line width=0.6pt] (\n-\b,0) -- (\n-\b,0.22);
     \draw[line width=0.6pt] (\n+\b,0) -- (\n+\b,0.22);
   }
 }
 \foreach \n in {6,...,10} {
   \pgfmathtruncatemacro{\J}{\n-5}
   \foreach \j in {1,...,\J} {
     \pgfmathsetmacro{\e}{0.035*0.5^(\j-1)}
     \draw[red!80!black,line width=0.6pt] (\n+0.5-\e,0) -- (\n+0.5-\e,0.36);
     \draw[red!80!black,line width=0.6pt] (\n-0.5+\e,0) -- (\n-0.5+\e,0.36);
   }
 }
 \draw[decorate,decoration={brace,amplitude=4pt}] (2.5,0.5) -- (10.5,0.5)
   node[pos=0.2,above=5pt,font=\scriptsize]{head atoms $n\pm\beta_j$ in all cells $|n|\ge R$};
 \draw[decorate,decoration={brace,amplitude=4pt},red!80!black] (5.5,1.45) -- (10.5,1.45)
   node[midway,above=5pt,font=\scriptsize]{tail atoms $n\pm\gamma_j$ in the cells $|n|\ge k+j$, piling up at the half-integers};
 \node[font=\small] at (-0.3,0.25) {(a)};
\end{tikzpicture}

\medskip
\begin{tikzpicture}[x=25cm,y=1cm]
 \draw[->] (9.22,0) -- (9.78,0) node[right,font=\small]{$x$};
 \draw[dashed,gray] (9.5,-0.15) -- (9.5,0.62);
 \node[below,font=\scriptsize] at (9.5,-0.12) {$n+\frac12$};
 \foreach \x/\l in {9.25/{n+\beta_3},9.35/{n+\beta_4},9.45/{n+\beta_5},9.55/{n+1-\beta_5},9.65/{n+1-\beta_4},9.75/{n+1-\beta_3}}
   {\draw[line width=0.8pt] (\x,0) -- (\x,0.3); \node[below,font=\scriptsize] at (\x,-0.05) {$\l$};}
 \foreach \j in {1,...,4} {
   \pgfmathsetmacro{\e}{0.035*0.5^(\j-1)}
   \draw[red!80!black,line width=0.8pt] (9.5-\e,0) -- (9.5-\e,0.45);
 }
 \foreach \j in {1,...,5} {
   \pgfmathsetmacro{\e}{0.035*0.5^(\j-1)}
   \draw[red!80!black,line width=0.8pt] (9.5+\e,0) -- (9.5+\e,0.45);
 }
 \node[font=\scriptsize,red!80!black,align=center] at (9.5,0.95)
   {$n+\gamma_j=n+\frac12-\eps_j$ and $n+1-\gamma_j=n+\frac12+\eps_j$};
 \node[font=\small] at (9.2,0.3) {(b)};
\end{tikzpicture}
\caption{One block $C(P,R)$ of Section~\ref{sec:blocks}, schematically, with
$R=3$, $k=2R-1=5$, and only $x\ge0$ shown (the set is symmetric). (a)~There are
no atoms in the central interval. The head phases $\beta_j=(2j-1)/(4k)$ occur in
all cells $|n|\ge R$; the tail phases $\gamma_j=\frac12-\eps_j$ occur in the cells
$|n|\ge k+j$, so that farther cells carry more of them. (b)~Near a half-integer
$n+\frac12$, the tail atoms of the two adjacent cells form a cluster that tightens
from both sides. The distances $\eps_j$ are greatly exaggerated: in the
construction they decrease doubly exponentially. Such clusters play the role of
the derivatives of a Dirac mass at $n+\frac12$ in the heuristic \eqref{eq:toy}.}
\label{fig:block}
\end{figure}

%% file: countable_crystalline_measures_v3 2/fig_overlay.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.5cm]
 \def\xmax{14.6}
 \draw[->] (0,0) -- (\xmax+0.4,0) node[right,font=\small]{$x$};
 \foreach \i/\a/\b/\y/\c in {1/1.3/0.8/8.6/blue!70!black, 2/3.3/2.1/6.6/orange!85!black, 3/7.6/4.7/4.6/green!50!black, 4/15.5/9.4/2.6/violet} {
   \pgfmathsetmacro{\ya}{\y+0.55}
   \pgfmathsetmacro{\yb}{\y-0.55}
   \ifdim \a pt < 14.6pt
     \draw[\c,line width=2.2pt] (\a,\ya) -- (\xmax,\ya);
     \foreach \t in {0,...,80} {\pgfmathsetmacro{\xx}{\a+\t*0.45/(\i^0.6)}
       \ifdim \xx pt < 14.6pt \draw[\c] (\xx,\ya-0.35) -- (\xx,\ya+0.35); \fi}
   \fi
   \draw[\c,line width=2.2pt] (\b,\yb) -- (\xmax,\yb);
   \foreach \t in {0,...,90} {\pgfmathsetmacro{\xx}{\b+\t*0.45/(\i^0.6)}
       \ifdim \xx pt < 14.6pt \draw[\c] (\xx,\yb-0.35) -- (\xx,\yb+0.35); \fi}
   \node[left,font=\scriptsize,\c] at (0,\ya) {$s_{\i}C_{\i}$};
   \node[left,font=\scriptsize,\c] at (0,\yb) {$C_{\i}/s_{\i}$};
   \node[right,font=\scriptsize,\c] at (\xmax+0.15,\y) {order $\approx P_{\i}$};
 }
 \draw[<->,gray] (-1.2,9.15) to[bend right=50] node[left,font=\scriptsize]{$\F$} (-1.2,8.05);
 \draw[violet,dotted,line width=0.8pt] (9.6,3.15) -- (\xmax,3.15);
 \node[font=\scriptsize,violet,fill=white,inner sep=1pt] at (12.1,3.15) {starts beyond the picture};
 \draw[dashed] (5.2,-0.2) -- (5.2,9.9);
 \node[font=\scriptsize,align=center,fill=white,inner sep=1pt] at (5.2,10.6) {a window $[-r,r]$ meets\\ finitely many blocks};
 \node[font=\scriptsize] at (7.3,-1.1) {$\Lambda$ is the union of all rows; the inner radii $R_1<R_2<R_3<\cdots$ grow rapidly};
\end{tikzpicture}
\caption{The set $\Lambda$ of Section~\ref{sec:exhaustion}, schematically
($x\ge0$ shown). The block $C_i=C(P_i,R_i)$ has inner radius about $R_i$ and
carries one crystalline measure, of Hermite order between $P_i$ and $18P_i+4$.
It is used twice, dilated by $s_i$ and by $1/s_i$, and the Fourier transform
exchanges the two copies: $\F e_{(i,+)}=\zeta_ie_{(i,-)}$. Because the inner radii
grow rapidly, every bounded window meets only finitely many blocks, so $\Lambda$
is locally finite. The main work (Section~\ref{sec:exhaustion}) is to show that
$\Lambda$ carries no crystalline measures other than finite combinations of the
block measures.}
\label{fig:overlay}
\end{figure}

%% file: countable_crystalline_measures_v3 2/sec2_literature.tex
\section{Relation to the literature}\label{sec:literature}

We discuss the literature under three headings: what was known about the
dimension of spaces of crystalline measures, why the restriction to measures is
essential, and what is new in the constructions. Work on strong temperedness and on
the classification of summation formulas is discussed in Section~\ref{sec:fq},
together with Theorem~\ref{thm:nonstrong}.

\subsection{What was known about dimensions}
Poisson-type summation formulas not coming from lattices go back to
Kahane--Mandelbrojt \cite{KM58} and Guinand \cite{Gui59}, and interest in them was
renewed by the theory of mathematical quasicrystals; see Lagarias \cite{Lag00},
Baake and Grimm \cite{BG13}, and Dyson's proposal to classify one-dimensional
quasicrystals \cite{Dys09}. Meyer \cite{Mey16,Mey17a} introduced crystalline
measures in the form used here, gave a new proof of Guinand's formula, and
constructed crystalline measures that are not generalized Dirac combs; see also
\cite{Mey21,Mey22,Mey23,Mey23b} and, for formulas involving $r_k(n)$, Lev and Reti
\cite{LR21a}. Further constructions use stable and Lee--Yang polynomials: Kurasov
and Sarnak \cite{KS20} found positive crystalline measures and Fourier
quasicrystals that are not generalized Dirac combs; Olevskii and Ulanovskii
characterized Fourier quasicrystals with unit masses \cite{OU20b} and showed that
pairs of exponential polynomials generate Poisson-type formulas \cite{OU20a}; and
Alon, Cohen and Vinzant \cite{ACV24} completed the description of Fourier
quasicrystals with positive integer masses (see also \cite{AV24,AKKV25}). Modular
forms \cite{AKM25,BSS23} and inner functions \cite{SZ26} give further examples, and
Tselishchev \cite{Tse26} found a new crystalline-type measure with unit masses,
with an application to tilings of the line by translates of a function.
These works construct individual measures or explicit families, often under
restrictions on the masses, such as positivity or integrality, which do not define
vector spaces. Meyer's question \cite[Section~6]{Mey17a} concerns instead the whole
space $\M_\Lambda$ attached to a prescribed set. (Crystalline measures should not be
confused with measures with pure point diffraction; see Richard and Strungaru
\cite{RiS17}.)

Three kinds of answers were known. The first is \emph{rigidity}. If the support
and the spectrum are uniformly discrete, the structure is rigid: Córdoba
\cite{Cor89} proved that the support is a finite union of translated lattices if
the masses take finitely many values, and Lev and Olevskii \cite{LO13,LO15} proved
that in dimension one every such measure is a generalized Dirac comb, that is, a
finite combination of translated and modulated lattice combs; this answered a
problem of Lagarias \cite[Problem~4.1]{Lag00}. In dimension one,
uniform discreteness of the spectrum can be relaxed to bounded density
\cite[Theorem~2.2]{LO17}. Lev and Reti \cite{LR21b} extended the structure theorem
to tempered distributions, and Favorov \cite{Fav16,Fav21,Fav23} proved further
rigidity and uniqueness theorems.

The second is \emph{interpolation}. By duality, $\Ncal(A,B)$ is the space of linear
relations between the restrictions $\varphi|_A$ and $\widehat\varphi|_B$ of Schwartz
functions (Proposition~\ref{prop:annihilator}), so Fourier interpolation theorems
compute dimensions. Radchenko and Viazovska \cite{RV19} proved that an even
Schwartz function is determined by its values and those of its Fourier transform
at $\pm\sqrt n$, and that the data map is an isomorphism onto a closed subspace of
codimension one, cut out by Poisson's formula \cite[Theorem~2]{RV19}. This was
extended to powers of integers and perturbed nodes by Ramos and Sousa
\cite{RS22,RS23}, whose Fredholm-index argument yields a dichotomy between
interpolation and a one-dimensional defect \cite[Theorem~5.3]{RS23}; to zeros of
zeta and $L$-functions by Bondarenko, Radchenko and Seip \cite{BRS23}; and to
spheres in $\R^d$ by Stoller \cite{Sto21} and Ramos and Stoller \cite{RSt22}.
For Meyer's shifted square roots $\{\pm\sqrt{n+\theta}:n\ge0\}$, $0<\theta<1$, which
lie in the critical case of \cite{KNS25} and are not covered by the perturbation
results of \cite{RS23}, the space has been determined in a formalised
classification \cite{PalSSR}: it is spanned by an even measure with Fourier
eigenvalue $1$ when $\theta\le\frac18$ and an odd measure with eigenvalue $-\ii$ when
$\theta\le\frac38$, both built from generalized eta products.
Density thresholds were obtained by Kulikov \cite{Kul21} and Adve \cite{Adv23},
critical and asymmetric pairs were treated by Lysen \cite{Lys25}, the
interpolation basis was studied in \cite{BBRSS25}, and Bondarenko and Seip
\cite{BS26} showed, with nonzero Fourier-invariant functions vanishing on
$\{\sqrt n/(\log(e+n))^{\beta}\}$, $0\le\beta\le\frac12$, that uniqueness depends on
the function class. See Cohn \cite{Coh24} and Viazovska \cite{Via18,Via23} for
surveys, including the connection with sharp sphere packings,
and Meyer \cite[Section~8]{Mey22} for the relation with the problem of recovering
$f$ from $f|_\Lambda$ and $\widehat f|_F$.

The third is \emph{infinite dimension without a determination of the space}.
Kulikov, Nazarov and Sodin \cite{KNS25} proved that supercritical discrete pairs
are uniqueness pairs and subcritical pairs are not, and deduced that
$\Ncal(\Lambda,M)$ is finite-dimensional for subcritical and infinite-dimensional
for supercritical pairs \cite[Section~2.3, Remark~7.5]{KNS25}. Their model pairs,
such as $\Lambda=M=\{\operatorname{sign}(j)\sqrt{a|j|}:j\in\Z\}$ with $0<a<1$, are
separated at a polynomial rate, and every supercritical pair contains a
supercritical subpair with this property \cite[Claim~1]{KNS25}; for such pairs
every element of
$\Ncal(\Lambda,M)$ is a Fourier quasicrystal by Favorov's theorem
\cite[Theorem~1]{Fav24a} (Section~\ref{sec:fq}). Thus infinite-dimensional spaces of
Fourier quasicrystals were known, again without a determination of their
dimension. The closest
precedent for an infinite-dimensional space of relations built from
finite-dimensional pieces is due to Stoller \cite[Proposition~7.1]{Sto21}: for
$d\ge5$, the relations between the restrictions of a Schwartz function on $\R^d$
and of its Fourier transform to the spheres $\sqrt n\,S^{d-1}$ form an
infinite-dimensional space containing all finite sums of suitable modular forms of
weights $d/2+m$, $m\ge0$, each weight contributing finitely many dimensions. There
the grading is by modular weight and the whole relation space is not determined.
By Proposition~\ref{prop:trichotomy}, deciding between dimensions $\aleph_0$ and
$\cc$ requires control of every layer, and we are not aware of an earlier example
in which the whole space was determined and found to be countably
infinite-dimensional, either for crystalline measures or for Fourier
quasicrystals.

\subsection{Why the restriction to measures is essential}
For tempered distributions the countable case occurs already for the lattice:
the distributions with support and spectrum in $\Z$ form a space of countable
dimension (Example~\ref{ex:Z}), a special case of the structure theorem of Lev and
Reti \cite[Theorem~1.1]{LR21b}, by which tempered distributions with uniformly
discrete support and spectrum are obtained from Poisson's formula by finitely many
shifts, modulations, differentiations, multiplications by polynomials and linear
combinations. Derivatives raise the Hermite order, and countable dimension comes
from adding more and more of them. For measures nothing of this kind is available,
and $\M_\Z=\C\delta_\Z$. Derivatives do appear at the edge of the theory of
measures. Guinand's formula with nodes $\pm\sqrt n$ and weights $r_3(n)$ contains a
derivative of the Dirac mass at the origin \cite{Gui59,Mey16}; Meyer observed that
a natural variant of his construction is not crystalline, because ``a derivative of
the Dirac mass at $\pm1/2$ peeps out from the Fourier transform'' \cite{Mey16}; and
Olevskii and Ulanovskii
\cite{OU20a} noted that multiple zeros of exponential polynomials, together with
the failure of uniform discreteness, lead to derivatives in the formula and to
unbounded coefficients. Our construction turns this phenomenon into a mechanism:
clusters of atoms imitate derivatives, but remain measures
(Section~\ref{subsec:mechanism}).

\subsection{What is new in the constructions}
The blocks of our main construction (Section~\ref{sec:fqcount}) belong to a
well-studied family. Kurasov and
Sarnak \cite{KS20} obtained Fourier quasicrystals with positive integer masses from
Lee--Yang polynomials restricted to lines in a torus, and Alon, Cohen and Vinzant
\cite{ACV24} completed the description of Fourier quasicrystals with positive
integer masses in these terms. Olevskii and Ulanovskii \cite{OU20a} proved that
every pair $(\psi,\varphi)$ of exponential polynomials, where the zeros of $\varphi$
are simple and form a uniformly discrete set, gives a Poisson-type formula with
masses $\psi(\lambda)/\varphi'(\lambda)$; they remark that without these assumptions
the formula may contain derivatives and the masses may be unbounded, and set this
case aside. Our block measures have masses
of exactly this form, with zero sets that are not uniformly discrete and masses that
grow polynomially; related constructions with Blaschke factors are Meyer's curved
model sets \cite{Mey23c} and the measures of Szehr and Zarouf \cite{SZ26}. Every
element of the spaces of Theorem~\ref{thm:D} satisfies the growth hypotheses of
Gon\c{c}alves and Vedana \cite{GV25}, so each individual summation formula is
covered by their classification; the classification concerns single formulas,
not the space attached to a prescribed set. What is new in
Section~\ref{sec:fqcount} is the control of the growth exponent of every element of
a block, from above and from below, through the near-crossings of its sheets, and
the complete determination of the Fourier quasicrystals on unions of blocks, which
uses a uniqueness theorem for measures on cones (Proposition~\ref{prop:noreturn}) and
an algebraic splitting lemma on $\mathbb P^1\times\mathbb P^1$
(Lemma~\ref{lem:splitting}).

Overlaying crystalline measures whose supports and spectra avoid larger and larger
intervals is a device of Kolountzakis \cite[Section~2]{Kol16}, who used it to give
a simpler construction of crystalline measures, found by Lev and Olevskii
\cite{LO16}, whose support meets every arithmetic progression in finitely many
points; the device is also used in \cite{Fav24b,MRS26}. We use it in both
constructions; the growing gaps keep the union locally finite and produce
infinitely many independent measures. Without an exhaustion the overlay gives only a
lower bound for the dimension, which cannot distinguish $\aleph_0$ from $\cc$. For
all crystalline measures, what is new is, first, the blocks: whole spaces of crystalline measures that are
one-dimensional and of prescribed Hermite order, produced by clustering atoms
(Section~\ref{sec:blocks}); and second, the exhaustion: a proof that the union of the
blocks carries no crystalline measures other than finite combinations of the block
measures (Section~\ref{sec:exhaustion}). The sets of Theorems~\ref{thm:A} and~\ref{thm:B} are not uniformly discrete, and the coalescence of their atoms is
essential.

%% file: countable_crystalline_measures_v3 2/sec3_prelim.tex
\section{The functional-analytic framework}\label{sec:prelim}

\subsection{Conventions}
We write $\widehat f=\F f$, $\F f(\xi)=\int_\R f(x)e^{-2\pi\ii x\xi}\,dx$, on
$\Sc=\Sc(\R)$ and extend $\F$ to $\Sc'=\Sc'(\R)$ by $(\F T)(\varphi)=T(\F\varphi)$,
using the complex-bilinear pairing. Thus $\F^2T$ is the reflection
$\check T(\varphi)=T(\varphi(-\,\cdot))$. For $h\in\R$ let $\tau_hf(x)=f(x+h)$,
extended to $\Sc'$ by transposition, so that
$\F(e^{2\pi\ii\omega x}T)=\tau_{-\omega}\F T$. For $t>0$ let
\[
 (D_tT)(\varphi)=\sqrt t\,T\bigl(\varphi(t\,\cdot)\bigr),
\]
so that $D_tf(x)=t^{-1/2}f(x/t)$ on functions, $D_t\delta_x=\sqrt t\,\delta_{tx}$,
and $\F D_t=D_{1/t}\F$.

Let $(h_n)_{n\ge0}$ be the Hermite functions, normalized in $L^2(\R)$, so that
$\F h_n=(-\ii)^nh_n$, and let $H_s$ be the Hermite--Sobolev spaces defined in
the introduction, with norm $\norm u_s^2=\sum_n(n+1)^{2s}|u_n|^2$. Then
$\Sc=\bigcap_{p\in\NN}H_p$ with its Fr\'echet topology, $\Sc'=\bigcup_{p}H_{-p}$,
and the pairing of $H_{-p}$ with $H_p$ extends the distributional pairing,
$|T(\varphi)|\le\norm T_{-p}\norm\varphi_p$ \cite{Sim71}, \cite[Section~V.3 and
its appendix]{RS80}. For integers $p\ge0$ the norm $\norm\cdot_p$ is equivalent
to $\bigl(\sum_{a+b\le2p}\norm{x^a\partial^b\varphi}_{L^2}^2\bigr)^{1/2}$. The
Fourier transform is unitary on every $H_s$. Consequently translations,
modulations $e^{2\pi\ii ax}$, and dilations $D_t$ with $t$ in a compact subset of
$(0,\infty)$ are bounded on $H_{\pm p}$ for every integer $p$, with constants
that are locally uniform in the parameters; translation by $h$ has norm at most
$C_p(1+|h|)^{2p}$ on $H_{\pm p}$. A tempered distribution has \emph{Hermite order
at most $p$} if it belongs to $H_{-p}$. The word \emph{order} without
qualification refers to the classical order of a distribution (the number of
derivatives in a local representation).

A set $C\subset\R$ is \emph{locally finite} if it meets every bounded interval in
a finite set; it is then closed and at most countable. A tempered distribution
$T$ is \emph{locally atomic on $C$} if there are coefficients $a_c\in\C$ such
that $T(f)=\sum_{c\in C}a_cf(c)$ for all $f\in C_c^\infty(\R)$ (a finite sum
for each $f$); the $a_c$ are the \emph{masses} of $T$. For locally finite $A,B$
we let $\Ncal(A,B)$ be the space of $T\in\Sc'$ that are locally atomic on $B$
and whose Fourier transform is locally atomic on $A$; this is the space
\eqref{eq:N} of crystalline measures with support in $B$ and spectrum in $A$.
We put $\M_\Lambda=\Ncal(\Lambda,\Lambda)$,
\[
 V_p(A,B)=\Ncal(A,B)\cap H_{-p},\qquad r_p(A,B)=\dim V_p(A,B),
\]
where $r_p$ is a Hilbert dimension (which coincides with the Hamel dimension when
it is finite), and $V_p(\Lambda)=V_p(\Lambda,\Lambda)$, $r_p(\Lambda)=r_p(\Lambda,\Lambda)$.
Unless stated otherwise, $\dim$ of $\Ncal(A,B)$ denotes the complex Hamel
dimension. A measure $\nu$ is \emph{strongly tempered} if
$\int(1+|x|)^{-N}\,d|\nu|(x)<\infty$ for some $N\ge0$; equivalently,
$|\nu|([-R,R])$ grows at most polynomially in $R$.

\subsection{The annihilator description}
For a locally finite set $C$ let
$I_C=\{\varphi\in\Sc:\varphi(c)=0\text{ for all }c\in C\}$.
It is essential that $I_C$ is defined by the vanishing of values: distributions
supported in $C$ may contain derivatives of Dirac masses, and these are not
annihilated by $I_C$.

\begin{lemma}\label{lem:atomic}
Let $C$ be locally finite. A tempered distribution $T$ is locally atomic on $C$
if and only if $T(\varphi)=0$ for every $\varphi\in I_C$. In that case
$T(\varphi)=\lim_{R\to\infty}\sum_{c\in C}a_c\chi(c/R)\varphi(c)$ for every
$\varphi\in\Sc$ and every $\chi\in C_c^\infty$ equal to $1$ near $0$.
\end{lemma}

\begin{proof}
Suppose $T$ is locally atomic on $C$. For $\varphi\in\Sc$ let
$\chi_R(x)=\chi(x/R)$; then $T(\chi_R\varphi)=\sum_ca_c\chi_R(c)\varphi(c)$, and
$\chi_R\varphi\to\varphi$ in $\Sc$, which proves the last formula; in particular
$T(\varphi)=0$ if $\varphi\in I_C$. Conversely, suppose $T(I_C)=0$. For $c\in C$
choose $\eta_c\in C_c^\infty$ with $\eta_c(c)=1$ whose support contains no other
point of $C$. For $f\in C_c^\infty$, the sum $\sum_cf(c)\eta_c$ is finite and
$f-\sum_cf(c)\eta_c\in I_C$. Hence $T(f)=\sum_cT(\eta_c)f(c)$, and $T(\eta_c)$
does not depend on the choice of $\eta_c$.
\end{proof}

\begin{proposition}\label{prop:annihilator}
For locally finite $A,B\subset\R$,
\[
 \Ncal(A,B)=(I_B+\F I_A)^\perp=\{T\in\Sc':T(\varphi)=0\text{ for all }
 \varphi\in I_B+\F I_A\}.
\]
In particular $\Ncal(A,B)\ne\{0\}$ if and only if the closure of $I_B+\F I_A$ in
$\Sc$ is a proper subspace.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:atomic} to $T$ and $C=B$, and to $\F T$ and $C=A$; the
second condition reads $T(\F\psi)=0$ for $\psi\in I_A$. The last assertion
follows from the Hahn--Banach theorem.
\end{proof}

Thus an element of $\Ncal(A,B)$ is the same as a continuous linear functional on
$\Sc$ that depends only on $\varphi|_B$ and also only on $(\F^{-1}\varphi)|_A$;
it encodes the summation formula \eqref{eq:summation}.

\subsection{Layers and the trichotomy}
Lemma~\ref{lem:layers}, Proposition~\ref{prop:trichotomy}, Lemma~\ref{lem:BS} and
Corollary~\ref{cor:nosums} use only that $\Ncal(A,B)$ is a weak$^*$-closed subspace
of $\Sc'$, and they hold, with the same proofs, for every such subspace (for the
upper bound in Proposition~\ref{prop:trichotomy} one uses that $\Sc'$ has
cardinality $\cc$). Lemma~\ref{lem:window} is specific to $\Ncal(A,B)$.

\begin{lemma}\label{lem:layers}
Each $V_p(A,B)$ is a closed subspace of $H_{-p}$. The spaces $V_p(A,B)$
increase with $p$ and their union is $\Ncal(A,B)$. Moreover $r_p(A,B)$ equals
the codimension in $H_p$ of the $H_p$-closure of $I_B+\F I_A$.
\end{lemma}

\begin{proof}
For fixed $\varphi\in\Sc$ the map $T\mapsto T(\varphi)$ is continuous on
$H_{-p}$, so by Proposition~\ref{prop:annihilator} $V_p(A,B)$ is an intersection
of closed hyperplanes. The inclusions $H_{-p}\subset H_{-p-1}$ preserve the
distribution represented, and $\Sc'=\bigcup_pH_{-p}$. Finally $V_p(A,B)$ is the
annihilator in $H_{-p}=(H_p)'$ of $I_B+\F I_A$, hence is isomorphic to the dual
of the quotient of $H_p$ by the closure of $I_B+\F I_A$.
\end{proof}

\begin{proposition}\label{prop:trichotomy}
Let $A,B\subset\R$ be locally finite. Exactly one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All $r_p(A,B)$ are finite and bounded. Then $V_p(A,B)=\Ncal(A,B)$ for all
large $p$, and $\dim\Ncal(A,B)=\sup_pr_p(A,B)<\infty$.
\item All $r_p(A,B)$ are finite and $\sup_pr_p(A,B)=\infty$. Then
$\dim\Ncal(A,B)=\aleph_0$.
\item Some $r_p(A,B)$ is infinite. Then $\dim\Ncal(A,B)=\cc$.
\end{enumerate}
\end{proposition}

\begin{proof}
If all layers are finite-dimensional, the union of bases of the layers is a
countable spanning set of $\Ncal(A,B)$. If the ranks are bounded, the increasing
sequence of layers stabilizes, which gives~(i); otherwise $\Ncal(A,B)$ is
infinite-dimensional and countably spanned, which gives~(ii). In case~(iii) let
$(e_n)$ be an orthonormal sequence in an infinite-dimensional layer $V_p$. For
$0<t<1$ the vector $v_t=\sum_nt^ne_n$ lies in $V_p$, and pairing a relation
between $v_{t_1},\dots,v_{t_k}$ ($t_j$ distinct) with $e_0,\dots,e_{k-1}$ gives
a Vandermonde system; hence the $v_t$ are linearly independent. This is
Mackey's argument \cite[Theorem~I-1]{Mac45}; see also \cite{Lac73}. Conversely,
an element of $\Ncal(A,B)$ is determined by its masses on the countable set $B$
(Lemma~\ref{lem:atomic}), so $|\Ncal(A,B)|\le|\C^B|\le\cc$.
\end{proof}

\subsection{The countable case}
\begin{lemma}\label{lem:BS}
Let $T_n\in\Ncal(A,B)$ and suppose that $T_n(\varphi)$ converges for every
$\varphi\in\Sc$. Then there is $p$ such that all $T_n$ and the limit
$T=\lim_nT_n$ belong to $V_p(A,B)$.
\end{lemma}

\begin{proof}
Since $\Sc$ is a Fr\'echet space, the Banach--Steinhaus theorem shows that
$\{T_n\}$ is equicontinuous: there are $C$ and $p$ with
$|T_n(\varphi)|\le C\norm\varphi_p$ for all $n$ and $\varphi$. Hence all $T_n$,
and $T$, lie in the ball of radius $C$ of $H_{-p}$, and $T\in\Ncal(A,B)$ because
$\Ncal(A,B)$ is an annihilator.
\end{proof}

\begin{corollary}\label{cor:nosums}
Suppose $\dim\Ncal(A,B)=\aleph_0$, and let $(\nu_k)$ be a basis of $\Ncal(A,B)$
such that each $H_{-p}$ contains only finitely many $\nu_k$. If the partial sums
of $\sum_kc_k\nu_k$ converge in $\Sc'$, then $c_k=0$ for all but finitely many
$k$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:BS} all partial sums lie in some $V_p$, hence so does
$c_k\nu_k$ for every $k$, and $c_k=0$ whenever $\nu_k\notin H_{-p}$.
\end{proof}

\begin{lemma}\label{lem:window}
Let $V_p(A,B)$ be finite-dimensional. Then there is $R>0$ such that every
$T\in V_p(A,B)$ is determined by its masses at the points of $B\cap(-R,R)$; in
particular $r_p(A,B)\le\#(B\cap(-R,R))$. If $\dim\Ncal(A,B)=\aleph_0$ and $R_p$
denotes the infimum of such $R$, then $R_p\to\infty$.
\end{lemma}

\begin{proof}
For $R\in\NN$ let $K_R$ be the subspace of $T\in V_p(A,B)$ with no mass in
$B\cap(-R,R)$. These finite-dimensional spaces decrease in $R$, so they are
eventually constant, and their intersection is $\{0\}$ because an element of
$\Ncal(A,B)$ is determined by its masses. In case~(ii) the ranks $r_p$ are
unbounded, so $R_p\to\infty$.
\end{proof}

In words: in a countably infinite-dimensional space the elements of bounded
Hermite order are detected in a bounded window, and new independent elements
must appear farther and farther from the origin. In the construction of
Section~\ref{sec:exhaustion} the
elements of Hermite order at most $p$ are combinations of the generators of
finitely many blocks, whose inner radii tend to infinity.

\subsection{Strong layers}\label{subsec:strong}
For $T\in\Ncal(A,B)$ we write $T(\{x\})$ for the mass of $T$ at $x$. For an integer
$N\ge0$ put
\[
 \norm T_{(N)}=\sum_{x\in B}\frac{|T(\{x\})|}{(1+|x|)^N}
 +\sum_{\xi\in A}\frac{|\F T(\{\xi\})|}{(1+|\xi|)^N}\in[0,\infty],
\]
and let $X_N(A,B)=\{T\in\Ncal(A,B):\norm T_{(N)}<\infty\}$ and
$\Ncal^{\mathrm{str}}(A,B)=\bigcup_NX_N(A,B)$. Thus $\Ncal^{\mathrm{str}}(A,B)$ is the
space of Fourier quasicrystals with support in $B$ and spectrum in $A$. We write
$X_N(\Lambda)=X_N(\Lambda,\Lambda)$ and $\M^{\mathrm{str}}_\Lambda=\Ncal^{\mathrm{str}}(\Lambda,\Lambda)$. If
$\norm T_{(N)}<\infty$, then $T$ is the measure $\sum_xT(\{x\})\delta_x$ and
$T(\varphi)=\sum_xT(\{x\})\varphi(x)$ for $\varphi\in\Sc$, with absolute convergence, by
Lemma~\ref{lem:atomic} and dominated convergence; the same holds for $\F T$.

\begin{proposition}\label{prop:strongtrichotomy}
Let $A,B\subset\R$ be locally finite. Each $X_N(A,B)$ is a Banach space with the
norm $\norm\cdot_{(N)}$, and $X_N(A,B)\subseteq X_{N+1}(A,B)$. Exactly one of the
following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The dimensions of the $X_N(A,B)$ are finite and bounded. Then
$\dim\Ncal^{\mathrm{str}}(A,B)=\sup_N\dim X_N(A,B)<\infty$.
\item The dimensions of the $X_N(A,B)$ are finite and unbounded. Then
$\dim\Ncal^{\mathrm{str}}(A,B)=\aleph_0$.
\item Some $X_N(A,B)$ is infinite-dimensional. Then
$\dim\Ncal^{\mathrm{str}}(A,B)=\cc$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $(1+|x|)^{-N-1}\le(1+|x|)^{-N}$, the layers increase with $N$, and
$\norm\cdot_{(N)}$ is a norm because an element of $\Ncal(A,B)$ is determined by its
masses. Let $(T_n)$ be a Cauchy sequence in $X_N(A,B)$. The records
$(T_n(\{x\}))_{x\in B}$ and $(\F T_n(\{\xi\}))_{\xi\in A}$ converge in the weighted
$\ell^1$ norms to limits $(c_x)$ and $(d_\xi)$, and we put $\mu=\sum_xc_x\delta_x$ and
$\nu=\sum_\xi d_\xi\delta_\xi$. For $\varphi\in\Sc$ the function
$(1+|x|)^N\F\varphi$ is bounded, so
$T_n(\F\varphi)=\sum_xT_n(\{x\})\F\varphi(x)\to\mu(\F\varphi)$, and likewise
$\F T_n(\varphi)\to\nu(\varphi)$. As $T_n(\F\varphi)=\F T_n(\varphi)$, we get $\F\mu=\nu$.
Hence $\mu\in X_N(A,B)$ and $T_n\to\mu$, so $X_N(A,B)$ is complete. It is
separable, being isometric to a subspace of a weighted $\ell^1$ space over the
countable set $B\sqcup A$.

If all layers are finite-dimensional, cases~(i) and~(ii) follow as in the proof of
Proposition~\ref{prop:trichotomy}. In case~(iii), an infinite-dimensional
separable Banach space has Hamel dimension $\cc$ \cite{Lac73}, so
$\dim\Ncal^{\mathrm{str}}(A,B)\ge\cc$, and the upper bound follows from
$|\Ncal(A,B)|\le\cc$.
\end{proof}

The Hermite layers $V_p$ and the strong layers $X_N$ measure different things,
growth in the sense of distributions and growth of the total variation.
Theorem~\ref{thm:D} gives a set for which Proposition~\ref{prop:strongtrichotomy} is
in case~(ii). By Theorem~\ref{thm:nonstrong}, the set of Theorem~\ref{thm:A} lies in
case~(ii) of Proposition~\ref{prop:trichotomy} and in case~(i), with
$\M^{\mathrm{str}}_\Lambda=\{0\}$, of Proposition~\ref{prop:strongtrichotomy}.

\subsection{Covariance and finite modifications}

\begin{proposition}\label{prop:covariance}
Let $A,B\subset\R$ be locally finite.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $a,b\in\R$ and $t>0$, the map induced by
$f(x)\mapsto e^{2\pi\ii ax}t^{-1/2}f((x-b)/t)$ is a linear isomorphism
$\Ncal(A,B)\to\Ncal(a+t^{-1}A,\,b+tB)$ which maps $V_p$ onto $V_p$ for every
integer $p$.
\item $\F$ is a linear isomorphism $\Ncal(A,B)\to\Ncal(-B,A)$ mapping $V_p$ onto
$V_p$. In particular $\F\M_\Lambda=\M_\Lambda$ if $\Lambda=-\Lambda$.
\item Let $A_1,B_1\subset\R$ be locally finite with
$k=\#(A_1\triangle A)+\#(B_1\triangle B)<\infty$. Then
$\Ncal(A\cap A_1,B\cap B_1)$ has codimension at most $k$ in both
$\Ncal(A,B)$ and $\Ncal(A_1,B_1)$, and the same holds for every layer $V_p$. In
particular $\Ncal(A,B)$ and $\Ncal(A_1,B_1)$ are both finite-dimensional, both
of dimension $\aleph_0$, or both of dimension $\cc$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The map sends an atom of $T$ at $x$ to $b+tx$, and by the computation
$\F[e^{2\pi\ii ax}t^{-1/2}f((\cdot-b)/t)](\xi)=t^{1/2}e^{-2\pi\ii b(\xi-a)}\widehat
f(t(\xi-a))$ an atom of $\F T$ at $\xi$ to $a+\xi/t$; its inverse is of the same
form, and it preserves $H_{-p}$ by the boundedness of translations, modulations
and dilations. (b) $\F$ preserves $H_{-p}$ and $\F^2$ is the reflection. (c)
$\Ncal(A\cap A_1,B\cap B_1)$ is the kernel of the map on $\Ncal(A,B)$ recording
the masses of $T$ on the finite set $B\setminus B_1$ and of $\F T$ on
$A\setminus A_1$; the same argument applies to $\Ncal(A_1,B_1)$ and to each
layer.
\end{proof}

\subsection{Crystalline distributions on $\Z$}
If derivatives of Dirac masses are admitted, countable dimension occurs already
for the lattice. The following is a special case of
\cite[Theorem~1.1]{LR21b}; we include the short argument.

\begin{example}\label{ex:Z}
Let $\mathcal D_\Z$ be the space of $T\in\Sc'$ with $\supp T\subseteq\Z$ and
$\supp\widehat T\subseteq\Z$. Then $\mathcal D_\Z$ is the linear span of the
linearly independent distributions $x^j\delta_\Z^{(k)}$, $j,k\ge0$; hence
$\dim\mathcal D_\Z=\aleph_0$, and every layer $\mathcal D_\Z\cap H_{-p}$ is
finite-dimensional. On the other hand $\M_\Z=\C\delta_\Z$.

Indeed, $\F(x^jT)=(\ii/2\pi)^j\partial^j\F T$ and
$\F(\delta_\Z^{(k)})=(2\pi\ii\xi)^k\delta_\Z$, so $\Span\{x^j\delta_\Z^{(k)}\}$ is
invariant under $\F$. Conversely, if $T\in\mathcal D_\Z$, then $\widehat T$ has
finite order $K$, so it is annihilated by $(e^{2\pi\ii\xi}-1)^{K+1}$, i.e.\
$(\tau_1-I)^{K+1}T=0$; an induction on the exponent, using that
$(\tau_1-I)^{L-1}T$ is a $1$-periodic distribution supported in $\Z$, shows that
$T$ is a polynomial combination of the $\delta_\Z^{(k)}$. Linear independence
follows by comparing the coefficients of $\delta_n^{(k)}$, which are polynomials
in $n$. Each layer is a closed subspace of $H_{-p}$ of countable Hamel dimension
and is therefore finite-dimensional (Proposition~\ref{prop:trichotomy}).
Finally, if $T\in\mathcal D_\Z$ is a measure, the difference equation shows that
its masses at $n\in\Z$ are given by a polynomial $q(n)$, so $T=q(x)\delta_\Z$, and
$\F T=q(\ii\partial/2\pi)\delta_\Z$ is a measure only if $q$ is constant.

More generally, for $N\ge1$ the space $\M_{N^{-1}\Z}$ consists of the
$N$-periodic measures supported in $N^{-1}\Z$, and has dimension $N^2$. Indeed,
if $\mu\in\M_{N^{-1}\Z}$, the continuous function $e^{2\pi\ii N\xi}-1$ vanishes on
$N^{-1}\Z$, so it annihilates the measure $\widehat\mu$, i.e.\ $\tau_N\mu=\mu$.
Conversely, the Fourier transform of $\sum_{t\in\Z}\delta_{a+Nt}$ is
$N^{-1}e^{-2\pi\ii a\xi}\sum_{k\in\Z}\delta_{k/N}$, so the $N^2$ linearly
independent measures $\sum_{t\in\Z}\delta_{r/N+Nt}$, $0\le r<N^2$, belong to
$\M_{N^{-1}\Z}$ and span it.
\end{example}

%% file: countable_crystalline_measures_v3 2/sec8_fqcount.tex
\section{A countably infinite-dimensional space of Fourier quasicrystals}\label{sec:fqcount}

In this section we prove Theorem~\ref{thm:D}, the main result. The architecture,
which the construction of Theorem~\ref{thm:A} in Sections~\ref{sec:blocks}
and~\ref{sec:exhaustion} shares, has three parts: blocks whose complete spaces are
of small dimension and of prescribed order, an assembly with growing gaps, and an
exhaustion argument showing that the union carries nothing else. The order of an
element is its position in the strong layers $X_N$ of Section~\ref{subsec:strong}, and the blocks come from Poisson formulas on the zero
sets of exponential polynomials, in the spirit of Kurasov and Sarnak \cite{KS20}
and Olevskii and Ulanovskii \cite{OU20a}. Table~\ref{tab:analogy} compares the two
constructions. The notation of this section is independent of that of
Sections~\ref{sec:blocks} and~\ref{sec:exhaustion}.

\begin{table}[!ht]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}}
\hline
 & Theorem~\ref{thm:D} (this section) & Theorem~\ref{thm:A} (Sections~\ref{sec:blocks}--\ref{sec:exhaustion})\\
\hline
order of an element & growth exponent of $|\mu|$ and $|\widehat\mu|$ & Hermite order\\
block & $s$ sheets of zeros of a product of Lee--Yang polynomials & clusters of atoms at the half-integers\\
order of a block & between $s$ and $s+3$ & between $P$ and $18P+4$\\
separation of blocks & distinct prime scales and generic parameters & random scales\\
exhaustion & complete description of finite unions, then compactness & the component of an element on each block\\
\hline
\end{tabular}
\caption{The two constructions.}\label{tab:analogy}
\end{table}

\emph{The mechanism.} We write $e(t)=e^{2\pi\ii t}$. For $0<a<1$ put
\[
 p_a(z,w)=1-aw-z(w-a)=(1-aw)\bigl(1-zB_a(w)\bigr),\qquad B_a(w)=\frac{w-a}{1-aw}.
\]
Along a line $(z,w)=(e(t),e(\beta t-\frac14))$ in the torus, $p_a$ has only real
simple zeros. A product of $s$ such factors with distinct parameters has $s$ sheets
of zeros. The sheets never meet, but they come close where the line passes near the
point $(1,1)$, since $p_b-p_a=(b-a)(z-w)$. There the derivative of the product, which
is the denominator of the residues in the Poisson formula, is of size
$|z-w|^{s-1}$, so the masses become large. For a suitable
slope $\beta$ they grow like a power $|t|^{s-1}$, with the exponent controlled from
above and from below (Lemma~\ref{lem:strongorder}). The number of sheets thus plays
the role that, for the blocks of Section~\ref{sec:blocks} (Theorem~\ref{thm:rapid}),
the clustering parameter $P$ plays for the Hermite order; see
Figure~\ref{fig:sheets}.

\emph{Plan.} The proof uses three tools, each for one purpose.
Continued fractions (Section~\ref{subsec:beta}) choose the slope $\beta$ so that
the sheets approach one another at a controlled polynomial rate, from above and from
below; this fixes the growth exponent of a block (Lemma~\ref{lem:strongorder}).
Poisson formulas on Lee--Yang curves (Section~\ref{subsec:poisson}) turn every
crystalline measure on a block, or on a finite union of blocks, into a rational
function $R/Q$ whose numerator ranges over a finite-dimensional space; on one block,
finite linear algebra then cuts the space down to a line (Lemma~\ref{lem:fqline}).
For a finite union of blocks (Section~\ref{subsec:finiteunions}) two further inputs
are needed. A uniqueness theorem (Proposition~\ref{prop:noreturn}), proved by
harmonic analysis at a scale whose square is a quadratic irrational, separates the part of an element that
lives on the cones from the part that lives on the roots. An algebraic splitting
lemma (Lemma~\ref{lem:splitting}), proved on $\mathbb P^1\times\mathbb P^1$ with a
group action and the vanishing of $H^1(\mathbb P^1\times\mathbb P^1,\mathcal O)$,
splits the rational function of the root part into the contributions of the
individual blocks; this is needed because the zero sets of the denominators of
different blocks intersect, so that partial fractions are not available. Finally,
a compactness argument (Section~\ref{subsec:infiniteunion}) passes from finite to
infinite unions. In terms of dependencies: Lemma~\ref{lem:beta} is used in
Lemmas~\ref{lem:sheets} and~\ref{lem:fqparams} and in
Proposition~\ref{prop:noreturn}; Lemmas~\ref{lem:poisson} and~\ref{lem:sheets} give
Lemma~\ref{lem:strongorder}, and Lemma~\ref{lem:poisson} gives
Lemma~\ref{lem:fqline}; Lemmas~\ref{lem:fqline} and~\ref{lem:fqparams},
Proposition~\ref{prop:noreturn} and Lemma~\ref{lem:splitting}, together with
Lemmas~\ref{lem:poisson} and~\ref{lem:sheets}, give
Proposition~\ref{prop:finiteunion}, which with Lemma~\ref{lem:strongorder} gives
Corollary~\ref{cor:finitestrong}; and Corollary~\ref{cor:finitestrong} with
Lemma~\ref{lem:compact} gives Theorem~\ref{thm:fqcount}, hence
Theorem~\ref{thm:D}. The proofs of Lemmas~\ref{lem:beta}, \ref{lem:sheets}
and~\ref{lem:fqparams}, Proposition~\ref{prop:noreturn} and
Lemma~\ref{lem:splitting} are given in Appendix~\ref{app:fq}.

Throughout this section $c=2^{1/4}$, $\Gamma_{\Q}=(\Q+\beta\Q)/c$ with $\beta$ as in
Lemma~\ref{lem:beta}, and
\[
 C_\beta=\{k+\beta n:\ k,n\in\Z,\ k,n\ge0\}\cup\{k+\beta n:\ k,n\in\Z,\ k,n\le0\}.
\]
Since $\beta$ is irrational, the labels $(k,n)$ of the points of $C_\beta$ are unique.

\subsection{An arithmetic choice}\label{subsec:beta}
Let $\beta=[3;1,a_2,a_3,\dots]$ be the continued fraction with partial quotients
$a_j=2q_{j-1}^{\,j}$ for $j\ge2$, where $p_j/q_j$ are the convergents of $\beta$.

\begin{lemma}\label{lem:beta}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $q_j$ is odd, and $|2k\beta-u|\ge1/(4|k|)$ for all integers $k\ne0$ and
all odd integers $u$.
\item There are integers $n$ of arbitrarily large modulus, and integers $k$, with
$|\beta n-k-\frac14|\le1/|n|$.
\item For every $j\ge1$, $\eps_j=\beta q_j-p_j$ satisfies $0<|\eps_j|<q_j^{-j-2}$.
\item $\beta$ is transcendental.
\end{enumerate}
\end{lemma}

Part~(i) bounds the near-crossings of the sheets from below, so that the masses are
at most polynomial; part~(ii) produces near-crossings, so that the masses really
grow; part~(iii) drives the no-return theorem (Proposition~\ref{prop:noreturn});
and part~(iv) is used to choose the parameters of the blocks. The proof is given in
Appendix~\ref{app:fq}.

\subsection{Poisson formulas on Lee--Yang curves}\label{subsec:poisson}
We call a polynomial $Q(z,w)$ \emph{admissible} if it is a product of factors
$p_a(\rho z^n,\sigma w^n)$ with $a\in(0,1)$, $n\ge1$ and $|\rho|=|\sigma|=1$. It has
bidegree $(S,S)$, where $S$ is the sum of the exponents $n$, and nonzero
coefficients at $1$ and at $z^Sw^S$. We write
\[
 V_S=\Span\{z^iw^j:\ 0\le i,j\le S,\ (i,j)\ne(S,S)\}.
\]
For $\alpha>0$ and $\varphi_0\in\R$ put $\gamma(x)=(e(\alpha x),e(\alpha\beta x+\varphi_0))$.
The following lemma is a version of the Poisson formulas of \cite{KS20,OU20a} that
does not assume that the zero set is uniformly discrete.

\begin{lemma}\label{lem:poisson}
Let $Q$ be admissible of bidegree $(S,S)$, and suppose that the real zeros of
$f=Q\circ\gamma$ are simple; let $A$ be the set of these zeros. For $R\in V_S$ the
function $G_R=(R/Q)\circ\gamma$ is meromorphic in $\C$, with poles only at points
of $A$, all simple. Put $\mu_R=\sum_{x\in A}\operatorname{Res}_x(G_R)\,\delta_x$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mu_R$ is a crystalline measure with support in $A$ and spectrum in
$\alpha C_\beta$. If $\sum c_{kn}z^kw^n$ and $\sum c'_{kn}z^{-k}w^{-n}$ ($k,n\ge0$)
are the expansions of $R/Q$ at $(0,0)$ and at $(\infty,\infty)$, then $c'_{00}=0$,
\[
 \F\mu_R(\{\alpha(k+\beta n)\})=-\frac{e(n\varphi_0)\,c_{kn}}{2\pi\ii},\qquad
 \F\mu_R(\{-\alpha(k+\beta n)\})=\frac{e(-n\varphi_0)\,c'_{kn}}{2\pi\ii}
\]
for $k,n\ge0$ (with $(k,n)\ne(0,0)$ in the second formula), and
$|c_{kn}|+|c'_{kn}|\le C_R(1+k+n)^S$.
\item Let $u:\Z^2\to\C$ vanish outside $\Z_{\ge0}^2\cup\Z_{\le0}^2$ and satisfy
$\sum_{i,j}Q_{ij}\,u(k-i,n-j)=0$ for all $(k,n)\in\Z^2$. Then there is a unique
$R\in V_S$ with $e(-n\varphi_0)\,\F\mu_R(\{\alpha(k+\beta n)\})=u(k,n)$ for all
$(k,n)\in\Z_{\ge0}^2\cup\Z_{\le0}^2$.
\item $R\mapsto\mu_R$ is a linear bijection of $V_S$ onto $\Ncal(\alpha C_\beta,A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $|u|,|v|<1$ we have $|B_a(v)|<1$, hence
$|p_a(u,v)|=|1-av|\,|1-uB_a(v)|\ge(1-a)(1-\max\{|u|,|v|\})$. Consequently
$|Q|\ge\kappa(1-r)^S$ on the polydisc $\{|z|,|w|\le r\}$, $r<1$, for some $\kappa>0$.
Moreover $p_a(u,v)=-uv\,p_a(1/u,1/v)$, so that
$Q(z,w)=\zeta_Qz^Sw^SQ^\sharp(1/z,1/w)$ with $|\zeta_Q|=1$ and $Q^\sharp$ admissible
(replace $\rho,\sigma$ by their conjugates). Thus $Q$ has no zeros in $\{|z|,|w|<1\}$
or in $\{|z|,|w|>1\}$. For $\operatorname{Im}x>0$ the point $\gamma(x)$ lies in the
first of these sets, so $G_R$ is holomorphic there and
$G_R(x)=\sum_{k,n\ge0}c_{kn}e(n\varphi_0)e(\alpha(k+\beta n)x)$, with absolute
convergence. Writing $R(z,w)=z^Sw^SR^\sharp(1/z,1/w)$, where $R^\sharp(0,0)=R_{SS}=0$,
we get $G_R(x)=\sum_{k,n\ge0}c'_{kn}e(-n\varphi_0)e(-\alpha(k+\beta n)x)$ for
$\operatorname{Im}x<0$, with $c'$ the Taylor coefficients of
$\zeta_Q^{-1}R^\sharp/Q^\sharp$; in particular $c'_{00}=0$. Cauchy's estimate on the
torus of radius $r=1-1/(k+n+2)$ gives the coefficient bound. Since the cone has
$O((1+T)^2)$ points in $[-T,T]$, the two series converge in $\Sc'(\R)$ to tempered
distributions $G_\pm$, and $G_R(\cdot\pm\ii y)\to G_\pm$ in $\Sc'$ as $y\downarrow0$
(pair with a Schwartz function and use dominated convergence). On the other hand,
near the real axis $G_R$ is meromorphic with simple poles at the points of $A$, so on
every bounded interval the Sokhotski--Plemelj formula gives
$G_+-G_-=-2\pi\ii\sum_{x\in A}\operatorname{Res}_x(G_R)\delta_x$. Hence
$\mu_R=(G_--G_+)/(2\pi\ii)$ is tempered, and the formulas for $\F\mu_R$ follow from
$\F(e(\omega x))=\delta_\omega$.

(b) Write $u=u^++u^-$, where $u^+$ is the restriction of $u$ to $\Z_{\ge0}^2$ and $u^-$
that to $\Z_{\le0}^2\setminus\{0\}$. The convolution $\widetilde R=Q*u^+=-Q*u^-$ is
supported in $\Z_{\ge0}^2$ by the first expression and in $\{(k,n):k,n\le S\}$ by
the second, and its coefficient at $(S,S)$ is $-Q_{SS}u^-(0,0)=0$. Thus
$\widetilde R\in V_S$, $\sum u^+(k,n)z^kw^n$ is the Taylor series of
$\widetilde R/Q$ at the origin (as $Q_{00}\ne0$), and
$\sum u^-(-k,-n)z^{-k}w^{-n}$ is minus its expansion at infinity (as $Q_{SS}\ne0$).
By (a), $R=-2\pi\ii\widetilde R$ has the required property. Uniqueness follows because
$u$ determines $\widetilde R=Q*u^+$.

(c) If $\mu_R=0$, then $u=0$ in (b), so $R=0$. Conversely let $T\in\Ncal(\alpha C_\beta,A)$.
Since $f$ vanishes on $A$ and $T$ is locally atomic there, $fT=0$. As
$f=\sum Q_{ij}e(j\varphi_0)e(\alpha(i+\beta j)x)$, the equation $\F(fT)=0$ says that
$u(k,n)=e(-n\varphi_0)\F T(\{\alpha(k+\beta n)\})$ satisfies the recurrence of (b). If
$R$ is given by (b), then $\F(T-\mu_R)=0$, so $T=\mu_R$.
\end{proof}

\subsection{Blocks}\label{subsec:fqblocks}
A \emph{block} is given by an odd prime $m$, an integer $s\ge2$ and distinct
parameters $a_1,\dots,a_s\in(0,1)$. We put $\lambda=cm$ and
\[
 Z(x)=e(x/\lambda),\quad W(x)=e(\beta x/\lambda-\tfrac14),\quad
 P=\prod_{j\le s}p_{a_j},\quad A=\{x\in\R:\ P(Z(x),W(x))=0\},
\]
and we let $\mathcal C=C_\beta/\lambda$ and $\mathcal C_0=C_\beta/c$. Since $m$ is an
integer, $\mathcal C_0\subset\mathcal C$; precisely, $(k+\beta n)/\lambda\in\mathcal C_0$
if and only if $m$ divides both $k$ and $n$. For $0<a<1$ let $\psi_a:\R\to\R$ be the
continuous function with $\psi_a(0)=0$ and $B_a(e(y))=e(\psi_a(y))$; it is increasing,
$\psi_a(y+1)=\psi_a(y)+1$, and $\psi_a'(y)=(1-a^2)/|1-ae(y)|^2$.

\begin{lemma}\label{lem:sheets}
Let $D_\beta=z\partial_z+\beta w\partial_w$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P$ is admissible of bidegree $(s,s)$. The zeros of $P(Z(x),W(x))$ in $\C$ are
real and simple, and $A$ is the disjoint union of the sets
$A_j=\{x:\ x/\lambda+\psi_{a_j}(\beta x/\lambda-\frac14)\in\Z\}$. Moreover
$\#(A\cap[-r,r])\le s(2(1+\beta)r/\lambda+2)$.
\item $A\cap(-\delta\lambda,\delta\lambda)=\varnothing$, where $\delta=1/(8(1+\beta))$.
\item There is $\kappa>0$ with $|D_\beta P(Z(x),W(x))|\ge\kappa(1+|x|)^{-(s-1)}$ for
all $x\in A$.
\item There are $x\in A$ of arbitrarily large modulus with
$|D_\beta P(Z(x),W(x))|\le C|x|^{-(s-1)}$ and $|Z(x)-1|+|W(x)-1|\le C/|x|$.
\item There is $\kappa'>0$ with $|x-x'|\ge\kappa'(1+|x|)^{-1}$ for all distinct
$x,x'\in A$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{app:fq}. We apply Lemma~\ref{lem:poisson} to $P$
with $\alpha=1/\lambda$ and $\varphi_0=-\frac14$, so that $\gamma=(Z,W)$ and $\mu_R$ is
defined for $R\in V_s$. The strong layers $X_N$ were defined in
Section~\ref{subsec:strong}.

\begin{lemma}\label{lem:strongorder}
For $R\in V_s$ we have $\mu_R\in X_{s+3}(\mathcal C,A)$. If $R(1,1)\ne0$, then
$\sum_{x\in A}|\mu_R(\{x\})|(1+|x|)^{-N}=\infty$ for every $N\le s-1$.
\end{lemma}

\begin{proof}
Along the real line the derivative of $P(Z,W)$ is $2\pi\ii\lambda^{-1}D_\beta P(Z,W)$, so
the mass of $\mu_R$ at $x\in A$ is $\lambda R(Z,W)/(2\pi\ii\,D_\beta P(Z,W))$, evaluated
at $(Z(x),W(x))$. By
Lemma~\ref{lem:sheets}(iii) these masses are $O((1+|x|)^{s-1})$, and by
Lemma~\ref{lem:sheets}(i) the physical sum converges for $N\ge s+1$. By
Lemma~\ref{lem:poisson}(a) the Fourier masses at $\pm(k+\beta n)/\lambda$ are
$O((1+k+n)^s)=O((1+|\xi|)^s)$, and $\mathcal C$ has $O((1+r)^2)$ points in $[-r,r]$, so
the Fourier sum converges for $N\ge s+3$. If $R(1,1)\ne0$, then at the points of
Lemma~\ref{lem:sheets}(iv) we have $R(Z,W)\to R(1,1)$, and the masses are at least
$\kappa''|x|^{s-1}$ for some $\kappa''>0$; for $N\le s-1$ the corresponding summands do not tend to zero.
\end{proof}

\begin{lemma}\label{lem:fqline}
Let $b=\lfloor s/2\rfloor/2$ and
$B=\mathcal C\setminus\bigl([-b/\lambda,b/\lambda]\setminus\mathcal C_0\bigr)$. There are a
finite set $E\subset A$ and $R_0\in V_s$ with $R_0(1,1)\ne0$ such that
\[
 \Ncal(B,A\setminus E)=\C\mu_{R_0}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:poisson}(c), for every finite $E\subset A$ the space
$\Ncal(B,A\setminus E)$ consists of the $\mu_R$, $R\in V_s$, that have no mass on $E$
and whose Fourier transforms vanish on $\mathcal C\setminus B$. The points of
$\mathcal C\setminus B$ are the $\pm(k+\beta n)/\lambda$ with
$(k,n)\in\Z_{\ge0}^2\setminus m\Z^2$ and $k+\beta n\le b$; for them $k,n<s$, since
$b<s/2$ and $\beta>1$. By Lemma~\ref{lem:poisson}(a), the mass of $\F\mu_R$ at
$(k+\beta n)/\lambda$ is a nonzero multiple of $c_{kn}$, and division by $Q=P$ shows
that $c_{kn}$ equals $R_{kn}/P_{00}$ plus a combination of the $R_{k'n'}$ with $k'\le k$,
$n'\le n$, $(k',n')\ne(k,n)$. Similarly the mass at $-(k+\beta n)/\lambda$ is a nonzero
multiple of $R_{s-k,s-n}$ plus a combination of the $R_{s-k',s-n'}$ with $k'\le k$,
$n'\le n$, $(k',n')\ne(k,n)$. The first family of conditions involves only the
coefficients $R_{ij}$ with $i+\beta j\le b$, the second only those with
$i+\beta j\ge s(1+\beta)-b>b$, and each family is triangular with nonzero diagonal.
Hence these conditions are linearly independent; let $H\subset V_s$ be the subspace
they define. The monomial $z^hw^h$, $h=\lfloor s/2\rfloor$, lies in $V_s$ and in $H$:
the expansion of $z^hw^h/P$ at the origin involves only monomials $z^kw^n$ with
$k,n\ge h$, its expansion at infinity only monomials $z^{-k}w^{-n}$ with
$k,n\ge s-h\ge h$, and $h(1+\beta)>b$. As $z^hw^h$ takes the value $1$ at $(1,1)$, the
subspace $H_0=\{R\in H:R(1,1)=0\}$ has codimension one in $H$.

The functionals $R\mapsto R(Z(x),W(x))$, $x\in A$, separate the points of $V_s$: if
they all vanish, then $\mu_R=0$, and $R=0$ by Lemma~\ref{lem:poisson}(c). Choose a set
$E$ of $\dim H_0$ points of $A$ whose functionals restrict to a basis of $H_0^*$.
Their common kernel in $H$ is a line $\ell$ with $\ell\cap H_0=\{0\}$. Since $\mu_R$ has
no mass at $x$ if and only if $R(Z(x),W(x))=0$, we obtain
$\Ncal(B,A\setminus E)=\{\mu_R:R\in\ell\}=\C\mu_{R_0}$ for any nonzero $R_0\in\ell$, and
$R_0(1,1)\ne0$.
\end{proof}

We call $\mu=\mu_{R_0}$ the \emph{block measure}. The set $B$ is symmetric, so
$\F^{-1}\mu$ has support in $B$ and spectrum in $A\setminus E$. By
Lemma~\ref{lem:strongorder}, $\mu$ and $\F^{-1}\mu$ belong to $X_{s+3}$, while the
physical record of $\mu$, which is the spectral record of $\F^{-1}\mu$, has infinite
$N$-weighted variation for $N\le s-1$. The spectral gap of a block is only
partial: $B$ contains the fixed coarse cone $\mathcal C_0$, and only its other points
avoid $[-b/\lambda,b/\lambda]$. The coarse cone is shared by all blocks; including it
from the start is what allows different blocks to be combined.

\subsection{Finite unions}\label{subsec:finiteunions}
We now consider blocks $i=1,\dots,r$, with data $m_i,s_i,a_{i,j}$ and $\lambda_i$, $P_i$,
$A_i$, $\mathcal C_i$, $B_i$, $E_i$ and $\mu_i$ as above, and with pairwise distinct
primes $m_i$. We put $L_i=(A_i\setminus E_i)\cup B_i$ and
$L_{[r]}=\bigcup_{i\le r}L_i$. Three further ingredients are needed; their proofs are
given in Appendix~\ref{app:fq}. The first is a choice of the parameters that
separates the roots of different blocks arithmetically.

We call blocks $1,\dots,r$ \emph{independent} if their root sets $A_1,\dots,A_r$ are
pairwise disjoint and disjoint from $\Gamma_{\Q}$, and no difference of two distinct
points of $A_1\cup\dots\cup A_r$ lies in $\Gamma_{\Q}$.

\begin{lemma}\label{lem:fqparams}
Let blocks $1,\dots,r-1$ be independent, let $m_r$ be an odd prime and let
$s_r\ge2$. Then the parameters $a_{r,1},\dots,a_{r,s_r}$ can be chosen,
successively and each outside a countable subset of $(0,1)$, so that blocks
$1,\dots,r$ are independent.
\end{lemma}

The second is a uniqueness theorem: at a scale whose square is a quadratic
irrational, no nonzero crystalline measure has both its support and its spectrum
in finitely many translates of the cone. It is used to separate the part of an
element that lives on the cones from the part that lives on the roots. The
hypothesis on the scale cannot be weakened to irrationality: since $\Z\subset C_\beta$,
the measure $\delta_{\Z/\sqrt2}$ has support in $C_\beta/\sqrt2$, and its Fourier
transform $\sqrt2\,\delta_{\sqrt2\Z}$ is supported in $\Z/\sqrt2\subset C_\beta/\sqrt2$. This
is why the blocks are placed at the scales $cm$ with $c=2^{1/4}$.

\begin{proposition}\label{prop:noreturn}
Let $\lambda>0$ be such that $\lambda^2$ is a quadratic irrational, and let
$F_1,F_2\subset\Z+\beta\Z$ be finite. If $T$ is a crystalline measure with support in
$(C_\beta+F_1)/\lambda$ and spectrum in $(C_\beta+F_2)/\lambda$, then $T=0$.
\end{proposition}

The third is an algebraic splitting of rational functions with sparse Taylor
series. The zero sets of the denominators of different blocks intersect in
$\C^2$, so the splitting does not reduce to partial fractions; it is proved on
$\mathbb P^1\times\mathbb P^1$ with a group action and the vanishing of
$H^1(\mathbb P^1\times\mathbb P^1,\mathcal O)$.

\begin{lemma}\label{lem:splitting}
Let $m_1,\dots,m_r$ be distinct odd primes, $M=m_1\cdots m_r$ and $n_i=M/m_i$. For
each $i$ let $P_i$ be a product of $s_i$ factors $p_a$ with distinct $a\in(0,1)$,
let $Q_i(z,w)=P_i(z^{n_i},-\ii w^{n_i})$, $Q=\prod_iQ_i$ and $S=\sum_in_is_i$. If
$R\in V_S$ and the Taylor coefficients of $R/Q$ at the origin vanish outside
$\bigcup_in_i\Z_{\ge0}^2$, then
\[
 \frac RQ=\sum_{i\le r}\frac{R_i(z^{n_i},-\ii w^{n_i})}{Q_i(z,w)}
 \qquad\text{with }R_i\in V_{s_i}.
\]
\end{lemma}

\begin{proposition}\label{prop:finiteunion}
Let blocks $1,\dots,r$ be independent, with pairwise distinct primes $m_i$. Then
\[
 \M_{L_{[r]}}=\Span\{\mu_i,\ \F^{-1}\mu_i:\ i\le r\},
\]
and these $2r$ measures are linearly independent.
\end{proposition}

\begin{proof}
Put $M=\prod_im_i$, $n_i=M/m_i$, $\lambda_*=cM$, $\Gamma_*=(\Z+\beta\Z)/\lambda_*$ and
$\mathcal C_*=C_\beta/\lambda_*$. Then $\lambda_i=\lambda_*/n_i$, so
$\mathcal C_i=n_iC_\beta/\lambda_*\subset\mathcal C_*\subset\Gamma_*\subset\Gamma_{\Q}$. In the
variables $z=e(x/\lambda_*)$, $w=e(\beta x/\lambda_*)$ we have $Z_i=z^{n_i}$ and
$W_i=-\ii w^{n_i}$, so $P_i(Z_i,W_i)=Q_i(z,w)$ with $Q_i$ as in
Lemma~\ref{lem:splitting}. The polynomial $Q=\prod_iQ_i$ is admissible, and by
Lemma~\ref{lem:sheets} and the independence of the blocks, the real zeros of
$f=Q(z(x),w(x))$ are simple and form the set $A_*=\bigcup_iA_i$. Thus
Lemma~\ref{lem:poisson} applies to $Q$ with $\alpha=1/\lambda_*$, $\varphi_0=0$. Note
that $L_{[r]}\subset A_*\cup\mathcal C_*$, that $A_*\cap\Gamma_*=\varnothing$, and that
$\mathcal C_*\subset\Gamma_*$.

Let $T\in\M_{L_{[r]}}$, and write $f=\sum_{\omega\in\Omega}f_\omega e(\omega x)$ with a finite
$\Omega\subset\Gamma_*$.

\emph{Step 1: clearing the roots.} The measure $U=fT$ is supported in $\mathcal C_*$,
since $f$ vanishes on $A_*$. Its Fourier transform
$\F U=\sum_\omega f_\omega\tau_{-\omega}\F T$ is supported in
$(A_*\cup\mathcal C_*)+\Omega$. The trigonometric polynomial
$g(x)=\prod_{\omega\in\Omega}f(x-\omega)$ vanishes on $A_*+\Omega$, so $Y=g\,\F U$ is
supported in finitely many $\Gamma_*$-translates of $\mathcal C_*$. As the frequencies of
$g$ lie in $\Gamma_*$, the measure $\F^{-1}Y$ is a finite combination of
$\Gamma_*$-translates of $U$, so it is supported in finitely many $\Gamma_*$-translates of
$\mathcal C_*$ as well. Since $\lambda_*^2=M^2\sqrt2$ is a quadratic irrational,
Proposition~\ref{prop:noreturn} gives $Y=0$.

\emph{Step 2: the cone part.} For $y\in\Gamma_*$ we have $y-\omega\in\Gamma_*$ for
$\omega\in\Omega$, so $g(y)\ne0$, and therefore $\F U(\{y\})=0$, i.e.
$\sum_\omega f_\omega\F T(\{y-\omega\})=0$. The points of $\Gamma_*$ that carry mass of
$\F T$ lie in $\mathcal C_*$. Hence $u(k,n)=\F T(\{(k+\beta n)/\lambda_*\})$ vanishes
outside $\Z_{\ge0}^2\cup\Z_{\le0}^2$ and satisfies the recurrence of
Lemma~\ref{lem:poisson}(b) for $Q$. By that lemma there is a measure $\rho=\mu_R$,
$R\in V_S$, supported in $A_*$, such that $\F\rho$ is the restriction of $\F T$ to
$\Gamma_*$.

\emph{Step 3: the literal decomposition.} The measure $\sigma=\F(T-\rho)=\F T-\F\rho$ is
the restriction of $\F T$ to $\R\setminus\Gamma_*$, so it is supported in $A_*$ and
$f\sigma=0$. Its Fourier transform $\F\sigma=(T-\rho)^\vee$ is supported in
$(-A_*)\cup\mathcal C_*$ and, by $\F(f\sigma)=0$, satisfies
$\sum_\omega f_\omega\F\sigma(\{y-\omega\})=0$ for all $y\in\R$. A coset $y+\Gamma_*$ with
$y\notin\Gamma_*$ contains no point of $\mathcal C_*$ and, by the independence of the
blocks, at most one point of $-A_*$. A nonzero measure carried by one point cannot satisfy this
recurrence, because the term with the largest frequency in $\Omega$ is not cancelled.
Hence $\F\sigma$ is supported in $\Gamma_*\cap((-A_*)\cup\mathcal C_*)=\mathcal C_*$, and $T-\rho$
is supported in $\mathcal C_*$. Since $\rho$ is supported in $A_*$, we conclude that
\[
 \rho=T|_{A_*},\qquad T-\rho=T|_{\mathcal C_*},\qquad
 \F\rho=(\F T)|_{\mathcal C_*},\qquad\sigma=(\F T)|_{A_*}.
\]
In particular $\rho$ and $\sigma$ are measures with support in
$\bigcup_i(A_i\setminus E_i)$ and spectrum in $\bigcup_iB_i$; for $\sigma$ this uses
that the sets $B_i$ are symmetric.

\emph{Step 4: splitting.} Let $\varrho\in\{\rho,\sigma\}$. By
Lemma~\ref{lem:poisson}(c), $\varrho=\mu_R$ for some $R\in V_S$, and the Taylor
coefficients of $R/Q$ at the origin are multiples of the masses of $\F\varrho$ at the
points $(k+\beta n)/\lambda_*$, $k,n\ge0$. These masses vanish unless the point lies
in some $\mathcal C_i$, that is, unless $(k,n)\in n_i\Z_{\ge0}^2$ for some $i$. By
Lemma~\ref{lem:splitting}, $R/Q=\sum_iR_i(z^{n_i},-\ii w^{n_i})/Q_i(z,w)$ with
$R_i\in V_{s_i}$. Along the real line the $i$-th summand is the function
$(R_i/P_i)(Z_i,W_i)$, so $\varrho=\sum_i\varrho_i$, where $\varrho_i$ is the measure of
Lemma~\ref{lem:poisson} for $P_i$ and $R_i$; it has support in $A_i$ and spectrum in
$\mathcal C_i$. As the $A_i$ are disjoint, $\varrho_i=\varrho|_{A_i}$ has no mass on
$E_i$. Let $\xi\in\mathcal C_i\setminus B_i$. Then $\xi\notin\mathcal C_0$, since
$\mathcal C_0\subseteq B_i$, and as $\mathcal C_i\cap\mathcal C_j=\mathcal C_0$ for $j\ne i$
(the primes are distinct), $\xi\notin\mathcal C_j$. Thus $\xi$ lies in no $B_j$, so
$\F\varrho(\{\xi\})=0$, and $\F\varrho_j(\{\xi\})=0$ for $j\ne i$; hence
$\F\varrho_i(\{\xi\})=0$. Therefore
$\varrho_i\in\Ncal(B_i,A_i\setminus E_i)=\C\mu_i$ by Lemma~\ref{lem:fqline}.

Applying this to $\rho$ and to $\sigma$ we get $T|_{A_*}=\sum_i\theta_i\mu_i$ and
$\F(T|_{\mathcal C_*})=\sum_i\theta'_i\mu_i$, that is,
$T=\sum_i(\theta_i\mu_i+\theta'_i\F^{-1}\mu_i)$. Conversely every $\mu_i$ and every
$\F^{-1}\mu_i$ lies in $\M_{L_{[r]}}$. The coefficients $\theta_i$ and $\theta'_i$ are
determined by the physical and the Fourier records of $T$ on the disjoint sets $A_i$,
which gives linear independence.
\end{proof}

\begin{corollary}\label{cor:finitestrong}
In the situation of Proposition~\ref{prop:finiteunion}, for every $N\ge0$
\[
 \Span\{\mu_i,\F^{-1}\mu_i:\ s_i+3\le N\}\subseteq X_N(L_{[r]})
 \subseteq\Span\{\mu_i,\F^{-1}\mu_i:\ s_i\le N\}.
\]
\end{corollary}

\begin{proof}
The first inclusion is Lemma~\ref{lem:strongorder}. Let
$T=\sum_i(\theta_i\mu_i+\theta'_i\F^{-1}\mu_i)\in X_N(L_{[r]})$. The physical record of
$T$ on $A_i$ is $\theta_i$ times that of $\mu_i$, and the Fourier record of $T$ on $A_i$ is
$\theta'_i$ times the physical record of $\mu_i$. By Lemma~\ref{lem:strongorder},
$\theta_i=\theta'_i=0$ whenever $N\le s_i-1$.
\end{proof}

There is no cancellation in this argument: the masses that diverge are those of the
private root set $A_i$ of a block, which no other block can reach.

\subsection{The infinite union}\label{subsec:infiniteunion}
It remains to exclude elements of $X_N$ that involve infinitely many blocks. Unlike the
construction of Theorem~\ref{thm:A}, where this is the main difficulty
(Section~\ref{sec:exhaustion}), here a soft compactness argument suffices, because Proposition~\ref{prop:finiteunion} describes
every finite union completely. For an integer $N\ge0$ write $w_N(x)=(1+|x|)^{-N}$, and
let $\mathcal Q_N$ be the set of pairs $(\mu,\nu)$ of complex Radon measures on $\R$
with $\nu=\F\mu$ and $\norm{w_N\mu}+\norm{w_N\nu}\le1$, where $\norm\cdot$ is the total
variation. We give $\mathcal Q_N$ the topology induced by the weak$^*$ topology of
$(w_N\mu,w_N\nu)$ in $C_0(\R)^*\times C_0(\R)^*$. For a closed set $L\subset\R$ and
$R>0$ let $\mathcal A_R(L)$ be the set of pairs in $\mathcal Q_N$ such that $\mu$ and $\nu$
are supported in $L\cup\{|x|\ge R\}$.

\begin{lemma}\label{lem:compact}
$\mathcal Q_N$ is compact and metrizable, and every $\mathcal A_R(L)$ is closed. If $L$
is locally finite, then $\bigcap_R\mathcal A_R(L)$ consists of the pairs $(T,\F T)$ with
$T\in X_N(L)$ and $\norm T_{(N)}\le1$. Consequently, if $\Psi$ is a continuous function on
$\mathcal Q_N$ that vanishes on these pairs, then $\sup_{\mathcal A_R(L)}|\Psi|\to0$ as
$R\to\infty$.
\end{lemma}

\begin{proof}
The unit ball of $C_0(\R)^*\times C_0(\R)^*$ is weak$^*$ compact and metrizable, since
$C_0(\R)$ is separable. For $\varphi\in\Sc$ we have $\varphi/w_N\in C_0(\R)$, so
$\mu\mapsto\mu(\varphi)$ is continuous; hence the condition $\nu=\F\mu$ is closed, and so
are the support conditions. A Radon measure carried by a locally finite closed set is
locally atomic on it, which identifies the intersection. If the last assertion
failed, there would be $\epsilon>0$ and pairs in $\mathcal A_R(L)$, $R\to\infty$, with
$|\Psi|\ge\epsilon$; a convergent subsequence would have a limit in the intersection of
the decreasing closed sets $\mathcal A_R(L)$, where $\Psi=0$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:fqcount}
There are blocks $i=1,2,\dots$, with pairwise distinct primes $m_i$ and strictly
increasing sheet numbers $s_i\ge i$, such that blocks $1,\dots,r$ are independent for
every $r$, the set $\Lambda=\bigcup_iL_i$ is locally finite, and
\begin{equation}\label{eq:fqlayers}
 \Span\{\mu_i,\F^{-1}\mu_i:\ s_i+3\le N\}\subseteq X_N(\Lambda)
 \subseteq\Span\{\mu_i,\F^{-1}\mu_i:\ s_i\le N\}\qquad(N\ge0).
\end{equation}
Consequently
$\M_\Lambda^{\mathrm{str}}=\bigoplus_i\Span\{\mu_i,\F^{-1}\mu_i\}$, and this space has
Hamel dimension $\aleph_0$.
\end{theorem}

\begin{proof}
We construct the blocks recursively, together with points $r_i\in A_i$, functions
$\phi_i\in C_c^\infty(\R)$ and radii $R_i$. Let $R_0=1$, and let $(h_l)_{l\ge0}$ be the
Hermite functions. At stage $i\ge1$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item choose an odd prime $m_i$ different from $m_1,\dots,m_{i-1}$ with
$\delta cm_i>R_{i-1}$, where $\delta$ is as in Lemma~\ref{lem:sheets}(ii);
\item choose an integer $s_i\ge\max\{i,2,s_{i-1}+1\}$ with
$\lfloor s_i/2\rfloor>2cm_iR_{i-1}$;
\item choose the parameters $a_{i,j}$ by Lemma~\ref{lem:fqparams}, and then $E_i$ and
$\mu_i$ by Lemma~\ref{lem:fqline};
\item choose $r_i\in A_i\setminus E_i$ with $\mu_i(\{r_i\})\ne0$, normalize
$\mu_i(\{r_i\})=1$, and choose $\phi_i$ with $\phi_i(r_i)=1$, supported in
$(r_i-\frac12,r_i+\frac12)$ and containing no other point of $L_{[i]}$;
\item choose $R_i\ge\max\{R_{i-1}+1,|r_i|+1\}$ such that
$\sup_{\mathcal A_{R_i}(L_{[i]})}|\Psi_{N,l}|<2^{-i}$ for all $N,l\le i$, where
\[
 \Psi_{N,l}(\mu,\nu)=\mu(h_l)-\sum_{k\le N}\Bigl(\mu(\phi_k)\,\mu_k(h_l)
 +\nu(\phi_k)\,(\F^{-1}\mu_k)(h_l)\Bigr).
\]
\end{enumerate}
By (a) and Lemma~\ref{lem:sheets}(ii), the roots of block $k$ lie outside
$[-R_{k-1},R_{k-1}]$, and by (b) the points of $B_k$ in $[-R_{k-1},R_{k-1}]$ lie in
$\mathcal C_0\subseteq L_1$. As the $R_k$ increase, it follows that
$L_{[i']}\cap(-R_k,R_k)=L_{[k]}\cap(-R_k,R_k)$ for $k\le i'$, and
$\Lambda\cap(-R_k,R_k)=L_{[k]}\cap(-R_k,R_k)$ for every $k$. In particular $\Lambda$ is
locally finite, $\Lambda\subseteq L_{[k]}\cup\{|x|\ge R_k\}$, and, since the support of
$\phi_k$ lies in $(-R_k,R_k)$, the function $\phi_k$ isolates $r_k$ in every $L_{[i']}$,
$i'\ge k$, and in $\Lambda$.

Step (e) is possible by Lemma~\ref{lem:compact}. Indeed, $\Psi_{N,l}$ is continuous on
$\mathcal Q_N$. Let $N\le i$ and $T\in X_N(L_{[i]})$. By
Corollary~\ref{cor:finitestrong} and $s_k\ge k$, $T$ lies in
$W_N=\Span\{\mu_k,\F^{-1}\mu_k:k\le N\}$. The point $r_k$ lies in no $A_{k'}$ with
$k'\ne k$ and in no $B_{k'}$, because $A_k$ is disjoint from the other root sets and
from $\Gamma_{\Q}\supseteq B_{k'}$. Since moreover $\phi_k$ isolates $r_k$, the generators
other than $\mu_k$ have no mass at $r_k$, and those other than $\F^{-1}\mu_k$ have
Fourier transforms without mass at $r_k$, so the numbers
$T(\phi_k)$ and $\F T(\phi_k)$ are the coefficients of $\mu_k$ and $\F^{-1}\mu_k$ in $T$.
Hence $\Psi_{N,l}(T,\F T)=0$.

Let $T\in X_N(\Lambda)$ with $\norm T_{(N)}\le1$. Then $(T,\F T)\in\mathcal A_{R_i}(L_{[i]})$
for every $i$, so $|\Psi_{N,l}(T,\F T)|<2^{-i}$ for all $i\ge\max\{N,l\}$, and therefore
$\Psi_{N,l}(T,\F T)=0$ for every $l$. As the $h_l$ span a dense subspace of $\Sc$, the
distribution $T$ coincides with $\sum_{k\le N}(T(\phi_k)\mu_k+\F T(\phi_k)\F^{-1}\mu_k)$,
so $T\in W_N$. The argument of Corollary~\ref{cor:finitestrong}, applied to the
records of $T$ on the sets $A_k$, now gives the right-hand inclusion in
\eqref{eq:fqlayers}, and the left-hand inclusion is Lemma~\ref{lem:strongorder}. The
$\mu_i$ and $\F^{-1}\mu_i$ are linearly independent by their records on the disjoint
sets $A_i$, and every element of $\M_\Lambda^{\mathrm{str}}$ lies in some $X_N(\Lambda)$.
Hence the $\mu_i$ and $\F^{-1}\mu_i$ form a basis of $\M_\Lambda^{\mathrm{str}}$, which
has Hamel dimension $\aleph_0$; in accordance with
Proposition~\ref{prop:strongtrichotomy}, the layers $X_N(\Lambda)$ are
finite-dimensional and their dimensions are unbounded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Take $\Lambda$ and the $s_i$ as in Theorem~\ref{thm:fqcount}, $\nu_{2i-1}=\mu_i$ and
$\nu_{2i}=\F^{-1}\mu_i$. These are Fourier quasicrystals with support and spectrum in
$\Lambda$, and part~(i) is the last assertion of Theorem~\ref{thm:fqcount}. Part~(ii)
follows from \eqref{eq:fqlayers} and the linear independence of the $\nu_k$. For
part~(iii), the norms $\norm{\nu_{2i-1}}_{(N)}$ and $\norm{\nu_{2i}}_{(N)}$ on $\Lambda$ are
equal to $\norm{\mu_i}_{(N)}$ on $(\mathcal C_i,A_i)$, which is finite for $N=s_i+3$ and
infinite for $N=s_i-1$ by Lemma~\ref{lem:strongorder}, since $\mu_i=\mu_{R_0}$ with
$R_0(1,1)\ne0$.
\end{proof}

\begin{remark}\label{rem:fqcount}
(a) No random choices are made: the primes, the sheet numbers, the parameters
(outside countable sets) and the radii are chosen by deterministic conditions,
although the existence of suitable radii is obtained by compactness. The
formal proof of the existence statement in Theorem~\ref{thm:D}(i)
\cite{Mar26,PalStr} uses a set of the same kind, with a different schedule of primes,
sheet numbers and parameters; there too the radii come from a compactness statement
and are selected by classical choice, so the formal witness is not given by an
algorithm.
(b) The set $\Lambda$ is not separated at a polynomial rate: it contains the cone
$\mathcal C_0=C_\beta/c$, and since $\beta$ is a Liouville number, distinct points
$k+\beta n$ of $C_\beta$ can be closer than any power of their size. This is consistent
with Question~\ref{q:separated}. The atoms of a single block, on the other hand, are
separated at a polynomial rate by Lemma~\ref{lem:sheets}(v), and the clusters of
Lemma~\ref{lem:sheets}(iv) consist of atoms at mutual distances of order
$|x|^{-1}$, bounded below by Lemma~\ref{lem:sheets}(v).
(c) Theorem~\ref{thm:fqcount} determines the space of Fourier quasicrystals on
$\Lambda$, not the space $\M_\Lambda$ of all crystalline measures, which might be larger;
see Question~\ref{q:both}.
\end{remark}

%% file: countable_crystalline_measures_v3 2/sec4_blocks.tex
\section{One-dimensional blocks of prescribed Hermite order}\label{sec:blocks}

We now turn to the second part of the paper, on all crystalline measures.
Sections~\ref{sec:blocks} and~\ref{sec:exhaustion} prove Theorems~\ref{thm:A}
and~\ref{thm:B}; the notation is independent of that of Section~\ref{sec:fqcount}.
In this section we construct, for all positive integers $P$ and $R$, a symmetric
locally finite set $C(P,R)$ which avoids $[-R+\frac12,R-\frac12]$ and carries,
up to scalars, exactly one crystalline measure, whose Hermite order lies between
$P$ and $18P+4$. The point is that the Hermite order and the inner radius can be
chosen independently. Figure~\ref{fig:block} shows such a block. Heuristically,
the clusters of atoms near the half-integers imitate derivatives of Dirac masses
there, as in \eqref{eq:toy}, and the speed at which the clusters tighten
determines the Hermite order; Theorem~\ref{thm:rapid} below makes this precise.
As in Kolountzakis's construction \cite[Section~2]{Kol16}, the gap around the
origin is produced by a finite-dimensional argument (Lemma~\ref{lem:holes}).

\subsection{Half-endpoint carriers}
For a sequence $\gamma=(\gamma_j)_{j\ge1}$ of distinct numbers in $(0,\frac12)$
put
\[
 L_\gamma=\{n\pm\gamma_j:\ j\ge1,\ n\in\Z,\ |n|\ge j\}.
\]
This set is locally finite because of the condition $|n|\ge j$: the cell
$[n,n+1)$ contains at most $2(|n|+2)$ of its points. If $\gamma_j\to\frac12$, it is
not uniformly discrete: as the cells move outward, they contain increasingly
tight finite clusters around the half-integers, formed by the points $n+\gamma_j$
and $n+1-\gamma_j$; there is no accumulation in any bounded interval.

For positive integers $P$ and $k$ we fix the parameters
\begin{equation}\label{eq:blockparams}
 b=1+\frac1{6P},\quad Q=2^{64}k,\quad d=6P\log Q,\quad
 \eps_j=\tfrac1{16}e^{-db^j},\quad \gamma_j=\tfrac12-\eps_j\quad(j\ge1),
\end{equation}
and the \emph{head phases} $\beta_j=(2j-1)/(4k)$, $1\le j\le k$. Note that
$b/(b-1)=6P+1$, that $\eps_1=\frac1{16}Q^{-(6P+1)}\le2^{-452}$, that
$\eps_{j+1}/\eps_j=Q^{-b^j}\le2^{-64}$, and that $\eps_1<\frac1{4k}$, so that all
the $\beta_j$ and $\gamma_j$ are distinct. Let
$\gamma'=(\beta_1,\dots,\beta_k,\gamma_1,\gamma_2,\dots)$; thus in $L_{\gamma'}$ the
phase $\beta_j$ occurs in the cells $|n|\ge j$ and the phase $\gamma_j$ in the
cells $|n|\ge k+j$.

The analytic input of the construction is the following theorem, which is
proved in Appendix~\ref{app:rapid}.

\begin{theorem}\label{thm:rapid}
Let $P,k\ge1$ and let $\gamma,\gamma'$ be as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\M_{L_\gamma}$ is one-dimensional; it is spanned by an odd measure $\mu$
      with $\F\mu=-\ii\mu$.
\item $\M_{L_\gamma}\cap H_{-p}=\{0\}$ for $1\le p\le P$.
\item $\M_{L_\gamma}\subset H_{-(18P+2)}$.
\item \textup{(Head removal.)} There is a linear bijection
      $\mathcal R:\M_{L_{\gamma'}}\to\M_{L_\gamma}$ such that $\mathcal R$ maps
      $V_p(L_{\gamma'})$ into $V_p(L_\gamma)$ and $\mathcal R^{-1}$ maps
      $V_p(L_\gamma)$ into $V_{p+2}(L_{\gamma'})$, for every integer $p\ge0$.
\item \textup{(Finite heads carry nothing.)} If $w$ belongs to the space $W_k$
      of \eqref{eq:Wk} below and neither $w$ nor $\F w$ has mass at the points
      $n\pm\beta_j$ with $j\le k$ and $|n|<j$, then $w=0$.
\end{enumerate}
\end{theorem}

Here $\mathcal R$ is built from finitely many integer translations and
multiplications by a trigonometric polynomial (Section~\ref{subsec:rapidproof}), so
it preserves every $H_{-p}$ and preserves strong temperedness on both sides; the
content of~(d) is that its inverse loses at most two Hermite orders.

\subsection{Outline of the proof of Theorem~\ref{thm:rapid}}\label{subsec:rapidproof}
The proof is given in Appendix~\ref{app:rapid}; we describe its structure here.
Part~(e) concerns finitely many lattice combs and is proved by a triangularity
argument: in suitable coordinates the conditions on $w$ and on $\F w$ are
complementary triangular systems, and a determinant computation shows that they
admit only $w=0$ (Lemma~\ref{lem:finitecap}). Parts~(a)--(c) are proved in Zak
coordinates. After a shift by $\frac12$, the Zak transform of $T\in\M_{L_\gamma}$ is a
compactly supported distribution $V$ on a small square, and the atoms of $T$ and
of $\F T$ become point masses on the grid $\{0,\pm\eps_j\}^2$. We test $V$ against
products of the Newton-type functions $\cos(\pi t)D_i(t)$ and $\sin(\pi t)D_i(t)$,
where $D_i=\prod_{l\le i}(1-\cos2\pi t-a_l)$ and $a_l=1-\cos2\pi\eps_l$ vanishes at
the first $i$ pairs of points. In the resulting moment arrays the support condition
on $T$ says that the array $\mathbf A$ of $V$ is upper triangular, the support
condition on $\F T$ says that the array $\mathbf B$ of $e^{-2\pi\ii xy}V$ is lower
triangular, and $\mathbf B=E\mathbf A$ for an explicit bounded operator $E$ (the
\emph{gauge}). The proof has four stages.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em]
\item \emph{Uniqueness} (Appendix~\ref{subsec:A-stage1}). With geometric weights
the two triangularity conditions leave a single free parameter: after
elimination they reduce to $\mathcal Ku=0$ for an operator
$\mathcal K=c_0S+\mathcal E$ on $\ell^2(\NN_0)$, where $S$ is the backward shift and
$\norm{\mathcal E}<|c_0|/10$. Hence $\dim\M_{L_\gamma}\le1$.
\item \emph{Exclusion at low order} (Appendix~\ref{subsec:A-stage2}). If
$T\in H_{-p}$, then $V$ has distribution order at most $2p$, and when
$6p<b/(b-1)=6P+1$ this allows moments with weights $\prod_{l\le i}\eps_l$, which
shrink as fast as the clusters. In these weights the relevant part of $E-I$
carries a factor $\eps_{i+1}^2$, which is small compared with the coupling
$\tan(\pi\eps_{i+1})$ created by the support conditions, and a contraction argument
gives $T=0$. This is~(b).
\item \emph{Construction} (Appendix~\ref{subsec:A-stage3}). Keeping only the first
$N$ phases and adding the half-integers outside $[-N+\frac12,N-\frac12]$ gives a
finite system, whose space of crystalline measures is a line spanned by a
combination $T_N$ of lattice combs. Its moments decay like $\prod_{l\le m}\eps_l$
uniformly in $N$, and an interpolation argument converts this into
$\sup_N\norm{T_N}_{-(2L+2)}<\infty$ whenever $b^L>4$. A weak limit is a nonzero
element of $\M_{L_\gamma}$; with $L=9P$ this gives~(a) and~(c).
\item \emph{Head transfer} (Appendix~\ref{subsec:A-stage4}). The map $\mathcal R$ in~(d)
is the composition of an operator $\sum_{|l|\le k}c_l\tau_l$, whose symbol has simple
zeros exactly at $e^{\pm2\pi\ii\beta_j}$, $j\le k$, with multiplication by the
trigonometric polynomial with the same coefficients. Each factor has a right
inverse built from bounded Green sequences that loses one Hermite order, and a
finite correction in $W_k$, controlled by~(e), makes the inverse exact.
\end{enumerate}
The parameters \eqref{eq:blockparams} enter as follows: in~(b) through the
condition $6p<b/(b-1)$, and in~(c) through $b^L>4$ with $L=9P$, since
$b^{9P}=(1+\frac1{6P})^{9P}\ge(\frac76)^9=40353607/10077696>4$ by the monotonicity
of $(1+1/x)^x$. The arguments are also carried out in the formal development
\cite{MS26} (Appendix~\ref{app:lean}). For odd $k\le11$ we have, in addition,
checked~(e) by computing the rank of the corresponding $4k^2\times4k^2$ matrix
exactly, modulo a prime $p\equiv1\pmod{16k^2}$; this is not needed for the proof.

\subsection{Exchanging finitely many holes}
Let $k\ge1$. The points $n\pm\beta_j$, $n\in\Z$, $j\le k$, form the lattice coset
$G_k=\{x_m=(m+\frac12)/(2k):m\in\Z\}$. Let
\begin{equation}\label{eq:Wk}
 W_k=\Span\Bigl\{\sum_{n\in\Z}e^{2\pi\ii nb}\delta_{n+a}:\ a,b\in\{\pm\beta_j:j\le k\}\Bigr\}.
\end{equation}
These modulated translated combs are crystalline with support and spectrum in
$G_k$, since the Fourier transform of $\sum_ne^{2\pi\ii nb}\delta_{n+a}$ has mass
$e^{-2\pi\ii a(\ell+b)}$ at $\ell+b$. One checks that $\dim W_k=4k^2$, that
$W_k\subset H_{-1}$, and that $W_k$ consists of the measures
$\sum_mc_m\delta_{x_m}$ with $c_{m+4k^2}=-c_m$.

\begin{lemma}\label{lem:holes}
Let $Y\subset\R\setminus G_k$ be locally finite, let $H^0,H^1\subset G_k$ be
finite sets with $\#H^0=\#H^1=2k^2$, and put $\Lambda^j=(G_k\setminus H^j)\cup Y$.
Assume that, for $j=0,1$, the map $\mathcal L_j:W_k\to\C^{H^j}\times\C^{H^j}$
recording the masses of $w$ and of $\F w$ at the points of $H^j$ is injective.
Then there is a linear bijection $\M_{\Lambda^0}\to\M_{\Lambda^1}$ which maps
$V_p(\Lambda^0)$ onto $V_p(\Lambda^1)$ for every $p\ge1$. In particular
$r_p(\Lambda^0)=r_p(\Lambda^1)$ for all $p\ge1$.
\end{lemma}

\begin{proof}
Since $\dim W_k=4k^2$, the maps $\mathcal L_j$ are bijective. For
$T\in\M_{\Lambda^0}$ let $\mathcal E_1T\in\C^{H^1}\times\C^{H^1}$ record the masses
of $T$ and $\F T$ at $H^1$, and put $S_1T=T-\mathcal L_1^{-1}\mathcal E_1T$. Then
$S_1T$ and $\F S_1T$ have no mass at $H^1$, and they are supported in
$G_k\cup Y$; hence $S_1T\in\M_{\Lambda^1}$. Define $S_0:\M_{\Lambda^1}\to\M_{\Lambda^0}$
symmetrically. The difference $S_0S_1T-T$ lies in $W_k$ and has no mass, on
either side, at $H^0$, so it vanishes by the injectivity of $\mathcal L_0$;
similarly $S_1S_0=I$. Finally, each mass is a continuous functional on $H_{-p}$
(pair with a fixed bump function), and $W_k\subset H_{-1}$, so $S_0$ and $S_1$
preserve $V_p$ for $p\ge1$. (The norms of these maps may grow rapidly with $k$;
only the qualitative preservation of each $V_p$ is used.)
\end{proof}

We apply the lemma with the triangular holes
$H^0=\{n\pm\beta_j:j\le k,\ |n|<j\}$ and the central holes
$H^1=\{n\pm\beta_j:j\le k,\ |n|\le R-1\}$, where $k=2R-1$. Injectivity of
$\mathcal L_0$ is Theorem~\ref{thm:rapid}(e). For $\mathcal L_1$, note that
$H^1=\{x_m:m\in I_0\}$ with $I_0=\{-k^2,\dots,k^2-1\}$, and that the elements of
$W_k$ are determined by $(c_m)_{-k^2\le m<3k^2}$. If $w=\sum c_m\delta_{x_m}\in W_k$
has no mass on $H^1$, then $c_m=0$ for $m\in I_0$, and by Poisson summation the
mass of $\F w$ at $x_s$ is
$\frac1{2k}\sum_{m\in I_1}e^{-2\pi\ii(m+1/2)(s+1/2)/(4k^2)}c_m$ with
$I_1=\{k^2,\dots,3k^2-1\}$. Requiring these to vanish for $s\in I_0$ gives a
square system which, after removing nonzero row and column factors, has
Vandermonde matrix $(z_m^{\,s+k^2})_{s\in I_0,m\in I_1}$ with distinct nodes
$z_m=e^{-2\pi\ii m/(4k^2)}$, $m\in I_1$. Hence $c=0$ and $\mathcal L_1$ is
injective. (This matrix is extremely ill-conditioned, as its nodes fill only
half of the unit circle; its invertibility is exact, not numerical.)

\subsection{The blocks}
For positive integers $P,R$ put $k=2R-1$, take the parameters
\eqref{eq:blockparams}, and let
\begin{equation}\label{eq:block}
 C(P,R)=\{n\pm\beta_j:\ 1\le j\le k,\ |n|\ge R\}\cup
 \{n\pm\gamma_j:\ j\ge1,\ |n|\ge k+j\}.
\end{equation}

\begin{proposition}\label{prop:block}
For all positive integers $P,R$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\M_{C(P,R)}=\C\mu_{P,R}$ for a nonzero $\mu_{P,R}$ with
      $\F\mu_{P,R}=\zeta\mu_{P,R}$, $\zeta^4=1$.
\item $C(P,R)\cap[-R+\frac12,R-\frac12]=\varnothing$.
\item $\M_{C(P,R)}\cap H_{-p}=\{0\}$ for $1\le p\le P$, and
      $\mu_{P,R}\in H_{-(18P+4)}$.
\item $\#\bigl(C(P,R)\cap[-r,r]\bigr)\le32(1+r)^2$ for $r\ge0$.
\item The set of phases $\Theta\subset(-\frac12,\frac12)$ of $C(P,R)$ has
      closure $K=\Theta\cup\{\frac12\}$ in $\R/\Z$; $K$ is countable, its only
      accumulation point is $\frac12$, and $K\cap(-\frac1{4k},\frac1{4k})=\varnothing$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:rapid}(a)--(c), $\M_{L_\gamma}$ is a line contained in
$H_{-(18P+2)}$ which meets $H_{-p}$ only in $0$ for $p\le P$. By
Theorem~\ref{thm:rapid}(d), $\M_{L_{\gamma'}}$ is a line contained in
$H_{-(18P+4)}$, again meeting $H_{-p}$ only in $0$ for $p\le P$, since
$\mathcal R$ is injective and preserves Hermite orders. Now
$L_{\gamma'}=(G_k\setminus H^0)\cup Y$ and $C(P,R)=(G_k\setminus H^1)\cup Y$ with
$Y=\{n\pm\gamma_j:|n|\ge k+j\}$ and $H^0,H^1$ as above, and
$\#H^0=\#H^1=2k^2$. Lemma~\ref{lem:holes} transfers (i) and (iii) to $C(P,R)$;
the line is invariant under $\F$ because $C(P,R)$ is symmetric
(Proposition~\ref{prop:covariance}(b)), and $\F^4=I$. Points of the first set in
\eqref{eq:block} satisfy $|x|\ge R-\beta_k>R-\frac12$, and points of the second
satisfy $|x|>k+\frac12\ge R$, which gives~(ii). For~(iv), points of the first
set in $[-r,r]$ exist only if $k<2r$, and there are at most $2k(2r+2)$ of them;
points of the second set satisfy $j\le r+1$, and there are at most $4(r+1)^2$
of them. Finally (v) holds because $\gamma_j\to\frac12$, $\pm\frac12$ coincide
on $\R/\Z$, and $\beta_1=\frac1{4k}$ is the smallest phase.
\end{proof}

%% file: countable_crystalline_measures_v3 2/sec5_exhaustion.tex
\section{The construction and complete exhaustion}\label{sec:exhaustion}

\subsection{The construction}
Fix a sequence $(P_i)_{i\ge1}$ of positive integers, the \emph{profile}. For
integers $R_i\ge2^i$, chosen below, let
\[
 C_i=C(P_i,R_i),\qquad k_i=2R_i-1,
\]
and let $\mu_i$ span $\M_{C_i}$, with $\F\mu_i=\zeta_i\mu_i$
(Proposition~\ref{prop:block}). Thus
\begin{equation}\label{eq:inputlines}
 \C\mu_i\cap H_{-p}=\{0\}\quad(p\le P_i),\qquad\mu_i\in H_{-(18P_i+4)}.
\end{equation}
Let $\Theta_i\subset(-\frac12,\frac12)$ be the set of phases of $C_i$, and
$K_i=\Theta_i\cup\{\frac12\}\subset\R/\Z$ its closure; we fix an enumeration
$\Theta_i=\{\theta_{i,1},\theta_{i,2},\dots\}$.

For $s=(s_i)\in[1,2]^{\NN}$ we use \emph{labels} $\ell=(i,\sigma)$, $i\ge1$,
$\sigma\in\{+,-\}$; we call $i$ the \emph{index} of $\ell$, write
$\ell^*=(i,-\sigma)$, and put
\begin{equation}\label{eq:labels}
 t_{i,+}=s_i,\quad t_{i,-}=s_i^{-1},\quad
 \Gamma_\ell=t_\ell C_i,\quad e_\ell=D_{t_\ell}\mu_i,\quad
 \Lambda=\bigcup_\ell\Gamma_\ell
\end{equation}
(Figure~\ref{fig:overlay}). Then $\supp e_\ell\subseteq\Gamma_\ell$ and, since
$\F D_t=D_{1/t}\F$,
\begin{equation}\label{eq:Feb}
 \F e_\ell=\zeta_ie_{\ell^*},
\end{equation}
so $e_\ell\in\M_\Lambda$. We also use the periodic sets
\[
 \widetilde K_\ell=(K_i+\Z)/t_\ell\subset\R,\qquad\text{of period }\varpi_\ell=1/t_\ell .
\]
The set $\widetilde K_\ell$ contains $\Gamma_{\ell^*}=C_i/t_\ell$, but it is much
larger, and it contains the \emph{seam} $(\Z+\frac12)/t_\ell$, which does not meet
$\Lambda$. The union of the $\widetilde K_\ell$ may be dense.

\begin{theorem}\label{thm:exhaust}
For every profile $(P_i)$ there are deterministic integers $R_i\ge2^i$ and a
measurable set $\Omega\subset[1,2]^{\NN}$ of product measure at least $13/16$
such that for every $s\in\Omega$ the sets $\Gamma_\ell$ are pairwise disjoint,
$\Lambda$ is symmetric and locally finite, and the following holds. If $p\ge1$
and $T\in V_p(\Lambda)$, then for every label $\ell=(i,\sigma)$ there is
$c_\ell\in\C$ with
\begin{equation}\label{eq:components}
 \F^{-1}\bigl(\F T\,|_{\Gamma_\ell}\bigr)=c_\ell\,e_{\ell^*},\qquad
 c_\ell=0\ \text{whenever}\ P_i\ge6p .
\end{equation}
If moreover only finitely many $i$ satisfy $P_i<6p$, then
$T=\sum_\ell c_\ell e_{\ell^*}$, a finite sum.
\end{theorem}

Here $\F T|_{\Gamma_\ell}$ is the restriction of the measure $\F T$ to the set
$\Gamma_\ell$; that it is a tempered distribution is part of the proof.

\subsection{Strategy of the proof}\label{subsec:strategy}
Theorem~\ref{thm:exhaust} turns into countable dimension through one implication,
which we state first. Fix $T\in V_p(\Lambda)$, write $S=\F T$, and call
$U_\ell=\F^{-1}(S|_{\Gamma_\ell})$ the \emph{component} of $T$ on the label $\ell$. Then
\[
 T\in H_{-p}\ \Longrightarrow\ U_\ell\in H_{-6p}\ \text{for every }\ell
 \ \ \text{(Lemma~\ref{lem:selectors})},\qquad
 U_\ell=c_\ell e_{\ell^*}\ \text{and}\ P_i\ge6p\ \Longrightarrow\ c_\ell=0,
\]
because $\C e_{\ell^*}\cap H_{-6p}=\{0\}$ when $6p\le P_i$. When $P_i\to\infty$, only
finitely many components survive at each fixed order, so $T$ is a finite
combination of the $e_\ell$; and the generators admitted at order $p$, those with
$18P_i+4\le p$, make the layer dimensions unbounded (Corollary~\ref{cor:exhaust}).
The hard part is to justify the phrase ``component of $T$'': the restriction
$S|_{\Gamma_\ell}$ must be a tempered distribution, and its inverse Fourier transform
must live on the reciprocal block $\Gamma_{\ell^*}$, without additional distributions
at the seam. A priori $T$ is an arbitrary tempered distribution, and nothing
prevents its masses on different blocks from conspiring to form a new crystalline
measure; ruling this out is the content of the proof. It has a preparatory step
and three main steps.

\emph{Step~0: splitting.} The points of different blocks are separated at a
polynomial rate; this is where the random scales $s_i$ are first used. Smooth
selectors then cut $S$ into its restrictions $S_\ell$ to the sets $\Gamma_\ell$, at
the cost of a fixed loss of Hermite order, and give
$T=\sum_{i\le M}U_\ell+U_{>M}$ with $U_\ell=\F^{-1}S_\ell$, where $U_{>M}$ comes from
the blocks of index $>M$. Nothing is known yet about where $U_\ell$ lives.

\emph{Step~1: isolating a block up to the seam.} Multiply $T$ by a smooth function
$G_M$ which vanishes on the first $M$ blocks and whose Fourier coefficients have
mean one. Then $G_MT$ lives beyond the next gap, which is far away, while
$\F(G_MT)$ is a combination of translates of $S$. Because the scales are random,
no translate of an atom accidentally lands on another atom (nonresonance), and
this leaves a convolution identity for the masses of $S_\ell$. It shows that $U_\ell$
is supported in its periodic set $\widetilde K_\ell$, up to a polynomial whose
coefficients are antiperiodic: a residue created by the accumulation at the
seam.

\emph{Step~2: removing the residues.} Antiperiodic terms change sign under
translation by half a period, while everything supported in the sets
$\widetilde K_{\ell'}$ is unaffected by suitable translations. Using Kronecker's
theorem we choose two large translations that agree, modulo all periods, except
at the block under consideration, where they differ by half a period. Comparing
the two isolates the leading coefficient of the residue and shows that it is
supported in $\widetilde K_\ell$. The error is controlled because the translated
test functions stay inside the large gap before the next block.

\emph{Step~3: recovering the atoms.} Shrinking test functions at the points of
$\widetilde K_\ell$ show that $U_\ell$ has the same masses as $T$ on $\Gamma_{\ell^*}$
and nothing at the remaining points of $\widetilde K_\ell$, in particular nothing at
the seam. Thus $U_\ell$ is a crystalline measure on one rescaled block, and
Proposition~\ref{prop:block} identifies it.

\emph{Order of choices.} Every step produces error terms that must tend to zero.
All of them are paid for by the gaps: the inner radius $R_{M+1}$ is chosen after
all the parameters of stage $M$ have been fixed, and so large that the error terms
of stage $M$ are at most $2^{-M}$. The probabilistic events used (separation,
nonresonance, Kronecker nets) have probability bounds that hold for every
continuation of the sequence of radii; this is why a single deterministic sequence
$(R_i)$ and a set of scales of positive measure can be chosen. The proofs of the
technical lemmas, the construction of the parameters, and a full table of the
parameters are in Appendix~\ref{app:sec5}.

Table~\ref{tab:objects} lists the objects attached to a label $\ell=(i,\sigma)$, and
Table~\ref{tab:choices} the three choices that define $\Lambda$.

\begin{table}[!ht]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}}
\hline
Object & Role & What is known about its support\\
\hline
$\Gamma_\ell=t_\ell C_i$ & dilated block; carries $e_\ell$ & by definition\\
$\widetilde K_\ell=(K_i+\Z)/t_\ell$ & periodic set containing $\Gamma_{\ell^*}$ and the seam $(\Z+\frac12)/t_\ell$ & by definition\\
$S_\ell=\chi_{\{\ell\}}\F T$ & restriction of $\F T$ to $\Gamma_\ell$ (Step~0) & contained in $\Gamma_\ell$\\
$U_\ell=\F^{-1}S_\ell$ & component of $T$ on $\ell$ & unknown after Step~0; in $\widetilde K_\ell$ up to the residue after Step~1; in $\widetilde K_\ell$ after Step~2; atomic on $\Gamma_{\ell^*}$ after Step~3\\
$W_\ell$, $v_{\ell,r}$ & $U_\ell=W_\ell+\sum_rx^rv_{\ell,r}$ \eqref{eq:residue}; $v_{\ell,r}$ is the residue at the seam & $W_\ell$ in $\widetilde K_\ell$; $v_{\ell,r}$ antiperiodic, shown to be supported in $\widetilde K_\ell$ in Step~2\\
\hline
\end{tabular}
\caption{The objects attached to a label $\ell=(i,\sigma)$.}\label{tab:objects}
\end{table}

\begin{table}[!ht]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}}
\hline
Choice & Role & When it is chosen\\
\hline
$P_i$ & Hermite order of the $i$-th block, between $P_i$ and $18P_i+4$ & given (the profile)\\
$R_i$ & inner radius of the $i$-th block; keeps $\Lambda$ locally finite, and the gap before the block pays for all errors of stage $i-1$ & after all parameters of stage $i-1$\\
$s_i$ & scale of the $i$-th block; separates blocks (Lemma~\ref{lem:separation}) and prevents resonances (Lemma~\ref{lem:nonres}) & at random, in a set $\Omega$ of probability at least $\frac{13}{16}$\\
\hline
\end{tabular}
\caption{The three choices defining $\Lambda$. The auxiliary parameters of stage
$M$ (cutoffs, probe radii, translations) depend only on $R_1,\dots,R_M$
(Proposition~\ref{prop:parameters} and Table~\ref{tab:parameters}).}\label{tab:choices}
\end{table}

\subsection{Tools}\label{subsec:tools}
For $t>0$ the dilation $D_t$ is bounded with bounded inverse on $H_{-p}$ for
every integer $p$, with constants uniform for $t$ in compact subsets of
$(0,\infty)$; this follows from the norm equivalence of Section~\ref{sec:prelim},
$xD_t=tD_tx$, $\partial D_t=t^{-1}D_t\partial$, and duality. Hence
$e_\ell\in H_{-(18P_i+4)}$ and $\C e_\ell\cap H_{-p}=\{0\}$ for $p\le P_i$.

By Proposition~\ref{prop:block}(ii) and~(iv) and $R_i\ge2^i$, only
$O(\log(2+r))$ blocks meet $[-r,r]$, even after dilation by $t_\ell\in[\frac12,2]$,
and each contributes $O((1+r)^2)$ points. Thus $\Lambda$ is locally finite for
every choice of radii and scales, with
$\#(\Lambda\cap[-r,r])=O((1+r)^2\log(2+r))$, uniformly over all sequences
$(R_i)$ with $R_i\ge2^i$.

\begin{lemma}[Separation]\label{lem:separation}
Let $(R_i)$ be any sequence with $R_i\ge2^i$. For almost every $s$ there is
$c_s\in(0,1]$ such that
\begin{equation}\label{eq:crosssep}
 |x-y|\ge c_s(1+|x|+|y|)^{-6}\qquad(x\in\Gamma_\ell,\ y\in\Gamma_{\ell'},\ \ell\ne\ell').
\end{equation}
\end{lemma}

In particular the sets $\Gamma_\ell$ are pairwise disjoint for almost every $s$.
Within one block the atoms coalesce, and no separation is claimed there.

\begin{lemma}[Selectors]\label{lem:selectors}
Assume \eqref{eq:crosssep}. For every set $E$ of labels there is
$\chi_E\in C^\infty(\R)$ which equals $1$ on a neighbourhood of
$\bigcup_{\ell\in E}\Gamma_\ell$ and $0$ on a neighbourhood of
$\bigcup_{\ell\notin E}\Gamma_\ell$, with
$|\chi_E^{(j)}(x)|\le C_{j,s}(1+|x|)^{6j}$ for all $j$, where $C_{j,s}$ does not
depend on $E$. Consequently
\begin{equation}\label{eq:selector}
 \norm{\chi_EU}_{-6p}\le C_{p,s}\norm U_{-p}\qquad(U\in H_{-p}),
\end{equation}
uniformly in $E$.
\end{lemma}

\emph{Splitting.} For $T\in V_p(\Lambda)$ write $S=\F T$, $S_\ell=\chi_{\{\ell\}}S$,
$U_\ell=\F^{-1}S_\ell$, and, with $E_M$ the set of labels of index $>M$,
$S_{>M}=\chi_{E_M}S$ and $U_{>M}=\F^{-1}S_{>M}$. Since $S$ is locally atomic on
$\Lambda$, $S_\ell$ is the restriction of the measure $S$ to $\Gamma_\ell$, and
$S_{>M}$ its restriction to the blocks of index $>M$. Since
$\sum_{\ell\notin E_M}\chi_{\{\ell\}}+\chi_{E_M}=1$ near $\Lambda$,
\begin{equation}\label{eq:finitesplit}
 T=\sum_{\ell\notin E_M}U_\ell+U_{>M},\qquad
 \norm{U_\ell}_{-6p}+\norm{S_{>M}}_{-6p}\le C_{p,s}\norm T_{-p}.
\end{equation}
The measure $S_{>M}$ is supported in $\{|x|>(R_{M+1}-\frac12)/2\}$. For
$\theta\in\Theta_i$ (an isolated point of $K_i$), the masses $c_{\ell,\theta}(n)$ of
$S_\ell$ at the points $t_\ell(n+\theta)$ satisfy
\begin{equation}\label{eq:orbitgrowth}
 |c_{\ell,\theta}(n)|\le C_{p,s,\ell,\theta}\norm T_{-p}(1+|n|)^{12p},
\end{equation}
as one sees by testing $S_\ell\in H_{-6p}$ against translates of a fixed bump
narrower than the distance from $\theta$ to $K_i\setminus\{\theta\}$.

\emph{Annihilators.} For each $i$ choose a nonnegative smooth $1$-periodic
function $g_i$ of mean one whose zero set is exactly $K_i+\Z$ (normalize a sum of
flat positive bumps on the complementary intervals). Its Fourier coefficients
$a_i(m)$ decay faster than any power, $a_i(0)=1$, and $g_i(t_\ell x)$ vanishes
exactly on $\widetilde K_\ell$. At stage $M$ put
\begin{align}
 G_M(x)&=\prod_{i\le M}g_i(s_ix)\,g_i(x/s_i)
 =\sum_{k\in\Z^{2M}}A_M(k)e^{2\pi\ii\omega_kx},\label{eq:annexp}\\
 A_M(k)&=\prod_{i\le M}a_i(k_{i,+})a_i(k_{i,-}),\qquad
 \omega_k=\sum_{i\le M}\bigl(k_{i,+}s_i+k_{i,-}/s_i\bigr).\nonumber
\end{align}
The coefficients $A_M(k)$ decay faster than any power of $|k|$, and the
derivatives of $G_M$ are bounded uniformly for $(s_1,\dots,s_M)\in[1,2]^M$. Every
point of $\Gamma_\ell$ with $\ell$ of index $\le M$ lies in $\widetilde K_{\ell^*}$
and is a zero of a factor of $G_M$, so $G_MT$ is supported in the union of the
blocks of index $>M$. The series $\F(G_MT)=\sum_kA_M(k)\tau_{-\omega_k}S$
converges absolutely in $H_{-p}$.

\emph{Nonresonance.} The \emph{catalogue} of stage $M$ consists of the targets
$z=t_\ell(n+\theta_{i,j})$ with $\ell=(i,\sigma)$, $i\le M$, $j\le M$ and $|n|\le M$; a
target that is not a point of $\Lambda$ carries mass zero. Let $d_M>0$ be the
minimum, over $i,j\le M$, of the distances of $\theta_{i,j}$ from
$K_i\setminus\{\theta_{i,j}\}$ and from $0$ in $\R/\Z$. For a target
$z=t_\ell(n+\theta)$, a point $y\in\Lambda$ and $k\in\Z^{2M}$, the pair $(y,k)$ is
\emph{expected} if $y=t_\ell(n'+\theta)\in\Gamma_\ell$ and all coordinates of $k$
vanish except $k_{i,\sigma}=n-n'$; then $y+\omega_k=z$.

\begin{lemma}[Nonresonance]\label{lem:nonres}
Let $M\ge1$ and fix $R_1,\dots,R_M$. There are $c_M\in(0,1]$ and
$\beta_M=2(M+1)(2M+6)$, depending only on $R_1,\dots,R_M$ and on the profile,
such that for every deterministic continuation $(R_i)_{i>M}$ with $R_i\ge2^i$ the
event $\mathsf A_M$ that
\begin{equation}\label{eq:nonres}
 |y+\omega_k-z|\ge c_M(1+L)^{-\beta_M}
\end{equation}
for every dyadic $L\ge1$, every target $z$, every $k$ with $\norm k_\infty\le L$
and every $y\in\Lambda$ such that $(y,k)$ is not expected, has probability at
least $1-2^{-M-4}$.
\end{lemma}

\emph{An example.} The simplest instance of Lemma~\ref{lem:nonres} involves a single
block $i$, its two reciprocal sectors $\Gamma_{(i,+)}=s_iC_i$ and
$\Gamma_{(i,-)}=C_i/s_i$, and a target $z=s_i(n+\theta)$ in the first. In Step~1,
$\F(G_MT)$ is a combination of translates of $S$ by the frequencies $\omega_k$. The
translate of an atom $y=s_i(n'+\theta)$ of the same sector, with the same phase, by
$\omega=(n-n')s_i$ lands exactly on $z$; these expected pairs produce the convolution
identity \eqref{eq:convzero} below. The translate of an atom $y=u/s_i$ of the
reciprocal sector by $\omega=ms_i$ lands at distance
$|u/s_i+(m-n-\theta)s_i|$ from $z$. After multiplication by $s_i$ this is
$|u+(m-n-\theta)s_i^2|$, whose derivative in $s_i\in[1,2]$ has modulus at least
$2|m-n-\theta|\ge2\operatorname{dist}(\theta,\Z)>0$; so the probability that the
distance is less than $\varepsilon$ is at most $2\varepsilon/\operatorname{dist}(\theta,\Z)$.
At scale $L$ only polynomially many pairs $(y,k)$ matter, and the sublevel
estimate of Appendix~\ref{app:sec5} gives the analogous bound when several scales
are involved; this yields Lemma~\ref{lem:nonres}. We do not know an explicit choice
of the scales that avoids all resonances (Remark~\ref{rem:constants}).

\emph{Antiperiodic remainders.} We will meet distributions that satisfy an
antiperiodic difference equation off a periodic set.

\begin{lemma}[Antiperiodic lift]\label{lem:lift}
Let $\varpi\in[\frac12,2]$, let $\Pi\subset\R$ be closed and $\varpi$-periodic,
and let $U\in H_{-q}$ satisfy $(\tau_\varpi+I)^{\Delta+1}U=0$ on $\R\setminus\Pi$.
Then
\begin{equation}\label{eq:lift}
 U=W+\sum_{r=0}^{\Delta}x^rv_r,\qquad\supp W\subseteq\Pi,\qquad
 \tau_\varpi v_r=-v_r,
\end{equation}
where the $v_r$ are obtained from $U$ by a continuous linear operation depending
only on $\varpi$ and $\Delta$, not on $\Pi$. The $v_r$ lose only polynomially many
Hermite orders: for $q=6p$ and $\Delta\le12p$ one may take
\begin{equation}\label{eq:liftbound}
 \norm{v_r}_{-m_p}\le C_p\norm U_{-6p},\qquad m_p=1000(p+1)^3 .
\end{equation}
\end{lemma}

The proof, given in Appendix~\ref{app:lift}, uses a cutoff and a periodization;
it does not divide by a flat annihilator. Put $N_p=2m_p+2$.

\emph{The parameters.} Fix a smooth bump $\phi$ supported in $(-1,1)$ and equal
to $1$ near $0$; the \emph{bump of radius $r$ centred at $z$} is
$x\mapsto\phi((x-z)/r)$. Let $\theta_R$ be a smooth function vanishing on
$[-R/4,R/4]$ and equal to $1$ outside $[-R/3,R/3]$, with the usual rescaled
derivative bounds, and let $f_{y,r}^{(d)}(x)=\frac{(x-y)^r}{r!}\phi((x-y)/d)$.

\begin{proposition}\label{prop:parameters}
Fix a profile $(P_i)$. There are deterministic integers $R_i\ge2^i$ and, for each
$M\ge1$, deterministic parameters: a cutoff $L_M\ge M$; radii
$d_M^A,d_M^J\in(0,1/M]$; a smooth partition of unity $(\kappa_{M,j})_{j\le J_M}$ of
$[-M,M]$ by functions whose supports have diameter less than
$\min\{1/M,\min_{i\le M}1/(100k_i)\}$; numbers $1\le\underline h_M\le\overline h_M$
with $6(\overline h_M+M+2)\le R_{M+1}$; and $\eta_M\in(0,1/(1000k_M)]$. There is
also a measurable set $\Omega\subset[1,2]^{\NN}$ with $\mathbb P(\Omega)\ge13/16$
such that every $s\in\Omega$ satisfies \eqref{eq:crosssep}, the sets
$\widetilde K_\ell$ are pairwise disjoint, and for every $M\ge1$ and every $p\le M$,
with $R=R_{M+1}$:
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=2.5em]
\item \emph{Nonresonance.} For every target $z$ of the stage-$M$ catalogue, every
$k$ with $\norm k_\infty\le L_M$ and every $y\in\Lambda$ such that $(y,k)$ is not
expected, $|y+\omega_k-z|\ge10d_M^A$. For every bump $f$ of radius $d_M^A$
centred at a target and every $S\in H_{-p}$,
\begin{equation}\label{eq:fouriertail}
 \Bigl|\sum_{\norm k_\infty>L_M}A_M(k)\,(\tau_{-\omega_k}S)(f)\Bigr|\le2^{-M}\norm S_{-p}.
\end{equation}
\item \emph{Separation of the periodic sets.} For distinct labels $\ell,\ell'$ of
index $\le M$, the sets $\widetilde K_\ell\cap[-M-3,M+3]$ and
$\widetilde K_{\ell'}\cap[-M-3,M+3]$ are at distance at least $10d_M^J$.
\item \emph{Translations.} For every vector $(a_\ell)$, $a_\ell\in[0,2\varpi_\ell)$,
indexed by the labels of index $\le M$, there is $h\in[\underline h_M,\overline h_M]$
with $h-a_\ell\in2\varpi_\ell\Z+[-\eta_M,\eta_M]$ for all these $\ell$. For every such
$h$, every $\varphi=\kappa_{M,j}\psi$ with $\supp\psi\subset[-M,M]$ and
$\norm\psi_{C^{N_p}}\le1$, every $\Delta\le12p$, and all $\varpi_\ell$-antiperiodic
$v_{\ell,r}\in H_{-m_p}$ ($r\le\Delta$) of norm at most $\mathcal A$,
\begin{equation}\label{eq:translation}
 \Bigl|h^{-\Delta}\sum_\ell\sum_{r\le\Delta}(x^rv_{\ell,r})(\varphi(\cdot-h))
 -\sum_\ell v_{\ell,\Delta}(\varphi(\cdot-a_\ell))\Bigr|\le\frac{2^{-M}\mathcal A}{1+J_M}.
\end{equation}
\item \emph{Gaps.} For bumps $f$ of radius $d_M^A$ centred at targets, for
$|h|\le\overline h_M$ and $\psi$ as in \textup{(P3)}, and for $|y|\le M+1$ and
$0\le r\le12p$,
\begin{align}
 \norm{\theta_RG_M\F^{\pm1}f}_p&\le2^{-M},\label{eq:budgetA}\\
 \norm{\theta_R\F^{\pm1}\bigl((\kappa_{M,j}\psi)(\cdot-h)\bigr)}_{6p}&\le\frac{2^{-M}}{1+J_M},\label{eq:budgetB}\\
 \norm{\theta_R\F^{\pm1}f_{y,r}^{(d_M^J)}}_{6p}&\le2^{-M}.\label{eq:budgetJ}
\end{align}
\end{enumerate}
\end{proposition}

We fix $(R_i)$, $\Omega$ and $s\in\Omega$ as in Proposition~\ref{prop:parameters}
from now on, and we abbreviate $f_{y,r}=f_{y,r}^{(d_M^J)}$.

\subsection{Step 1: phase convolution and the seam}\label{subsec:phaseconv}
Let $T\in V_p(\Lambda)$, fix a label $\ell=(i,\sigma)$, a phase $\theta\in\Theta_i$
and an integer $n$, and let $M\ge p$ be so large that $z=t_\ell(n+\theta)$ belongs
to the catalogue of stage $M$. Test $\F(G_MT)$ against the bump $f$ of radius
$d_M^A$ centred at $z$. By (P1), every unexpected translated atom misses the
support of $f$, so the part of $\sum_kA_M(k)(\tau_{-\omega_k}S)(f)$ with
$\norm k_\infty\le L_M$ equals $\sum_{|m|\le L_M}a_i(m)c_{\ell,\theta}(n-m)$, because
all other factors of $A_M(k)$ equal $a_{i'}(0)=1$; the omitted part is bounded by
\eqref{eq:fouriertail}. On the other hand
$\F(G_MT)(f)=(G_MT)(\theta_R\F f)=T(\theta_RG_M\F f)$ with $R=R_{M+1}$, because
$G_MT$ is supported in the union of the blocks of index $>M$, and by
\eqref{eq:budgetA} this is at most $2^{-M}\norm T_{-p}$. Hence the truncated sum
has modulus at most $2^{1-M}\norm T_{-p}$. Letting $M\to\infty$, and using
\eqref{eq:orbitgrowth} and the rapid decay of $a_i$, we obtain
\begin{equation}\label{eq:convzero}
 \sum_{m\in\Z}a_i(m)\,c_{\ell,\theta}(n-m)=0\qquad(n\in\Z,\ \theta\in\Theta_i).
\end{equation}

The left-hand side of \eqref{eq:convzero} is the mass at $t_\ell(n+\theta)$ of
\[
 Z_\ell:=\F\bigl(g_i(t_\ell\,\cdot)\,U_\ell\bigr)=\sum_{m\in\Z}a_i(m)\,\tau_{-mt_\ell}S_\ell ,
\]
where the series converges absolutely in $H_{-6p}$, and pairing with a bump that
isolates $t_\ell(n+\theta)$ from the rest of $t_\ell(K_i+\Z)$ commutes with the
summation. Each term is supported in $t_\ell(K_i+\Z)$, so \eqref{eq:convzero}
shows that $Z_\ell$ vanishes near every isolated point of $t_\ell(K_i+\Z)$: it is
supported in the seam lattice $t_\ell(\Z+\frac12)$. Since $Z_\ell\in H_{-6p}$, it
has order at most $12p$ near each lattice point, so
$Z_\ell=\sum_{m\in\Z}\sum_{r\le12p}c_{m,r}\delta^{(r)}_{t_\ell(m+1/2)}$, and testing
against translated bumps shows that the $c_{m,r}$ grow at most polynomially in
$m$. Since $\F^{-1}(\delta_a^{(r)})=(-2\pi\ii x)^re^{2\pi\ii ax}$, we get
$g_i(t_\ell x)U_\ell=\sum_{r\le12p}x^rw_r$ with
$w_r=(-2\pi\ii)^r\sum_mc_{m,r}e^{2\pi\ii t_\ell(m+1/2)x}$, and
$\tau_{\varpi_\ell}w_r=-w_r$. Since $(\tau_{\varpi_\ell}+I)(x^rw)$ has degree $r-1$ in
$x$ when $w$ is $\varpi_\ell$-antiperiodic,
$(\tau_{\varpi_\ell}+I)^{12p+1}[g_i(t_\ell x)\,U_\ell]=0$. The multiplier
$g_i(t_\ell x)$ is $\varpi_\ell$-periodic, commutes with $\tau_{\varpi_\ell}$, and does
not vanish on $\R\setminus\widetilde K_\ell$. Hence
$(\tau_{\varpi_\ell}+I)^{12p+1}U_\ell=0$ on $\R\setminus\widetilde K_\ell$, and
Lemma~\ref{lem:lift} gives
\begin{equation}\label{eq:residue}
 U_\ell=W_\ell+\sum_{r=0}^{12p}x^rv_{\ell,r},\qquad\supp W_\ell\subseteq\widetilde K_\ell,\qquad
 \tau_{\varpi_\ell}v_{\ell,r}=-v_{\ell,r},\qquad
 \norm{v_{\ell,r}}_{-m_p}\le\mathcal A,
\end{equation}
with $\mathcal A=C_pC_{p,s}\norm T_{-p}$ independent of $\ell$. The large
derivatives of the flat function $g_i$ do not enter these bounds: the lift is
applied to $U_\ell$ after the difference equation has been obtained.

\subsection{Step 2: elimination of the antiperiodic remainders}\label{subsec:elimination}
We show by downward induction on $\Delta=12p,12p-1,\dots,0$ that
$\supp v_{\ell,\Delta}\subseteq\widetilde K_\ell$ for every label $\ell$. Suppose this
holds for all degrees $>\Delta$, and absorb the corresponding terms into $W_\ell$,
so that $U_\ell=W'_\ell+\sum_{r\le\Delta}x^rv_{\ell,r}$ with
$\supp W'_\ell\subseteq\widetilde K_\ell$. Fix a label $\ell_0$ and $\psi\in C_c^\infty$
with $\supp\psi\cap\widetilde K_{\ell_0}=\varnothing$, normalized by
$\norm\psi_{C^{N_p}}\le1$. Let $M$ be large: $\ell_0$ has index at most $M$, $p\le M$,
$\supp\psi\subset[-M,M]$, and $\eta_M$ is smaller than the distance from
$\supp\psi$ to $\widetilde K_{\ell_0}$. By \eqref{eq:finitesplit},
\begin{equation}\label{eq:finiteQ}
 \sum_{\ell\notin E_M}\sum_{r\le\Delta}x^rv_{\ell,r}
 =T-\sum_{\ell\notin E_M}W'_\ell-U_{>M}.
\end{equation}
Let $\varphi=\kappa_{M,j}\psi$ be one of the pieces of $\psi$. For every label
$\ell\ne\ell_0$ of index $\le M$ choose $a_\ell\in[0,2\varpi_\ell)$ such that
$\supp\varphi+a_\ell$ lies in a gap of $\widetilde K_\ell$, at distance at least
$1/(20k_i)$ from it; this is possible since each $\widetilde K_\ell$ has a gap of
length at least $1/(4k_i)$ in every period (Proposition~\ref{prop:block}(v)) and
$\supp\varphi$ has diameter less than $1/(100k_i)$. Put $a_{\ell_0}=0$ in a first
phase vector and $a_{\ell_0}=\varpi_{\ell_0}$ in a second one, the other coordinates
being equal, and let $h,h'$ be the corresponding translations given by (P3).

Pair \eqref{eq:finiteQ} with $\varphi(\cdot-h)$. On the right,
$W'_\ell(\varphi(\cdot-h))=0$ for all $\ell\notin E_M$, because $\supp\varphi+h$ avoids
every $\widetilde K_\ell$ of index $\le M$ (here $\eta_M<1/(20k_i)$ is used);
$T(\varphi(\cdot-h))=0$, because $T$ is locally atomic on $\Lambda$, whose points of
index $\le M$ lie in $\bigcup_\ell\widetilde K_\ell$ and whose other points lie
outside $[-R_{M+1}/3,R_{M+1}/3]\supset\supp\varphi+h$; and
$|U_{>M}(\varphi(\cdot-h))|=|S_{>M}(\theta_R\F^{-1}(\varphi(\cdot-h)))|\le
C_{p,s}\norm T_{-p}2^{-M}(1+J_M)^{-1}$ by \eqref{eq:finitesplit} and
\eqref{eq:budgetB}. The same holds for $h'$. On the left we use
\eqref{eq:translation} for both translations. Subtracting the two resulting
identities, all terms with $\ell\ne\ell_0$ cancel, and since
$v_{\ell_0,\Delta}(\varphi(\cdot-\varpi_{\ell_0}))=-v_{\ell_0,\Delta}(\varphi)$ we obtain
$|v_{\ell_0,\Delta}(\varphi)|\le C\,2^{-M}(1+J_M)^{-1}(\norm T_{-p}+\mathcal A)$.
Summing over the at most $J_M$ pieces gives
$|v_{\ell_0,\Delta}(\psi)|\le C\,2^{-M}(\norm T_{-p}+\mathcal A)$. Letting
$M\to\infty$ gives $v_{\ell_0,\Delta}(\psi)=0$, which completes the induction.
Consequently
\begin{equation}\label{eq:closureloc}
 \supp U_\ell\subseteq\widetilde K_\ell\qquad\text{for every label }\ell.
\end{equation}
Only finite sums and the term $U_{>M}$ were used; no convergence of the series
$\sum_\ell W_\ell$ or $\sum_\ell\sum_rx^rv_{\ell,r}$ is assumed.

\subsection{Step 3: recovery of the atoms}\label{subsec:recovery}
Fix a label $\ell_0$ and a point $y\in\widetilde K_{\ell_0}$, and let $M$ be large:
$\ell_0$ has index at most $M$, $|y|\le M$, $p\le M$. By (P2), the probes $f_{y,r}$,
of radius $d_M^J$, do not meet any $\widetilde K_\ell$ with $\ell\ne\ell_0$ of index
$\le M$. Pairing \eqref{eq:finitesplit} with $f_{y,r}$ and using
\eqref{eq:closureloc}, we get $U_{\ell_0}(f_{y,r})=T(f_{y,r})-U_{>M}(f_{y,r})$, and
$|U_{>M}(f_{y,r})|=|S_{>M}(\theta_R\F^{-1}f_{y,r})|\le C_{p,s}\norm T_{-p}2^{-M}$
by \eqref{eq:budgetJ}. As $M\to\infty$ the radius $d_M^J$ tends to zero, and since
$\Lambda$ is locally finite, $T(f_{y,r})$ is eventually $T(\{y\})$ if $r=0$ and
$y\in\Lambda$, and $0$ otherwise.

If $y$ is an isolated point of $\widetilde K_{\ell_0}$, then near $y$ the distribution
$U_{\ell_0}$ is a finite sum $\sum_ru_r\delta_y^{(r)}$, and
$U_{\ell_0}(f_{y,r})=(-1)^ru_r$ once $d_M^J$ is small. Hence $U_{\ell_0}$ has, at
$y$, no derivative terms and the same mass as $T$; this mass is zero unless
$y\in\Lambda$, in which case $y\in\Gamma_{\ell_0^*}$, because the points of $\Lambda$
of index $\le M$ lie in the pairwise disjoint sets $\widetilde K_\ell$ and those of
larger index are far away. If $y$ is a seam point, then $y\notin\Lambda$; near $y$
only finitely many points of $\widetilde K_{\ell_0}$ belong to $\Gamma_{\ell_0^*}$, since
the phase $\gamma_j$ of $C_i$ occurs only in the cells $|n|\ge k_i+j$, and
$U_{\ell_0}$ vanishes near the other isolated points. Thus, in a small
neighbourhood of $y$, $U_{\ell_0}$ is supported at $\{y\}$, and the same probes
show that it vanishes there. Consequently $U_{\ell_0}$ is locally atomic on
$\Gamma_{\ell_0^*}=C_i/t_{\ell_0}$, while $\F U_{\ell_0}=S_{\ell_0}$ is locally atomic on
$\Gamma_{\ell_0}=t_{\ell_0}C_i$.

\subsection{Conclusion}\label{subsec:conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:exhaust}]
By the previous subsection and Proposition~\ref{prop:covariance}(a),
$D_{t_\ell}U_\ell\in\M_{C_i}=\C\mu_i$, so $U_\ell=c_\ell e_{\ell^*}$ for some
$c_\ell\in\C$; this is \eqref{eq:components}, since $U_\ell=\F^{-1}(S|_{\Gamma_\ell})$.
As $U_\ell\in H_{-6p}$ and $\C e_{\ell^*}\cap H_{-6p}=\{0\}$ when $6p\le P_i$, we get
$c_\ell=0$ whenever $P_i\ge6p$. If only finitely many $i$ satisfy $P_i<6p$, choose
$M$ larger than all of them. Then $S_\ell=0$ for all labels of index $>M$, so the
locally atomic measure $S_{>M}$ has no mass at any point and vanishes, and
\eqref{eq:finitesplit} gives $T=\sum_{\ell\notin E_M}c_\ell e_{\ell^*}$. Disjointness of
the $\Gamma_\ell$ follows from \eqref{eq:crosssep}, and symmetry of $\Lambda$ from
that of the $C_i$.
\end{proof}

\begin{corollary}\label{cor:exhaust}
In the situation of Theorem~\ref{thm:exhaust}, assume $P_i\to\infty$. Then
\begin{equation}\label{eq:exhaust}
 \M_\Lambda=\bigoplus_{\ell}\C e_\ell\qquad\text{(algebraic direct sum)},
\end{equation}
every element of $V_p(\Lambda)$ is a combination of the $e_\ell$ with $P_i<6p$,
and
\begin{equation}\label{eq:rankB2}
 2\,\#\{i:18P_i+4\le p\}\le r_p(\Lambda)\le2\,\#\{i:P_i<6p\}\qquad(p\ge1).
\end{equation}
In particular $\dim\M_\Lambda=\aleph_0$. If $P_i\not\to\infty$, then
$\dim\M_\Lambda=\cc$.
\end{corollary}

\begin{proof}
The $e_\ell$ belong to $\M_\Lambda$ by \eqref{eq:Feb} and are linearly independent
because their supports $\Gamma_\ell$ are pairwise disjoint. If $P_i\to\infty$, then
for each $p$ only finitely many $i$ satisfy $P_i<6p$, so
Theorem~\ref{thm:exhaust} gives \eqref{eq:exhaust} and the upper bound in
\eqref{eq:rankB2}. The lower bound holds for every profile, since $e_\ell\in
H_{-(18P_i+4)}\subseteq H_{-p}$ when $18P_i+4\le p$. Hence all $r_p$ are finite and
unbounded, and Proposition~\ref{prop:trichotomy} gives $\dim\M_\Lambda=\aleph_0$.
If $P_i\le q$ for infinitely many $i$, the lower bound shows that
$V_{18q+4}(\Lambda)$ is infinite-dimensional, and
Proposition~\ref{prop:trichotomy} gives $\dim\M_\Lambda=\cc$.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:A} and~\ref{thm:B}}
For Theorem~\ref{thm:A} take $P_i=i$ in Corollary~\ref{cor:exhaust} and
enumerate the basis as $\mu_{2i-1}=e_{(i,+)}$, $\mu_{2i}=e_{(i,-)}$. Then (i) is
\eqref{eq:exhaust}, (ii) is \eqref{eq:rankB2} because
$\#\{i:18i+4\le p\}=\lo p$ and $\#\{i:i<6p\}=6p-1$, and (iii) follows from
\eqref{eq:inputlines} and the boundedness of dilations. For Theorem~\ref{thm:B},
given a nondecreasing unbounded $F$ with $F(0)=0$, put
$P_i=\min\{q\ge1:F(q)\ge2i\}$. Then $P_i\le q$ if and only if $2i\le F(q)$, so
$\#\{i:P_i\le q\}=\lfloor F(q)/2\rfloor$ and $P_i\to\infty$. By
Corollary~\ref{cor:exhaust}, $\dim\M_\Lambda=\aleph_0$ and
\[
 r_p(\Lambda)\ge2\Bigl\lfloor\tfrac12F\bigl(\lo p\bigr)\Bigr\rfloor\ge F\bigl(\lo p\bigr)-1,
 \qquad
 r_p(\Lambda)\le2\Bigl\lfloor\tfrac12F(6p-1)\Bigr\rfloor\le F(6p).
\]
\qed

\begin{remark}\label{rem:constants}
The constants $18$ and $6$ come from the Hermite order of the blocks in
Proposition~\ref{prop:block} and from the loss in \eqref{eq:selector}; no
optimality is claimed. The scales $s$ are chosen at random only to avoid
resonances; we do not know an explicit admissible sequence.
\end{remark}

%% file: countable_crystalline_measures_v3 2/sec6_pairs.tex
\section{Consequences: pairs, Schwartz space and higher dimensions}\label{sec:pairs}

\subsection{Disjoint support and spectrum, and all subpairs}
Let $\Lambda$, $(P_i)$ and $(e_\ell)$ be as in Corollary~\ref{cor:exhaust}, with
$P_i\to\infty$. Recall that $\supp e_\ell\subseteq\Gamma_\ell$ and
$\F e_\ell=\zeta_ie_{\ell^*}$, where $\Gamma_{\ell^*}$ is the reciprocal sector.

\begin{proposition}\label{prop:subpairs}
For all subsets $A',B'\subseteq\Lambda$,
\begin{equation}\label{eq:subpairs}
 \Ncal(A',B')=\bigoplus_{\ell:\ \supp e_\ell\subseteq B',\ \supp\F e_\ell\subseteq A'}\C e_\ell .
\end{equation}
In particular, for unions of sectors $B_I=\bigcup_{\ell\in I}\Gamma_\ell$ and
$A_J=\bigcup_{\ell\in J}\Gamma_\ell$,
\[
 \Ncal(A_J,B_I)=\bigoplus_{\ell\in I,\ \ell^*\in J}\C e_\ell ,
\]
so every finite dimension and $\aleph_0$ occur among the spaces $\Ncal(A',B')$,
$A',B'\subseteq\Lambda$, and every even dimension and $\aleph_0$ occur among the
spaces $\M_{B_I}$ with $I=I^*$.
\end{proposition}

\begin{proof}
Since $A',B'\subseteq\Lambda$, every $T\in\Ncal(A',B')$ lies in $\M_\Lambda$ and is
therefore a finite combination $\sum c_\ell e_\ell$ by \eqref{eq:exhaust}. The
measures $e_\ell$ have pairwise disjoint supports, and so do the $\F e_\ell$. If
$c_\ell\ne0$, then every atom of $e_\ell$ is an atom of $T$, so
$\supp e_\ell\subseteq B'$, and likewise $\supp\F e_\ell\subseteq A'$. Conversely
every $e_\ell$ with these two properties lies in $\Ncal(A',B')$. For unions of
sectors, $\supp e_\ell\subseteq\Gamma_\ell$ is nonempty, so $\supp e_\ell\subseteq B_I$
if and only if $\ell\in I$, and similarly $\supp\F e_\ell\subseteq A_J$ if and only
if $\ell^*\in J$. Taking $J=I^*$ with $I$ finite of any cardinality, or infinite,
gives all finite dimensions and $\aleph_0$; taking $J=I=I^*$ gives the diagonal
statement.
\end{proof}

\begin{theorem}\label{thm:pairs}
For a choice of orientations $\eta=(\eta_i)\in\{+,-\}^{\NN}$ put
\[
 B_\eta=\bigcup_{i\ge1}\Gamma_{(i,\eta_i)},\qquad
 A_\eta=\bigcup_{i\ge1}\Gamma_{(i,-\eta_i)},\qquad u_i=e_{(i,\eta_i)}.
\]
Then $A_\eta$ and $B_\eta$ are disjoint, nonempty, symmetric and locally finite,
$A_\eta\cup B_\eta=\Lambda$, and
\begin{gather*}
 \Ncal(A_\eta,B_\eta)=\bigoplus_{i\ge1}\C u_i,\qquad
 \dim\Ncal(A_\eta,B_\eta)=\aleph_0,\\
 \M_\Lambda=\Ncal(A_\eta,B_\eta)\oplus\Ncal(B_\eta,A_\eta),\qquad
 \M_{A_\eta}=\M_{B_\eta}=\{0\},\\
 \#\{i:18P_i+4\le p\}\le r_p(A_\eta,B_\eta)\le\#\{i:P_i<6p\}\qquad(p\ge1).
\end{gather*}
\end{theorem}

\begin{proof}
Everything except the rank bounds follows from
Proposition~\ref{prop:subpairs}: $\supp u_i\subseteq\Gamma_{(i,\eta_i)}\subseteq B_\eta$
and $\supp\F u_i\subseteq\Gamma_{(i,-\eta_i)}\subseteq A_\eta$, whereas
$e_{(i,-\eta_i)}$ is supported in $A_\eta$, which is disjoint from $B_\eta$; and
an element of $\M_{B_\eta}$ would have to be a combination of $u_i$'s whose
Fourier transforms lie in $A_\eta$, hence zero. The lower rank bound counts the
$u_i$ with $18P_i+4\le p$. For the upper bound, an element of
$V_p(A_\eta,B_\eta)\subseteq V_p(\Lambda)$ is a combination of the $e_\ell$ with
$P_i<6p$ (Corollary~\ref{cor:exhaust}), and only the $u_i$ can occur, one for
each such $i$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:C}]
Take $P_i=i$ and any $\eta$ in Theorem~\ref{thm:pairs}, and apply
Proposition~\ref{prop:subpairs} with $\mu_{2i-1}=e_{(i,+)}$ and
$\mu_{2i}=e_{(i,-)}$.
\end{proof}

The upper bound $6p-1$ is not obtained by halving the bound $12p-2$ of
Theorem~\ref{thm:A}: projections onto the summands in the decomposition of
$\M_\Lambda$ need not preserve the Hermite order, and the argument uses instead
that an element of Hermite order at most $p$ involves only blocks with $P_i<6p$.
By Proposition~\ref{prop:covariance}(a), translating $A_\eta$ and $B_\eta$
independently, and dilating them by reciprocal factors, gives non-symmetric
examples with the same layer dimensions.

\subsection{Schwartz space modulo the relations}
The countable case has a reformulation in terms of Schwartz space. Let
$\mathcal J(A,B)$ be the closure of $I_B+\F I_A$ in $\Sc$. By the Hahn--Banach
theorem and Proposition~\ref{prop:annihilator}, the dual of the Fr\'echet space
$\Sc/\mathcal J(A,B)$ is $\Ncal(A,B)$. Let $\omega=\C^{\NN}$ be the Fr\'echet space of
all sequences, whose dual is the space of finitely supported sequences.

\begin{proposition}\label{prop:omega}
Let $A,B\subset\R$ be locally finite. Then $\dim\Ncal(A,B)=\aleph_0$ if and only
if $\Sc/\mathcal J(A,B)$ is isomorphic to $\omega$. More precisely, if
$(T_k)_{k\ge1}$ is a Hamel basis of $\Ncal(A,B)$ in case~\textup{(ii)} of
Proposition~\ref{prop:trichotomy}, then $\varphi\mapsto(T_k(\varphi))_{k\ge1}$ is a
continuous linear surjection of $\Sc$ onto $\omega$ with kernel $\mathcal J(A,B)$.
In particular this holds for the sets of Theorems~\ref{thm:A} and~\ref{thm:B} and
Corollary~\ref{thm:C}.
\end{proposition}

\begin{proof}
If $\Sc/\mathcal J\cong\omega$, then $\Ncal(A,B)\cong\omega'$ has dimension
$\aleph_0$. Conversely let $(T_k)$ be a Hamel basis in case~(ii). The map
$\Phi:\Sc/\mathcal J\to\omega$, $\Phi(\varphi+\mathcal J)=(T_k(\varphi))_k$, is
continuous, and it is injective because $\mathcal J=\Ncal(A,B)^\perp$ by the
Hahn--Banach theorem. Every continuous seminorm on $\Sc/\mathcal J$ is dominated by
a multiple of the quotient seminorm $q_p$ of some $\norm\cdot_p$, and the
functionals in $(\Sc/\mathcal J)'$ that are bounded with respect to $q_p$ form the
space $V_p(A,B)$, which is finite-dimensional in case~(ii). By Eidelheit's theorem
\cite{Eid36}, see \cite[Satz~26.27]{MV92}, $\Phi$ is surjective, and by the open
mapping theorem it is an isomorphism.
\end{proof}

\begin{remark}\label{rem:omega}
More generally, a Fr\'echet space $E$ whose dual has countably infinite Hamel
dimension is isomorphic to $\omega$: for each zero-neighbourhood $U$, the
functionals bounded on $U$ form a Banach space of countable Hamel dimension, which
is therefore finite-dimensional, and Eidelheit's theorem applies as above. Thus in
case~(ii) the countably many independent summation formulas $T_k$ are independent
in the strongest sense: their values on Schwartz functions can be prescribed
arbitrarily, and they are the only relations. This is a dual analogue of the
codimension-one statement of Radchenko and Viazovska \cite[Theorem~2]{RV19}: it
does not describe the image of the data map
$\varphi\mapsto(\varphi|_\Lambda,\widehat\varphi|_\Lambda)$, but it shows that, modulo the
closure of $I_\Lambda+\F I_\Lambda$, Schwartz space is isomorphic to $\omega$.
\end{remark}

\subsection{Higher dimensions}\label{subsec:higher}
For $d\ge1$ we use $\F f(\xi)=\int_{\R^d}f(x)e^{-2\pi\ii x\cdot\xi}\,dx$ on $\Sc(\R^d)$
and $\Sc'(\R^d)$. For locally finite $A,B\subset\R^d$ (meeting every bounded set in a
finite set) we let $\Ncal(A,B)$ be the space of tempered distributions on $\R^d$
that are locally atomic on $B$ and whose Fourier transforms are locally atomic on
$A$, and we put $\M_\Lambda=\Ncal(\Lambda,\Lambda)$; Fourier quasicrystals and
$\M^{\mathrm{str}}_\Lambda$ are defined as in Section~\ref{subsec:strong}, with the
weights $(1+|x|)^{-N}$ on $\R^d$. Let $\delta_{\Z^{d-1}}=\sum_{n\in\Z^{d-1}}\delta_n$, so
that $\F\delta_{\Z^{d-1}}=\delta_{\Z^{d-1}}$ by Poisson's formula.

\begin{proposition}\label{prop:product}
Let $A,B\subset\R$ be locally finite and $d\ge2$. Then
$\mu\mapsto\mu\otimes\delta_{\Z^{d-1}}$ is a linear isomorphism of $\Ncal(A,B)$ onto
$\Ncal(A\times\Z^{d-1},B\times\Z^{d-1})$, and $\mu\otimes\delta_{\Z^{d-1}}$ is a Fourier
quasicrystal if and only if $\mu$ is one.
\end{proposition}

\begin{proof}
Since $\F(\mu\otimes\delta_{\Z^{d-1}})=\widehat\mu\otimes\delta_{\Z^{d-1}}$, the map is well
defined; it is linear and injective. Let
$T\in\Ncal(A\times\Z^{d-1},B\times\Z^{d-1})$ and $2\le j\le d$. The function
$e^{2\pi\ii\xi_j}-1$ vanishes on $A\times\Z^{d-1}$, where $\F T$ is locally atomic, so
$(e^{2\pi\ii\xi_j}-1)\F T=0$; that is, $T$ is invariant under the translation by the
$j$-th unit vector. Hence the mass of $T$ at $(b,n)$ does not depend on
$n\in\Z^{d-1}$; call it $c_b$, and put $\mu=\sum_{b\in B}c_b\delta_b$. Let
$\psi\in C_c^\infty(\R^{d-1})$ be supported in the ball of radius $\frac12$ about $0$,
with $\psi(0)=1$. Then $\mu(\varphi)=T(\varphi\otimes\psi)$ for $\varphi\in C_c^\infty(\R)$,
and the right-hand side is continuous on $\Sc(\R)$, so $\mu$ is tempered; as
$\mu\otimes\delta_{\Z^{d-1}}$ and $T$ agree on $C_c^\infty(\R^d)$, they are equal. Hence
$\F T=\widehat\mu\otimes\delta_{\Z^{d-1}}$ and $\widehat\mu(\varphi)=\F T(\varphi\otimes\psi)$, and
since $\F T$ is locally atomic on $A\times\Z^{d-1}$, $\widehat\mu$ is locally atomic on $A$.
Thus $\mu\in\Ncal(A,B)$. Finally
$|\mu\otimes\delta_{\Z^{d-1}}|=|\mu|\otimes\delta_{\Z^{d-1}}$, and
$\sum_{n\in\Z^{d-1}}(1+|(x,n)|)^{-N}$ is comparable to $(1+|x|)^{d-1-N}$ for $N>d$, so
$\mu\otimes\delta_{\Z^{d-1}}$ is strongly tempered if and only if $\mu$ is; the same
holds for the Fourier transforms.
\end{proof}

\begin{corollary}\label{cor:higher}
For every $d\ge1$ there are a symmetric locally finite set $\Lambda\subset\R^d$ with
$\dim\M_\Lambda=\aleph_0$, disjoint locally finite sets $A,B\subset\R^d$ with
$\dim\Ncal(A,B)=\aleph_0$ and $\M_A=\M_B=\{0\}$, and a locally finite set
$\Lambda'\subset\R^d$ with $\dim\M^{\mathrm{str}}_{\Lambda'}=\aleph_0$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:product} to the sets of Theorems~\ref{thm:A}
and~\ref{thm:D} and Corollary~\ref{thm:C}; the product of a symmetric set with
$\Z^{d-1}$ is symmetric.
\end{proof}

\begin{remark}\label{rem:higher}
Define $H_s(\R^d)$ through the products $h_\alpha$ of Hermite functions and the
weights $(|\alpha|+1)^{2s}$, $|\alpha|=\alpha_1+\dots+\alpha_d$. Since
$\max\{\alpha_1+1,|\alpha'|+1\}\le|\alpha|+1\le(\alpha_1+1)(|\alpha'|+1)$ for
$\alpha=(\alpha_1,\alpha')$, the map of Proposition~\ref{prop:product} sends
$\Ncal(A,B)\cap H_{-p}$ into $H_{-(p+q)}$ when $\delta_{\Z^{d-1}}\in H_{-q}(\R^{d-1})$, and its
inverse sends elements of $H_{-p}$ to $H_{-p}$. Hence the layer dimensions in $\R^d$
and in $\R$ agree up to the fixed shift $q$ of the order, and the layer bounds of
Theorems~\ref{thm:A} and~\ref{thm:B} transfer with this shift. The proof of
Proposition~\ref{prop:trichotomy} applies verbatim in $\R^d$.
\end{remark}

%% file: countable_crystalline_measures_v3 2/sec7_fq.tex
\section{The boundary with Fourier quasicrystals}\label{sec:fq}

\subsection{Background}
Recall that a measure $\nu$ is \emph{strongly tempered} if $\int(1+|x|)^{-N}\,d|\nu|(x)<\infty$
for some $N$; a crystalline measure $\mu$ is a Fourier quasicrystal if $\mu$ and
$\widehat\mu$ are both strongly tempered. The difference between temperedness of
$\mu$ and of $|\mu|$ is discussed in general by Baake and Strungaru \cite{BS23}. For
crystalline measures, Favorov \cite[Theorem~1]{Fav24a} (see also \cite{Fav23})
proved that a tempered measure with polynomially separated support,
$|x-x'|\ge c\min\{1,|x|^{-h},|x'|^{-h}\}$, has tempered total variation; in
particular a crystalline measure with polynomially separated support and spectrum
is a Fourier quasicrystal. He constructed crystalline measures that are not
Fourier quasicrystals \cite{Fav24a,Fav24b}, and Maz\'a\v{c}, Richard and Strungaru
\cite{MRS26} studied almost periodicity of crystalline measures in several
distributional categories, constructing in particular a crystalline Fourier
eigenmeasure that is not strongly tempered, hence not strongly tempered on either
side \cite[Theorem~4.11, Remark~5.2]{MRS26}. These works answer, for several
notions of almost periodicity, the question raised by Meyer \cite{Mey17b,Mey21}
whether every crystalline measure is an almost periodic distribution. Boyvalenkov
and Favorov \cite{BF26} studied measures of unbounded total variation that are
positive or translation bounded and have pure point Fourier transform; they showed
that the squared masses of $\widehat\mu$ form a translation bounded measure, and that
$\widehat\mu$ itself is translation bounded if the spectrum is locally linearly
independent over $\Z$, which gives conditions for a crystalline measure to be a
Fourier quasicrystal.

Gon\c{c}alves \cite{Gon23} classified the Fourier summation pairs $(\mu,a)$,
$\int\widehat\varphi\,d\mu=\sum_\lambda a(\lambda)\varphi(\lambda)$, in which the
left-hand side is an absolutely convergent integral, under the hypotheses
$\int(1+t^2)^{-1}\,d|\mu|(t)<\infty$ and
$\sum_\lambda|a(\lambda)|e^{-c|\lambda|}<\infty$, in terms of almost periodic
holomorphic functions in the upper half-plane, Hermite--Biehler functions and de
Branges spaces. Gon\c{c}alves and Vedana \cite{GV25} removed the restriction on the
polynomial degree, requiring
$\int(1+t^2)^{-c_1}\,d|\mu|(t)+\sum_\lambda|a(\lambda)|e^{-c_2|\lambda|}<\infty$ for some
$c_1,c_2>0$, and remark that they are unaware of a summation formula valid for all
compactly supported smooth $\varphi$ that violates this condition. A crystalline
measure $\nu$ gives such a formula in two ways, with $(\mu,a)=(\nu,\widehat\nu)$ or,
by Fourier inversion, with the roles of $\nu$ and $\widehat\nu$ exchanged; if $\nu$
is not strongly tempered, the left-hand side has to be read as the distributional
pairing \eqref{eq:summation}. In Favorov's example \cite{Fav24b} of a crystalline
measure that is not a Fourier quasicrystal, the Fourier transform appears to be
strongly tempered, so the exchanged formula may well satisfy the hypotheses of
\cite{GV25}. Alfes, Kiefer and Maz\'a\v{c} \cite{AKM25} relate Fourier eigenmeasures to
modular-type transformation laws.

\subsection{No element is strongly tempered}
On our sets the failure of strong temperedness is a property of every nonzero
element of an infinite-dimensional space.

\begin{theorem}\label{thm:nonstrong}
For $\Lambda$ as in Theorem~\ref{thm:A} or~\ref{thm:B}, no nonzero
$\mu\in\M_\Lambda$ is strongly tempered, and neither is its Fourier transform. In
particular, for $A',B'\subseteq\Lambda$, no nonzero element of $\Ncal(A',B')$ is a
Fourier quasicrystal.
\end{theorem}

Consequently every nonzero element of the spaces of Theorems~\ref{thm:A}
and~\ref{thm:B} and Corollary~\ref{thm:C} gives a summation formula in which neither
$\nu$ nor $\widehat\nu$ is strongly tempered, so that it violates the hypotheses of
\cite{Gon23,GV25} in either reading. The super-polynomial clustering of our sets is
necessary for this, by Favorov's theorem quoted above.

The theorem follows from an exclusion statement for a single half-endpoint
carrier, in which strong temperedness is assumed on \emph{both} sides; the
notation is that of Section~\ref{sec:blocks} and Appendix~\ref{app:rapid}.

\begin{lemma}\label{lem:twosided}
Let $(\eps_j)$ and $(\delta_j)$ be strictly decreasing sequences of positive numbers
tending to zero, with $64\eps_1\le10^{-12}$ and $64\delta_1\le10^{-12}$, and put $\alpha_j=\frac12-\eps_j$ and
$\alpha'_j=\frac12-\delta_j$. If $T\in\Ncal(L_{\alpha'},L_\alpha)$ and both $T$ and $\F T$
are strongly tempered, then $T=0$.
\end{lemma}

\emph{Idea of the proof.} In the Zak coordinates of Appendix~\ref{app:rapid}, the two
support conditions say that the moment array of $T$ vanishes on one side of the
diagonal and that of $\F T$ on the other, and the two arrays are related by the
gauge $E$. Strong temperedness on both sides allows us to use moments whose
weights absorb the products of the small distances $\eps_j$ and $\delta_j$; in these
weights the weighted contraction of Proposition~\ref{prop:contraction} applies, and
its only solution is zero. For merely tempered $T$ these weights are not available,
in accordance with the existence of the nonzero block measure of
Theorem~\ref{thm:rapid}(a).

\begin{lemma}\label{lem:mixed}
In the situation of Lemma~\ref{lem:twosided}, let $V$ be as in Lemma~\ref{lem:zak},
with $\eta=\eps$ and $\eta'=\delta$, and let $\phi_{i,e}$ and $\phi'_{j,f}$ be built
from $\eps$ and $\delta$ as in \eqref{eq:newton}. Let $K=[-10^{-2},10^{-2}]^2$. There
are $C$ and $r$ such that for all $f\in C^\infty(\R^2)$, $i,j\ge0$ and
$e,f'\in\{0,1\}$,
\[
 |V(f\,\phi_{i,e}\otimes\phi'_{j,f'})|\le C\norm f_{C^r(K)}\,32^{i+j}(1+i+j)^r
 \min\Bigl\{\prod_{l\le i}\eps_l^2,\ \prod_{l\le j}\delta_l^2\Bigr\}.
\]
\end{lemma}

\begin{proof}
Write $T=\sum_\lambda c_\lambda\delta_\lambda$, with $\sum_\lambda|c_\lambda|(1+|\lambda|)^{-N}<\infty$,
and $\lambda=m_\lambda+\frac12+x_\lambda$ with $m_\lambda\in\Z$ and $x_\lambda\in\Xi_\eps$.
Since $T$ is strongly tempered, $T(\psi)=\sum_\lambda c_\lambda\psi(\lambda)$ for all
$\psi\in\Sc$, with absolute convergence, and the definition of $V$ gives
\[
 V(F)=\sum_\lambda c_\lambda(-1)^{m_\lambda}\chi(x_\lambda)\int\chi(y)F(x_\lambda,y)\,
 e^{-2\pi\ii(m_\lambda+\frac12)y}\,dy\qquad(F\in C^\infty(\R^2)).
\]
Since $V$ is supported in $[-10^{-12},10^{-12}]^2$, we may replace $F$ by
$(\chi_0\otimes\chi_0)F$, with $\chi_0$ as in Section~\ref{subsec:A-stage1}, so that only
the values of $F$ on $K$ matter. Integrating by parts $r\ge N$ times in $y$ gives
\[
 |V(F)|\le C\sum_\lambda|c_\lambda|(1+|m_\lambda|)^{-r}\max_{\nu\le r}\sup_y|\partial_y^\nu F(x_\lambda,y)|,
\]
an estimate in which $F$ is evaluated only at the atoms $x_\lambda$ and no
derivative in $x$ occurs. For $F=f\,\phi_{i,e}\otimes\phi'_{j,f'}$, we have
$\phi_{i,e}(x_\lambda)=0$ unless $x_\lambda=\pm\eps_l$ with $l>i$, and then
\[
 |\phi_{i,e}(x_\lambda)|\le|D_i(x_\lambda)|\le\prod_{l'\le i}a_{l'}\le20^i\prod_{l\le i}\eps_l^2,
\]
since $0\le z(x_\lambda)\le a_{l'}\le2\pi^2\eps_{l'}^2$ for $l'\le i$. The function
$\phi'_{j,f'}$ is a trigonometric polynomial whose coefficients have $\ell^1$ norm at
most $2^j$ and whose frequencies are at most $j+\frac12$ in modulus, so its
derivatives of order $\nu\le r$ are bounded by $2^j(2\pi(j+1))^r$. This gives the
bound with $\prod_{l\le i}\eps_l^2$. For the other bound we write
$V(F)=(gV)(\bar gF)$ with $\bar g=e^{2\pi\ii xy}$ and use the analogous representation
of $gV$ through the atoms of $\F T$, which follows from \eqref{eq:zakfourier} in
the same way; it involves derivatives in $x$ only, and evaluations at the
recentred atoms $y_\xi\in\Xi_\delta$ of $\F T$. The derivatives of $\bar g$ are
bounded on the chart.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:twosided}]
Use the moments \eqref{eq:moments} with $\kappa=10^{-3}$ and the weights
$\omega_i=\prod_{l\le i}64\eps_l$ and $\omega'_j=\prod_{l\le j}64\delta_l$, which are of
the form considered in Section~\ref{subsec:A-stage2} with $\rho=10^{-12}$. Since
$\min\{P^2,Q^2\}\le PQ$, Lemma~\ref{lem:mixed} shows that
$|M(fV)_{ie,jf'}|\le C\kappa^{-2}\norm f_{C^r(K)}2^{-i-j}(1+i+j)^r$. Hence the arrays
$M(fV)$ lie in $\mathbb H$, continuously in $f\in C^r(K)$, and Lemma~\ref{lem:gauge}
gives $M(gV)=E\,M(V)$. By Lemma~\ref{lem:flags}, $\mathbf A=M(V)$ and
$\mathbf B=M(gV)$ satisfy \eqref{eq:flags} and \eqref{eq:diagrel}, so
Proposition~\ref{prop:contraction} gives $\mathbf A=0$. By Lemma~\ref{lem:faithful},
$V=0$, and by \eqref{eq:zakphys} all clusters of $T$ vanish; hence $T=0$.
\end{proof}

\begin{proposition}\label{prop:blocknonstrong}
For all positive integers $P,R$, no nonzero element of $\M_{C(P,R)}$ is strongly
tempered, and no nonzero element has strongly tempered Fourier transform.
\end{proposition}

\begin{proof}
Let $\mu$ span $\M_{C(P,R)}$. Since $\F\mu=\zeta\mu$, strong temperedness of $\mu$ or
of $\F\mu$ implies strong temperedness of both. The inverse of the hole exchange
of Lemma~\ref{lem:holes} subtracts an element of $W_k$, a finite combination of
modulated translated lattice combs, which is strongly tempered on both sides; it
therefore produces an element of $\M_{L_{\gamma'}}$ that is strongly tempered on both
sides. The map $\mathcal R$ of Theorem~\ref{thm:rapid}(d) is built from finitely many
integer translations and multiplications by a trigonometric polynomial, so it maps
this element to an element of $\M_{L_\gamma}$ that is strongly tempered on both sides.
The sequence $(\eps_j)$ of \eqref{eq:blockparams} satisfies
$64\eps_1\le2^{-446}<10^{-12}$, so this element vanishes by
Lemma~\ref{lem:twosided} (with $\delta=\eps$). Since both maps are injective,
$\mu=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonstrong}]
Let $0\ne T\in\M_\Lambda$, so that $T=\sum_\ell c_\ell e_\ell$ is a finite sum with some
$c_\ell\ne0$ (Corollary~\ref{cor:exhaust}). Each $e_\ell$ is a dilate of a block
measure and hence, by Proposition~\ref{prop:blocknonstrong}, not strongly tempered.
The supports of the $e_\ell$ are pairwise disjoint, so
$|T|=\sum_\ell|c_\ell|\,|e_\ell|\ge|c_\ell|\,|e_\ell|$, and $|T|$ is not tempered. Since
$\F T=\sum_\ell c_\ell\zeta_{i(\ell)}e_{\ell^*}$, where $i(\ell)$ is the index of $\ell$,
is of the same form, $|\F T|$ is not tempered
either. The statement for subpairs follows from $\Ncal(A',B')\subseteq\M_\Lambda$.
\end{proof}

\begin{remark}\label{rem:nonstrong}
Since every element of $\M_\Lambda$ is a \emph{finite} combination of the $e_\ell$, no
infinite combination can produce a strongly tempered element; cf.\
Corollary~\ref{cor:nosums}. Theorem~\ref{thm:nonstrong} concerns the sets
constructed in Sections~\ref{sec:blocks} and~\ref{sec:exhaustion}. It does not
mean that countable dimension requires masses that grow faster than every
polynomial: on the different set of Theorem~\ref{thm:D} (Section~\ref{sec:fqcount}),
the Fourier quasicrystals form a space of dimension $\aleph_0$.
\end{remark}

%% file: countable_crystalline_measures_v3 2/sec9_questions.tex
\section{Questions}\label{sec:questions}

\begin{question}\label{q:both}
Let $\Lambda$ be the set of Theorem~\ref{thm:D}. Is $\dim\M_\Lambda=\aleph_0$? More
generally, is there a locally finite set $\Lambda$ for which both $\M_\Lambda$ and
$\M^{\mathrm{str}}_\Lambda$ have dimension $\aleph_0$?
\end{question}

For the sets of Theorems~\ref{thm:A} and~\ref{thm:B} we have
$\M^{\mathrm{str}}_\Lambda=\{0\}$ (Theorem~\ref{thm:nonstrong}), and for the set of
Theorem~\ref{thm:D} the space $\M^{\mathrm{str}}_\Lambda$ is determined but $\M_\Lambda$ is
not. If $A$ and $B$ are separated at a polynomial rate, every element of
$\Ncal(A,B)$ is a Fourier quasicrystal by Favorov's theorem
\cite[Theorem~1]{Fav24a}, so that $\Ncal(A,B)=\Ncal^{\mathrm{str}}(A,B)$. If, moreover,
the growth exponents $\inf\{N:\int(1+|x|)^{-N}d|\mu|<\infty\}$ of the elements of
$\Ncal(A,B)$ and of their Fourier transforms were bounded, then $\Ncal(A,B)$ would be
contained in a single strong layer $X_N(A,B)$, and
Proposition~\ref{prop:strongtrichotomy} would exclude the countable case.
Theorem~\ref{thm:D} shows that these exponents can be unbounded on one set, but its
set is not separated at a polynomial rate (Remark~\ref{rem:fqcount}). This suggests
the following question.

\begin{question}\label{q:separated}
Let $A,B\subset\R$ be locally finite and separated at a polynomial rate. Is
$\dim\Ncal(A,B)$ always finite or equal to $\cc$?
\end{question}

Under strong separation assumptions every element of $\Ncal(A,B)$ is a
generalized Dirac comb: when $A$ and $B$ are uniformly discrete \cite{LO15}, and
when the support is uniformly discrete and the spectrum is relatively separated
\cite[Theorem~2.2]{LO17}; see \cite[Theorem~6.1]{LR21b} for distributions. A
natural test case for Question~\ref{q:separated} and for Question~\ref{q:geometry}
below is Meyer's set
$\Lambda=\bigcup_{j\ge0}\{x\in2^{-j}\Z:\ |x|>2^{j-2}\}$, which carries
Kolountzakis's crystalline measure and for which $(\Lambda,\Lambda)$ is a uniqueness
pair for $\Sc$ \cite[Section~8]{Mey22}; it is separated at a polynomial rate.

\begin{question}
Can Theorem~\ref{thm:A} be achieved with a set $\Lambda$ given by an explicit
formula, without the probabilistic choice of the scales $s_i$ of
Section~\ref{sec:exhaustion} and the adaptive choice of the radii $R_i$? Can the layer dimensions be prescribed exactly: for
which nondecreasing unbounded $F$ is there a locally finite $\Lambda$ with
$r_p(\Lambda)=F(p)$ for all $p\ge1$?
\end{question}

Theorem~\ref{thm:B} realizes every growth rate up to the changes of order
$p\mapsto\lo p$ and $p\mapsto6p$, which come from the window $[P,18P+4]$ for the
Hermite order of a block and from the loss in \eqref{eq:selector}; in particular
the minimal Hermite orders of the basis elements can be made to grow arbitrarily
slowly. The question is whether these losses can be removed, for instance by blocks
whose Hermite order is known exactly. In the construction of Theorem~\ref{thm:D} no
random choices are made, but the radii are again chosen adaptively, by a
compactness argument.

\begin{question}\label{q:geometry}
Find geometric conditions on $\Lambda$ that characterize each of the three
alternatives of Propositions~\ref{prop:trichotomy} and~\ref{prop:strongtrichotomy}.
Lemma~\ref{lem:window} shows that countable dimension requires new elements to
appear at larger and larger distances, and Favorov's theorem
\cite[Theorem~1]{Fav24a} shows that measures that are not Fourier quasicrystals,
such as those of Theorem~\ref{thm:nonstrong}, require a super-polynomial
coalescence of atoms. The set of Theorem~\ref{thm:D} also contains points at
super-polynomially small distances, in the cone $C_\beta/c$, although the atoms of
each of its blocks are separated at a polynomial rate; we do not know whether such
points are necessary for $\dim\M^{\mathrm{str}}_\Lambda=\aleph_0$.
\end{question}

Meyer \cite{Mey23} describes the theory of crystalline measures in several
variables as being in its infancy; see also \cite{Mey23b} and, for Fourier
interpolation in higher dimensions, \cite{Sto21,RSt22}. Products with lattices give
analogues of Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:D} and of
Corollary~\ref{thm:C} in $\R^d$ (Proposition~\ref{prop:product}), but every element
of the resulting spaces is periodic in $d-1$ directions.

\begin{question}\label{q:higher}
Is there, for some $d\ge2$, a locally finite set $\Lambda\subset\R^d$ with
$\dim\M_\Lambda=\aleph_0$, or with $\dim\M^{\mathrm{str}}_\Lambda=\aleph_0$, such that no
nonzero element of $\M_\Lambda$ is invariant under a nonzero translation?
\end{question}

%% file: countable_crystalline_measures_v3 2/appD_fq.tex
\section{Proofs for Section~\ref{sec:fqcount}}\label{app:fq}

We use the notation of Section~\ref{sec:fqcount}, and the following standard facts on
the convergents $p_j/q_j$ of $\beta$ \cite[Chapter~X]{HW08}: $\gcd(p_j,q_j)=1$,
$q_{j+1}=a_{j+1}q_j+q_{j-1}$ and $|q_j\beta-p_j|<1/q_{j+1}$.

\subsection{The slope}
\begin{proof}[Proof of Lemma~\ref{lem:beta}]
(i) We have $q_0=q_1=1$, and $q_j\equiv q_{j-2}\pmod 2$ for $j\ge2$ because $a_j$ is
even; hence every $q_j$ is odd. Let $k\ne0$ and $u$ be integers, $u$ odd, and suppose
that $|2k\beta-u|<1/(4|k|)$. Write $u/(2k)=p/q$ in lowest terms with $q>0$. Since
$\gcd(u,2k)$ is odd, $q$ is even, and $q\le2|k|$. Then
$|\beta-p/q|<1/(8k^2)\le1/(2q^2)$, so $p/q$ is a convergent of $\beta$ by Legendre's
theorem \cite[Theorem~184]{HW08}, and $q$ is odd, a contradiction.

(ii) Let $j\ge1$. Since $q_j$ is odd, there is an integer $r$ with
$|r/q_j-\frac14|=1/(4q_j)$, and since $\gcd(p_j,q_j)=1$, there is
$n\in\{1,\dots,q_j\}$ with $np_j\equiv r\pmod{q_j}$. Put $k=(np_j-r)/q_j$ and
$\eps_j=\beta q_j-p_j$. Then
\[
 \beta n-k-\tfrac14=\bigl(r/q_j-\tfrac14\bigr)+n\eps_j/q_j,
\]
so $|\beta n-k-\frac14|\le1/(4q_j)+1/q_{j+1}\le3/(4n)$, because $n\le q_j$ and
$q_{j+1}\ge a_{j+1}q_j\ge2q_j$. As $j\to\infty$ the bound $1/(4q_j)+1/q_{j+1}$ tends
to zero, whereas $\beta n-\frac14\notin\Z$ for every $n$; hence the integers $n$ obtained
in this way are unbounded.

(iii) Since $\beta$ is irrational, $\eps_j\ne0$, and
$|\eps_j|<1/q_{j+1}\le1/(a_{j+1}q_j)=1/(2q_j^{\,j+2})$.

(iv) By (iii), $|\beta-p_j/q_j|<q_j^{-j-3}$ for all $j\ge1$, and $q_j\to\infty$. If
$\beta$, which is irrational, were algebraic of degree $d$, then $|\beta-p/q|\ge c/q^d$
for all rationals $p/q$ by Liouville's theorem \cite[Theorem~191]{HW08}, which fails
for $j+3>d$.
\end{proof}

\subsection{Geometry of the sheets}
For $0<a<1$ the function $\psi_a$ satisfies $\psi_a(-y)=-\psi_a(y)$,
$\psi_a(y+1)=\psi_a(y)+1$ and $\psi_a(\frac12)=\frac12$, and
\[
 \psi_a'(y)=\frac{1-a^2}{|1-ae(y)|^2}\in\Bigl[\frac{1-a}{1+a},\frac{1+a}{1-a}\Bigr]
\]
is decreasing on $[0,\frac12]$. Hence $\psi_a(y)-y$ vanishes at $0$ and $\frac12$ and
is first increasing and then decreasing on $[0,\frac12]$, so that $\psi_a(y)\ge y$ on
$[0,\frac12]$, $\psi_a(y)\le y$ on $[-\frac12,0]$, and $|\psi_a(y)-y|\le\frac12$ for all
$y$. We write $K_a=(1+a)/(1-a)$ and $g_j(x)=x/\lambda+\psi_{a_j}(\beta x/\lambda-\frac14)$,
so that $A_j=\{x:g_j(x)\in\Z\}$ and $\lambda^{-1}\le g_j'\le\lambda^{-1}(1+\beta K_{a_j})$.

\begin{proof}[Proof of Lemma~\ref{lem:sheets}]
(i) $P$ is admissible of bidegree $(s,s)$. As in the proof of
Lemma~\ref{lem:poisson}(a), $P$ has no zeros in $\{|z|,|w|<1\}$ or in $\{|z|,|w|>1\}$,
and $(Z(x),W(x))$ lies in one of these sets when $x\notin\R$; so all zeros of
$P(Z(x),W(x))$ are real. For real $x$ we have $|W|=1$, hence $1-aW\ne0$, and
$p_a(Z,W)=(1-aW)(1-ZB_a(W))$ vanishes if and only if $ZB_a(W)=1$; for $a=a_j$ this
means $e(g_j(x))=1$, that is, $x\in A_j$. Since $p_b-p_a=(b-a)(z-w)$ and
$p_a(w,w)=1-w^2$, a common zero of $p_a$ and $p_b$, $a\ne b$, satisfies $Z=W=\pm1$.
Then $x/\lambda=u/2$ with $u\in\Z$, and $Z=W$ gives
$(\beta-1)u/2-\frac14\in\Z$, so $2\beta u$ is an odd integer, which is impossible.
Hence the sets $A_j$ are disjoint. At a point of $A_j$, with $a=a_j$,
\begin{equation}\label{eq:sheetderiv}
 \frac{d}{dx}\,p_a(Z(x),W(x))=-(1-aW)\,\frac{d}{dx}e(g_j(x))
 =-2\pi\ii\,(1-aW)\,g_j'(x)\ne0,
\end{equation}
and the other factors of $P$ do not vanish there, so the zeros are simple. Finally,
$g_j(r)-g_j(-r)\le2(1+\beta)r/\lambda+1$ because $|\psi_a(y)-y|\le\frac12$, so
$A_j\cap[-r,r]$ has at most $2(1+\beta)r/\lambda+2$ points.

(ii) Let $|x|<\delta\lambda$ and $t=x/\lambda$. Since $\beta\delta<\frac18$, the number
$y=\beta t-\frac14$ lies in $(-\frac38,-\frac18)$, so
$-\frac12<\psi_{a_j}(y)\le y<-\frac18$ and $g_j(x)=t+\psi_{a_j}(y)\in(-\frac12-\delta,-\frac18+\delta)$,
an interval in $(-1,0)$. Hence $x\notin A$.

(iii) Let $x\in A_j$, $a=a_j$, $t=x/\lambda$, $Z=Z(x)$ and $W=W(x)$. Since
$\frac{d}{dx}p(Z(x),W(x))=\frac{2\pi\ii}{\lambda}D_\beta p(Z,W)$ for every polynomial $p$,
\eqref{eq:sheetderiv} and $p_b(Z,W)=(b-a)(Z-W)$ give
\begin{equation}\label{eq:DbetaP}
 D_\beta P(Z,W)=-(1-aW)\bigl(1+\beta\psi_a'(\beta t-\tfrac14)\bigr)
 \prod_{b\ne a}(b-a)\,(Z-W)^{s-1},
\end{equation}
the product being over the parameters $b\ne a$ of the block. The first factors have
modulus at least $(1-a)\prod_{b\ne a}|b-a|>0$. To bound $\eta=|Z-W|$ from below, note
that $p_a(Z,W)=0$ and $p_a(W,W)=1-W^2$ give $(Z-W)(W-a)=1-W^2$, so that
$|1-W^2|\le2\eta$, and also $|Z^2-W^2|\le2\eta$. Using $|1-e(v)|\ge4\operatorname{dist}(v,\Z)$
we obtain $\operatorname{dist}(2y,\Z)\le\eta/2$ and $\operatorname{dist}(2t-2y,\Z)\le\eta/2$, where
$y=\beta t-\frac14$. Choose integers $u,u'$ with $|2t-u|\le\eta$ and
$|2y-u'|\le\eta/2$. Since $2y=2\beta t-\frac12$,
\[
 |2\beta u-(2u'+1)|\le2|2y-u'|+2\beta|2t-u|\le(1+2\beta)\eta .
\]
If $u\ne0$, Lemma~\ref{lem:beta}(i) gives $(1+2\beta)\eta\ge1/(4|u|)$, and
$|u|\le2|t|+\eta\le2(1+|t|)$; if $u=0$, then $(1+2\beta)\eta\ge1$. In both cases
\begin{equation}\label{eq:ZW}
 |Z-W|\ge\frac{c_\beta}{1+|t|},\qquad c_\beta=\frac1{8(1+2\beta)} .
\end{equation}
Since $\lambda>1$, we have $1+|t|\le1+|x|$, and (iii) follows from \eqref{eq:DbetaP}
and \eqref{eq:ZW}.

(iv) By Lemma~\ref{lem:beta}(ii) there are integers $n$ of arbitrarily large modulus
and integers $k$ with $|\vartheta|\le1/|n|$, where $\vartheta=\beta n-k-\frac14$. Fix such $n$
and $j$, and put $g(t)=t+\psi_{a_j}(\beta t-\frac14)$, so that $g(n)=n+k+\psi_{a_j}(\vartheta)$
with $|\psi_{a_j}(\vartheta)|\le K_{a_j}|\vartheta|$. Since $g'\ge1$, there is $t_j$ with
$g(t_j)=n+k$ and $|t_j-n|\le K_{a_j}/|n|$. The point $x_j=\lambda t_j$ lies in $A_j$, and
$Z(x_j)=e(t_j-n)$ and $W(x_j)=e(\beta(t_j-n)+\vartheta)$ are within $2\pi(1+\beta K_{a_j})/|n|$
of $1$. By \eqref{eq:DbetaP}, $|D_\beta P(Z(x_j),W(x_j))|\le C|n|^{-(s-1)}$, and
$|x_j|$ is comparable to $\lambda|n|$. This proves~(iv); note that the $s$ points
$x_1,\dots,x_s$ all lie within distance $C/|n|$ of $\lambda n$.

(v) Let $x\ne x'$ be points of $A$. If both lie in $A_j$, then $g_j(x)$ and $g_j(x')$
are distinct integers, and $|x-x'|\ge\lambda/(1+\beta K_{a_j})$. Let $x\in A_j$ and
$x'\in A_k$ with $k\ne j$, and let $Z,W,t$ be as in (iii). Then
$e(g_k(x))=ZB_{a_k}(W)$, and $p_{a_k}(Z,W)=(a_k-a_j)(Z-W)$ gives
\[
 |1-e(g_k(x))|=\frac{|p_{a_k}(Z,W)|}{|1-a_kW|}\ge\frac{|a_k-a_j|\,c_\beta}{2(1+|t|)}
\]
by \eqref{eq:ZW}. As $g_k(x')\in\Z$ and $|1-e(v)|\le2\pi\operatorname{dist}(v,\Z)$, we get
$|x-x'|\ge\lambda\operatorname{dist}(g_k(x),\Z)/(1+\beta K_{a_k})\ge\kappa'(1+|x|)^{-1}$.
\end{proof}

\subsection{Choice of the parameters}
\begin{proof}[Proof of Lemma~\ref{lem:fqparams}]
For $a\in(-1,1)$ and $y\in\R$ put
\[
 \psi_a(y)=y+\frac1\pi\arctan\frac{a\sin2\pi y}{1-a\cos2\pi y}.
\]
This is the continuous function with $\psi_a(0)=0$ and $B_a(e(y))=e(\psi_a(y))$, it
is real-analytic in $(a,y)$, $\psi_0(y)=y$, and
$\partial_a\psi_a(y)|_{a=0}=\pi^{-1}\sin2\pi y$. Let $\lambda=cm_r$ and $n\in\Z$. Since
$\partial_t\bigl(t+\psi_a(\beta t-\frac14)\bigr)=1+\beta\psi_a'(\beta t-\frac14)>0$ and
$\psi_a(y)-y$ is bounded, the equation $t+\psi_a(\beta t-\frac14)=n$ has a unique
solution $t_n(a)$, which depends real-analytically on $a\in(-1,1)$ by the implicit
function theorem. For $a\in(0,1)$, the root set of a sheet with parameter $a$ is
$\{x_n(a):n\in\Z\}$, where $x_n(a)=\lambda t_n(a)$.

We have $t_n(0)=(n+\frac14)/(1+\beta)$ and $(1+\beta)t_n'(0)=-\pi^{-1}\sin2\pi y_n$, where
$y_n=\beta t_n(0)-\frac14$. If $2y_n$ were an integer $k$, then
$2\beta(n+\frac14)=(k+\frac12)(1+\beta)$, that is, $\beta(2n-k)=k+\frac12$, which is
impossible. Hence $t_n'(0)\ne0$, and $x_n$ is not constant. Moreover, for $n\ne n'$,
\[
 x_n(0)-x_{n'}(0)=\frac{cm_r(n-n')}{1+\beta}\notin\Gamma_{\Q}:
\]
otherwise $\sqrt2\,m_r(n-n')=(q_1+\beta q_2)(1+\beta)=q_1+(q_1+q_2)\beta+q_2\beta^2$ for
some $q_1,q_2\in\Q$, and since $\beta$ is transcendental (Lemma~\ref{lem:beta}(iv)),
the numbers $1,\beta,\beta^2$ are linearly independent over $\Q(\sqrt2)$, which gives
$q_1=q_2=0$ and then $n=n'$.

We choose $a_{r,1},\dots,a_{r,s_r}$ in turn. When $a_{r,j}$ is chosen, let $\mathcal Y$
be the union of $\{0\}$, the root sets of blocks $1,\dots,r-1$ and the root sets of the
sheets with parameters $a_{r,1},\dots,a_{r,j-1}$; it is countable. We require that
$a=a_{r,j}$ is different from $a_{r,1},\dots,a_{r,j-1}$, that $x_n(a)\notin\rho+\Gamma_{\Q}$
for all $n\in\Z$ and $\rho\in\mathcal Y$, and that $x_n(a)-x_{n'}(a)\notin\Gamma_{\Q}$ for all
$n\ne n'$. For fixed $n$, $\rho$ and $\gamma\in\Gamma_{\Q}$, the function
$a\mapsto x_n(a)-\rho-\gamma$ is real-analytic on $(-1,1)$ and not constant; for fixed
$n\ne n'$ and $\gamma$, the function $a\mapsto x_n(a)-x_{n'}(a)-\gamma$ is real-analytic and
does not vanish at $a=0$. In both cases the zero set in $(0,1)$ is countable, and as
$\Gamma_{\Q}$ is countable, the requirements exclude only countably many $a$. If they hold
at every step, then, by induction, the roots of the new sheets lie outside
$\Gamma_{\Q}$ (take $\rho=0$), differ from all earlier roots by elements outside $\Gamma_{\Q}$,
and in particular are distinct from them because $0\in\Gamma_{\Q}$, and distinct roots of
one sheet differ by elements outside $\Gamma_{\Q}$. Thus blocks $1,\dots,r$ are
independent.
\end{proof}

\subsection{No return to the cone}
\begin{proof}[Proof of Proposition~\ref{prop:noreturn}]
Put $S_1=(C_\beta+F_1)/\lambda$, $S_2=(C_\beta+F_2)/\lambda$ and $\Theta=\lambda^2$, and let
$T\in\Ncal(S_2,S_1)$. Every point $z\in S_1\cup S_2$ has the form $z=(p+\beta q)/\lambda$
with unique integers $p,q$. Since $C_\beta+F_i$ is contained in finitely many
translates of the two quadrants, and $|k+\beta n|=|k|+\beta|n|$ when $k,n$ have the
same sign, there is $K_0$ with $|q|\le K_0(1+|z|)$ for all such $z$. Since $\Theta$ is a
quadratic irrational, Liouville's theorem \cite[Theorem~191]{HW08} gives $c_\Theta>0$
with $|n\Theta-m|\ge c_\Theta/|n|$ for all integers $m$ and $n\ne0$.

Fix $t\in S_1$, write $\lambda t=p_0+\beta q_0$, and choose an integer $k\ge1$ with
$\F T\in H_{-k}$. Put $L=2k+1$ and $M=4k+2$. For $j\ge1$ let $b=q_j$ and
$\eps=\beta q_j-p_j$, so that $0<|\eps|<b^{-j-2}$ by Lemma~\ref{lem:beta}(iii); thus $\eps$ tends to zero faster than every power of $b$ as $j\to\infty$. All
statements below are for sufficiently large $j$, and $C$ denotes constants that do
not depend on $j$.

\emph{Step 1: a test function.} No point of $S_1$ lies within $b^{-4}$ of
$t-\ell\lambda b$ for $1\le\ell\le L$. Indeed, let $z=(p'+\beta q')/\lambda\in S_1$ with
$|z-(t-\ell\lambda b)|\le b^{-4}$. Then $|q'|\le Cb$, and since $\beta b=p_j+\eps$,
\[
 \lambda b\,\bigl(z-t+\ell\lambda b\bigr)
 =\bigl[b(p'-p_0)+p_j(q'-q_0)\bigr]+\eps(q'-q_0)+\ell\Theta b^2 .
\]
The bracket is an integer, so the sum of the first and the last term has modulus at
least $c_\Theta/(Lb^2)$, while $|\eps(q'-q_0)|\le C|\eps|b<c_\Theta/(2Lb^2)$. Hence
$\lambda b^{-3}\ge c_\Theta/(2Lb^2)$, which is false for large $b$.

Let $\phi\in C_c^\infty((-1,1))$ with $\phi(0)=1$, $f_b(x)=\phi(b^4(x-t))$ and
\[
 \eta_b(x)=\sum_{\ell=0}^L(-1)^\ell\binom L\ell f_b(x+\ell\lambda b).
\]
Since $S_1$ is locally finite, the interval $(t-b^{-4},t+b^{-4})$ contains no point
of $S_1$ other than $t$, and by Step~1 the other bumps contain no point of $S_1$.
Hence $T(\eta_b)=T(\{t\})$. With $h_b=\F^{-1}f_b$ and $g_b(\xi)=1-e(-\lambda b\xi)$ we
have $\F^{-1}\eta_b=g_b^Lh_b$, and since $h_b(\xi)=b^{-4}e(t\xi)(\F^{-1}\phi)(\xi/b^4)$,
\begin{equation}\label{eq:hb}
 |h_b^{(r)}(\xi)|\le C_{r,N}\,b^{-4}(1+|\xi|/b^4)^{-N}\qquad(r,N\ge0).
\end{equation}

\emph{Step 2: the spectral grid.} Put $R=b^8|\eps|^{-1/(2M)}$ and $w=K|\eps|R/b$ with
$K=12K_0/\lambda$. If $\xi=(p+\beta q)/\lambda\in S_2$ and $|\xi|\le2R$, then
$|q|\le K_0(1+2R)\le3K_0R$ and $\lambda b\xi=(bp+p_jq)+\eps q$, so
\[
 \operatorname{dist}\bigl(\xi,(\lambda b)^{-1}\Z\bigr)\le|q||\eps|/(\lambda b)\le w/4 .
\]
Moreover $bw=Kb^8|\eps|^{1-1/(2M)}\to0$ and $R/b^4=b^4|\eps|^{-1/(2M)}\to\infty$. Let
$\chi_1,\chi_2\in C_c^\infty((-2,2))$ be equal to $1$ on $[-1,1]$, and put
$\chi_R(\xi)=\chi_1(\xi/R)$ and $\chi_{\mathrm{gr}}(\xi)=\sum_{v\in\Z}\chi_2((\xi-v/(\lambda b))/w)$.
As $4w<1/(\lambda b)$, the windows $|\xi-v/(\lambda b)|<2w$ are disjoint,
$\chi_{\mathrm{gr}}$ equals $1$ within distance $w$ of the grid, and
$|\chi_{\mathrm{gr}}^{(r)}|\le C_rw^{-r}$. Let
\[
 K_b=K_{\mathrm{in}}+K_{\mathrm{out}},\qquad
 K_{\mathrm{in}}=\chi_R\,\chi_{\mathrm{gr}}\,g_b^Lh_b,\qquad
 K_{\mathrm{out}}=(1-\chi_R)\,g_b^Lh_b .
\]
Then $K_b\in\Sc$, and $K_b-g_b^Lh_b=\chi_R(\chi_{\mathrm{gr}}-1)g_b^Lh_b$ belongs to
$C_c^\infty(\R)$ and vanishes at every point of $S_2$. Since $\F T$ is locally atomic on
$S_2$,
\begin{equation}\label{eq:noreturnid}
 T(\{t\})=T(\eta_b)=\F T(\F^{-1}\eta_b)=\F T(K_b).
\end{equation}

\emph{Step 3: estimates.} By Section~\ref{sec:prelim} it suffices to show that
$\norm{\xi^u\partial^rK_{\mathrm{in}}}_{L^2}$ and $\norm{\xi^u\partial^rK_{\mathrm{out}}}_{L^2}$
tend to zero for $u+r\le2k$; then $\norm{K_b}_k\to0$, and \eqref{eq:noreturnid} and
$|\F T(K_b)|\le\norm{\F T}_{-k}\norm{K_b}_k$ give $T(\{t\})=0$.

The function $K_{\mathrm{in}}$ is supported in the union of the $O(bR)$ windows that
meet $[-2R,2R]$, a set of measure $O(bRw)$. On a window, $|g_b|\le4\pi\lambda bw$ and,
for $v\le2k<L$, $|(g_b^L)^{(v)}|\le C(bw)^{L-v}b^v=C(bw)^Lw^{-v}$. A derivative that
falls on $\chi_R$, $\chi_{\mathrm{gr}}$ or $h_b$ costs at most $Cw^{-1}$, as $w<1<R$, and
$|h_b|\le Cb^{-4}$. Hence, using $bw=K|\eps|R$,
\[
 \norm{\xi^u\partial^rK_{\mathrm{in}}}_{L^2}\le CR^u(bw)^Lw^{-r}b^{-4}(bRw)^{1/2}
 \le C|\eps|^{L-r+\frac12}\,b^{r-4}R^{u+L-r+1}.
\]
Here $u+L-r+1\le M$, so substituting $R=b^8|\eps|^{-1/(2M)}$ lowers the exponent of
$|\eps|$ by at most $\frac12$, and we obtain the bound $C|\eps|^{L-r}b^{2k-4+8M}\le Cb^{2k-4+8M}|\eps|$, which tends to zero.

On the support of $K_{\mathrm{out}}$ we have $|\xi|\ge R$, and there
$|(g_b^L)^{(v)}|\le Cb^v$. By \eqref{eq:hb} with $N=2k+2$,
$|\xi^u\partial^rK_{\mathrm{out}}(\xi)|\le Cb^{r-4}|\xi|^u(|\xi|/b^4)^{-N}$, and therefore
\[
 \norm{\xi^u\partial^rK_{\mathrm{out}}}_{L^2}\le Cb^{r-4+4N}R^{u-N+\frac12}
 \le Cb^{8k-2}(R/b^4)^{-3/2}=Cb^{8k-8}|\eps|^{3/(4M)},
\]
which tends to zero. Thus $T(\{t\})=0$ for every $t\in S_1$, and $T=0$.
\end{proof}

\subsection{Sparse splitting}
Let $X=\mathbb P^1\times\mathbb P^1\supset\C^2$. For an effective divisor $D$ on $X$ we
write $\mathcal O(D)$ for the sheaf of rational functions $h$ with $\operatorname{div}h+D\ge0$
(together with $0$). The group $G_i=\mu_{m_i}\times\mu_{m_i}$ acts on $X$ by
$(z,w)\mapsto(\zeta z,\zeta'w)$, and on rational functions by $gF=F\circ g^{-1}$; the
polar divisor of $gF$ is the image under $g$ of that of $F$. The groups $G_i$
commute. Let $D_i$ be the closure in $X$ of the curve $\{Q_i=0\}\subset\C^2$, and
$D=\sum_iD_i$. Since $Q_i$ has nonzero coefficients at $1$, $z^{d_i}$, $w^{d_i}$ and
$z^{d_i}w^{d_i}$, where $d_i=n_is_i$, the divisor of the bihomogenization of $Q_i$ has no
component at infinity; as $Q_i$ is square-free (Step~1 below), this divisor is
$D_i$.

\begin{proof}[Proof of Lemma~\ref{lem:splitting}]
\emph{Step 1: the components.} Let $a\in(0,1)$, $|\rho|=|\sigma|=1$ and $n\ge1$. The
polynomial $p_a(\rho z^n,\sigma w^n)=(1-a\sigma w^n)-\rho z^n(\sigma w^n-a)$ is irreducible: over
$\C(w)$ it is a multiple of $z^n-h(w)$ with
$h=(1-a\sigma w^n)/(\rho(\sigma w^n-a))$, and $h$ has a simple zero at every root of
$1-a\sigma w^n$, which is not a root of $\sigma w^n-a$ because $a^2\ne1$; so $z^n-h$ is
Eisenstein at such a root and irreducible over $\C(w)$, and since the coefficients
$1-a\sigma w^n$ and $-\rho(\sigma w^n-a)$ are coprime, the polynomial is primitive in
$\C[w][z]$ and irreducible by Gauss's lemma. Its coefficients at $1$, $z^n$ and $w^n$
are $1$, $a\rho$ and $-a\sigma$, so two such polynomials with the same $n$ are
associates only if they have the same $(a,\rho,\sigma)$; polynomials with different $n$
have different bidegrees. As $n_j$ is prime to $m_j$, the map $\zeta\mapsto\zeta^{n_j}$ is a
bijection of $\mu_{m_j}$. Hence $Q$ is square-free, $D$ is reduced, and a
nontrivial $g\in G_j$ maps every component of $D_j$ to a curve that is not a
component of $D$, nor of $g'D_i$ for any $i\ne j$ and $g'\in G_i$. Finally $D_k$ is
$G_j$-invariant for $k\ne j$, because $m_j$ divides $n_k$.

\emph{Step 2: no base points.} For every $i$ and every point $\mathrm P\in X$ there is
$g\in G_i$ with $\mathrm P\notin gD_i$. Let $\mathrm P=(z,w)$ with $z,w\in\C\setminus\{0\}$,
and put $U=z^{n_i}$ and $V=-\ii w^{n_i}$. If the points $(\zeta z,w)$, $\zeta\in\mu_{m_i}$, all
lay on $D_i$, then for every $\varrho\in\mu_{m_i}$ there would be a parameter $a$ of block
$i$ with $\varrho U=(1-aV)/(V-a)$. If $V=\pm1$, the right-hand side equals $V$ for every
$a$, which is impossible since $m_i\ge3$. Otherwise the right-hand side is injective
in $a$, so at least three parameters $a$ satisfy
$|1-aV|^2-|U|^2|V-a|^2=0$; this real quadratic polynomial in $a$ then vanishes
identically, which gives $|U|=|V|=1$. But for $|V|=1$,
\[
 \operatorname{Im}\frac{1-aV}{V-a}=\frac{(a^2-1)\operatorname{Im}V}{|V-a|^2},
\]
so all the points $\varrho U$ would lie in one open half-plane bounded by $\R$, whereas
their sum is zero. At the remaining points one of the coordinates is $0$ or
$\infty$. On the lines $z=0$, $z=\infty$, $w=0$ and $w=\infty$ the factors of block $i$
are, up to nonzero constants, $1-aV$, $a-V$, $1+aU$ and $a+U$, which vanish only
for $V>1$, $0<V<1$, $U<-1$ and $-1<U<0$, respectively. At a point of one of these
lines that is not a corner, the relevant coordinate $V$ or $U$ is nonzero, and a
rotation of $w$ or of $z$ by an element of $\mu_{m_i}$ moves it off the corresponding
half-line, since $m_i\ge3$. The four corners do not lie on $D_i$, since the
corresponding coefficients of $Q_i$ are nonzero.

\emph{Step 3: mixed differences.} Put $F=R/Q$. On $\C^2$ the poles of $F$ lie on
$\{Q=0\}$ and are simple, and at infinity $F$ is the quotient of the
bihomogenizations of $R$ and $Q$ in bidegree $(S,S)$; hence $F\in H^0(X,\mathcal O(D))$.
An element $(\zeta,\zeta')\in G_j$ multiplies the coefficient of $z^kw^n$ in the Taylor
series of $F$ at the origin by $\zeta^{-k}\zeta'^{-n}$, and a monomial with
$(k,n)\in n_l\Z^2$ is invariant under $G_j$ for every $j\ne l$. Hence for $i\ne j$,
$g_i\in G_i$ and $g_j\in G_j$, every monomial of the Taylor series is annihilated by
$g_i-1$ or by $g_j-1$, and
\begin{equation}\label{eq:mixed}
 (g_i-1)(g_j-1)F=0 .
\end{equation}

\emph{Step 4: the poles of a difference.} Let $g\in G_i$ and $\Delta=gF-F$. By
\eqref{eq:mixed}, $\Delta$ is $G_j$-invariant for every $j\ne i$. Its poles are simple and
lie on $D\cup gD=D_i\cup gD_i\cup\bigcup_{j\ne i}D_j$. If $\Delta$ had a pole along a
component $Y$ of some $D_j$, $j\ne i$, it would also have a pole along $g'Y$ for every
$g'\in G_j$, which is impossible for $g'\ne1$ by Step~1. Hence
\begin{equation}\label{eq:diffpoles}
 gF-F\in H^0\bigl(X,\mathcal O(D_i+gD_i)\bigr)\quad(g\ne1),\qquad
 gF-F\in H^0\bigl(X,\mathcal O(D_i)\bigr)\quad(g=1).
\end{equation}

\emph{Step 5: splitting off one block.} Fix $i$ and let $D'=\sum_{j\ne i}D_j$, which is
$G_i$-invariant. Given $\mathrm P\in X$, choose $g\in G_i$ with $\mathrm P\notin gD_i$
(Step~2). On the open set $X\setminus gD_i$ we have $F=gF-(gF-F)$, where the poles of
$gF$ lie on $gD=gD_i+D'$, so that $gF$ is a section of $\mathcal O(D')$ there, and
$-(gF-F)$ is a section of $\mathcal O(D_i)$ there by \eqref{eq:diffpoles}. Thus $F$ is a
global section of the subsheaf $\mathcal O(D_i)+\mathcal O(D')$ of the constant sheaf of
rational functions. Since $D_i$ and $D'$ have no common component and $X$ is
smooth, $\mathcal O(D_i)\cap\mathcal O(D')=\mathcal O_X$ \cite[Chapter~II,
Proposition~6.3A]{Har77}, so the sequence
\[
 0\to\mathcal O_X\to\mathcal O(D_i)\oplus\mathcal O(D')\to\mathcal O(D_i)+\mathcal O(D')\to0,
\]
with maps $h\mapsto(h,-h)$ and $(a,b)\mapsto a+b$, is exact. As
$H^1(X,\mathcal O_X)=0$ \cite[Chapter~III, Exercise~5.6(a)]{Har77}, the long exact
sequence of cohomology gives $F=F_i+F^{(i)}$ with $F_i\in H^0(X,\mathcal O(D_i))$ and
$F^{(i)}\in H^0(X,\mathcal O(D'))$.

\emph{Step 6: the remainder is constant.} Do this for every $i$ and put
$G=F-\sum_iF_i$. Along a component of $D_i$ the functions $F-F_i=F^{(i)}$ and $F_j$,
$j\ne i$, have no poles. So $G$ has no poles on $X$, and it is constant.

\emph{Step 7: invariance.} Let $j\ne i$ and $g\in G_j$. Then
$(g-1)F_i=(g-1)F-\sum_{k\ne i}(g-1)F_k$. The left-hand side has poles only on $D_i$,
which is $G_j$-invariant. On the right-hand side, $(g-1)F$ has poles only on
$D_j\cup gD_j$ by \eqref{eq:diffpoles}, $(g-1)F_k$ has poles only on $D_k$ for
$k\ne j$, and $(g-1)F_j$ only on $D_j\cup gD_j$. Hence $(g-1)F_i$ is a constant
$c(g)$. Since constants are invariant, $c(gg')=c(g)+c(g')$, so $c$ is a homomorphism
from the finite group $G_j$ to $(\C,+)$, and $c=0$. Thus $F_i$ is invariant under
$H_i=\prod_{j\ne i}G_j$.

\emph{Step 8: descent.} Since $F_i$ has at most simple poles along $D_i$ and $Q_i$ is
square-free, $J_i=F_iQ_i$ has no poles on $\C^2$, so it is a polynomial. For all but
finitely many $w_0$, the function $F_i(\cdot,w_0)$ is regular at $z=\infty$ and
$Q_i(\cdot,w_0)$ has degree $d_i$; hence $J_i$ has degree at most $d_i$ in $z$, and
likewise in $w$. As $F_i$ and $Q_i$ are $H_i$-invariant, so is $J_i$, and since
$n_i=\prod_{j\ne i}m_j$, every monomial $z^kw^n$ of $J_i$ has $n_i\mid k$ and $n_i\mid n$.
Thus $J_i=R_i'(z^{n_i},-\ii w^{n_i})$ for a polynomial $R_i'(Z,W)$ of bidegree at most
$(s_i,s_i)$. Let $\tau_i$ be the quotient of the coefficients of $Z^{s_i}W^{s_i}$ in $R_i'$
and in $P_i$, and $R_i=R_i'-\tau_iP_i\in V_{s_i}$; then $F_i=R_i(z^{n_i},-\ii w^{n_i})/Q_i+\tau_i$,
and
\[
 \frac RQ=\sum_{i\le r}\frac{R_i(z^{n_i},-\ii w^{n_i})}{Q_i(z,w)}+G',\qquad
 G'=G+\sum_i\tau_i .
\]
All terms are regular at $(\infty,\infty)$, and their values there are the quotients
of the top coefficients of numerator and denominator. These vanish for $R/Q$,
because $R\in V_S$, and for every summand, by the choice of $R_i$. Hence $G'=0$.
\end{proof}

%% file: countable_crystalline_measures_v3 2/appA_rapid.tex
\section{Proof of Theorem~\ref{thm:rapid}}\label{app:rapid}

Throughout this appendix $P$, $k$, $b$, $d$, $\eps_j$, $\gamma_j$ and $\beta_j$ are
as in \eqref{eq:blockparams}. The explicit formula $\eps_j=\frac1{16}e^{-db^j}$
enters only through two exponent computations, in Stages~2 and~3 below. Apart
from these, we use only that
\begin{equation}\label{eq:smalltail}
 0<\eps_{j+1}\le\tfrac14\,\eps_j\le\tfrac14\cdot10^{-12}\qquad(j\ge1),
\end{equation}
which holds because $\eps_1\le2^{-452}$ and $\eps_{j+1}/\eps_j\le2^{-64}$. In
Section~\ref{subsec:A-stage4} we also use that $\eps_1<\frac1{4k}$
(Section~\ref{sec:blocks}): the $\beta_j$ and $\gamma_j$ are distinct, the $\gamma_j$ lie
within $\eps_1$ of $\frac12$, and $\beta_j\le\beta_k=\frac12-\frac1{4k}$.

\emph{Plan.} Part~(e) is a statement about finitely many lattice combs; it is
proved in Section~\ref{subsec:A-finite} by a triangularity argument, which is
used again twice. Parts~(a)--(c) concern the infinite carrier $L_\gamma$. In Zak
coordinates (Section~\ref{subsec:A-zak}) the support condition on $T$ and the
support condition on $\F T$ become triangularity conditions, called
\emph{flags}, on two arrays of moments $\mathbf A$ and $\mathbf B$, and the
Fourier transform becomes an explicit bounded operator $E$ with
$\mathbf B=E\mathbf A$, the \emph{gauge} (Section~\ref{subsec:A-moments}). The
proof then has four stages.
\begin{itemize}[leftmargin=2em]
\item \emph{Stage~1, uniqueness} (Section~\ref{subsec:A-stage1}): the flags
leave at most one free parameter, so $\dim\M_{L_\gamma}\le1$.
\item \emph{Stage~2, exclusion} (Section~\ref{subsec:A-stage2}): for elements of
Hermite order at most $P$, moments with weights that shrink as fast as the
clusters can be used, and in these weights the flags leave no free parameter.
This proves~(b).
\item \emph{Stage~3, construction} (Section~\ref{subsec:A-stage3}): the free
parameter of Stage~1 is realized by a limit of finite approximations whose
Hermite norms of order $18P+2$ are uniformly bounded. This proves~(a) and~(c).
\item \emph{Stage~4, head transfer} (Section~\ref{subsec:A-stage4}): inserting the
finite head $\beta_1,\dots,\beta_k$ costs two Hermite orders. This proves~(d).
\end{itemize}
The same arguments are carried out in the formal development (see the table in
Appendix~\ref{app:lean}); the account below is self-contained.
Table~\ref{tab:appA} lists the objects that the reader has to keep track of.

\begin{table}[!ht]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}}
\hline
Object & Meaning & Introduced in\\
\hline
$V$, $gV$ & Zak transforms of $T$ and $\F T$, cut off near the clusters at the
half-integers & Lemma~\ref{lem:zak}\\
$\phi_{i,e}$; $M(U)$; $\mathbb H$ & Newton test functions vanishing at the first $i$
cluster points; the weighted moment array of $U$; the Hilbert space of arrays &
\eqref{eq:newton}, \eqref{eq:moments}\\
$\mathbf A$, $\mathbf B$ & the moment arrays $M(V)$ and $M(gV)$ of $T$ and $\F T$ &
Lemma~\ref{lem:flags}\\
flags & triangularity of $\mathbf A$ and $\mathbf B$, which encodes the support
conditions & \eqref{eq:flags}, \eqref{eq:diagrel}\\
$E$ & the gauge, $\mathbf B=E\mathbf A$, which encodes the Fourier transform &
Lemma~\ref{lem:gauge}\\
$\mathcal H_A,\mathcal H_B,\mathcal D,\mathcal C,\mathcal G$; $P_\bullet$, $Q$ &
subspaces of $\mathbb H$ given by sets of index pairs, and the projections onto them &
before \eqref{eq:kernelop}\\
$\Sigma_A$, $\Sigma_B$ & graph maps, which encode the diagonal relations of the flags &
before \eqref{eq:kernelop}\\
$\mathcal T$; $a=(u,c)$ & the kernel operator, and its unknown: $u$ free, $c$
eliminated & \eqref{eq:kernelop}\\
$\mathcal K$ & the Schur complement, acting on $u$ & Stage~1\\
\hline
\end{tabular}
\caption{The objects of Appendix~\ref{app:rapid}.}\label{tab:appA}
\end{table}

\subsection{Two facts about the Hermite scale}\label{subsec:A-hermite}
We use the norm equivalence of Section~\ref{sec:prelim}: for integers $p\ge0$,
$\norm\varphi_p$ is equivalent to $\sum_{a+b\le2p}\norm{x^a\varphi^{(b)}}_{L^2}$.
Two consequences are used repeatedly. First, if $m\in C^\infty(\R)$ is
$1$-periodic, then multiplication by $m$ is bounded on $H_p$ and, by duality, on
$H_{-p}$, for every integer $p\ge0$; since $\F$ is unitary on $H_{\pm p}$, the same
holds for $\F^{-1}m\F$. Second, for $a\in[-1,1]$ and bounded coefficients
$(c_n)$,
\begin{equation}\label{eq:latticesampling}
 \Bigl|\sum_{n\in\Z}c_n\varphi(n+a)\Bigr|\le C\sup_n|c_n|\,\norm\varphi_1 .
\end{equation}
Indeed, by the Sobolev inequality on unit intervals,
$\sum_n(1+n^2)|\varphi(n+a)|^2\le C\int(1+x^2)(|\varphi|^2+|\varphi'|^2)\,dx\le
C\norm\varphi_1^2$, and it remains to apply the Cauchy--Schwarz inequality.

\subsection{Finitely many phases, and part~(e)}\label{subsec:A-finite}
For $a,b\in\R$ let $w_{a,b}=\sum_{n\in\Z}e^{2\pi\ii nb}\delta_{n+a}$. By
\eqref{eq:latticesampling}, $w_{a,b}\in H_{-1}$, and by Poisson summation
\begin{equation}\label{eq:Fwab}
 \F w_{a,b}=\sum_{l\in\Z}e^{-2\pi\ii a(l+b)}\delta_{l+b}=e^{-2\pi\ii ab}\,w_{b,-a}.
\end{equation}
Thus $w_{a,b}$ is a crystalline measure with support $a+\Z$ and spectrum $b+\Z$.
We write $S(\{x\})$ for the mass at $x$ of a locally atomic distribution $S$.

\begin{lemma}\label{lem:finitephase}
Let $A,B\subset\R$ be finite sets, each consisting of numbers that are pairwise
incongruent modulo $1$, and let $T\in\Sc'$ be locally atomic on $A+\Z$ with
$\F T$ locally atomic on $B+\Z$. Then $T=\sum_{a\in A,\,b\in B}c_{a,b}w_{a,b}$ for
unique coefficients $c_{a,b}\in\C$.
\end{lemma}

\begin{proof}
The trigonometric polynomial $p(\xi)=\prod_{b\in B}(e^{2\pi\ii\xi}-e^{2\pi\ii b})
=\sum_{l=0}^mp_le^{2\pi\ii l\xi}$, $m=\#B$, vanishes on $B+\Z$, so $p\,\F T=0$;
since $\F^{-1}(e^{2\pi\ii l\xi}\F T)=\tau_lT$, this says $\sum_lp_l\tau_lT=0$. For
$a\in A$ let $t_a(n)=T(\{n+a\})$. The mass of $\tau_lT$ at $n+a$ is $t_a(n+l)$,
so $\sum_lp_lt_a(n+l)=0$ for all $n$. This is a linear recurrence whose
characteristic polynomial $\prod_{b\in B}(w-e^{2\pi\ii b})$ has $m$ distinct roots,
so $t_a(n)=\sum_bc_{a,b}e^{2\pi\ii nb}$ for unique $c_{a,b}$. The distributions $T$
and $\sum c_{a,b}w_{a,b}$ are locally atomic on $A+\Z$ with the same masses, so
they coincide.
\end{proof}

\begin{lemma}[Finite critical caps]\label{lem:finitecap}
Let $r\ge1$, let $\alpha_1,\dots,\alpha_r\in(0,\frac12)$ be distinct and
$\alpha'_1,\dots,\alpha'_r\in(0,\frac12)$ be distinct, and let
$T=\sum c_{a,b}w_{a,b}$, the sum over $a\in\{\pm\alpha_j\}$ and
$b\in\{\pm\alpha'_j\}$. Suppose that $T$ has no mass at the points $n\pm\alpha_j$
with $|n|<j$, and $\F T$ has no mass at the points $n\pm\alpha'_j$ with $|n|<j$
\textup{(}$1\le j\le r$\textup{)}. Then $T=0$.
\end{lemma}

\begin{proof}
Let $\Xi=\{\pm\alpha_j\}$ and $\Xi'=\{\pm\alpha'_j\}$, and let $U$ be the measure
$\sum_{a,b}c_{a,b}\,\delta_a\otimes\delta_b$ on the finite grid $\Xi\times\Xi'$. Put
$g(x,y)=e^{-2\pi\ii xy}$. By the definition of $w_{a,b}$ and by \eqref{eq:Fwab},
for all functions $\psi$ on $\Xi$, $\psi'$ on $\Xi'$, and all $n\in\Z$,
\begin{equation}\label{eq:gridextract}
 \sum_{a\in\Xi}\psi(a)\,T(\{n+a\})=U\bigl(\psi(x)e^{2\pi\ii ny}\bigr),\qquad
 \sum_{b\in\Xi'}\psi'(b)\,\F T(\{n+b\})=(gU)\bigl(e^{-2\pi\ii nx}\psi'(y)\bigr).
\end{equation}

\emph{Moments.} Let $s(t)=\sin2\pi t$, $z(t)=1-\cos2\pi t$, $z_j=z(\alpha_j)$,
$D_i=\prod_{l\le i}(z-z_l)$, and $\phi_{i,0}=D_i$, $\phi_{i,1}=sD_i$ for
$0\le i<r$; put $\kappa_i=s(\alpha_{i+1})>0$. For a measure $u$ on $\Xi$ let
$m(u)\in\C^r\otimes\C^2$ have the entries $m(u)_{i,e}=\kappa_i^{-e}u(\phi_{i,e})$.
This map is bijective: the $z_j$ are distinct, so the restrictions to $\Xi$ of the
$D_i$, $i<r$, span the even functions on $\Xi$, and since $s$ is odd and does
not vanish on $\Xi$, the $sD_i$ span the odd ones. Define $m'$ on $\Xi'$ in the
same way, and put $\mathbf A=(m\otimes m')(U)$ and $\mathbf B=(m\otimes m')(gU)$,
with entries $\mathbf A_{ie,jf}$ and $\mathbf B_{ie,jf}$.

\emph{Flags.} We claim that
\begin{equation}\label{eq:finiteflags}
 \mathbf A_{ie,jf}=0\ \text{ if } i\ge j+f,\qquad
 \mathbf B_{ie,jf}=0\ \text{ if } j\ge i+e .
\end{equation}
The function $\phi'_{j,f}$ is a trigonometric polynomial with frequencies in
$[-j-f,j+f]$. By \eqref{eq:gridextract},
$U(\phi_{i,e}(x)e^{2\pi\ii ny})=\sum_a\phi_{i,e}(a)T(\{n+a\})$. For $|n|\le j+f$
the mass $T(\{n\pm\alpha_l\})$ vanishes unless $l\le|n|\le j+f$, while
$\phi_{i,e}(\pm\alpha_l)=0$ for $l\le i$; hence all terms vanish if $i\ge j+f$.
The second assertion follows in the same way from the second identity in
\eqref{eq:gridextract}.

\emph{The gauge.} Let $X=m\circ x\circ m^{-1}$ be the matrix of multiplication by
$x$ in the coordinates $m$, and define $X'$ likewise. The function
$x\phi_{i,e}$ vanishes at $\pm\alpha_l$ for $l\le i$, and the functions on $\Xi$
with this property are spanned by the $\phi_{i',e'}$ with $i'\ge i$; hence
$X_{(i,e),(i',e')}=0$ for $i'<i$. Evaluating at $\pm\alpha_{i+1}$, where the
$\phi_{i',e'}$ with $i'>i$ vanish, and using $\phi_{i,0}(\pm\alpha_{i+1})=D_i(\alpha_{i+1})\ne0$
and $\phi_{i,1}(\pm\alpha_{i+1})=\pm\kappa_iD_i(\alpha_{i+1})$, we find that
$x\phi_{i,0}-(\alpha_{i+1}/\kappa_i)\phi_{i,1}$ and
$x\phi_{i,1}-\alpha_{i+1}\kappa_i\phi_{i,0}$ lie in the span of the $\phi_{i',e'}$ with
$i'>i$. Thus the diagonal block of $X$ at level $i$ is $\alpha_{i+1}Q$, with
$Q=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$. On the finite grid,
multiplication by $x^ny^n$ is represented by $X^n\otimes X'^n$, so
$\mathbf B=E\mathbf A$ with $E=\exp(-2\pi\ii X\otimes X')$. Consequently the block
$(E\mathbf A)_{(i,j)}=((E\mathbf A)_{ie,jf})_{e,f}$ involves only the blocks
$\mathbf A_{(i',j')}$ with $i'\ge i$ and $j'\ge j$, and $E$ acts from $(i,j)$ to
$(i,j)$ by
\[
 \exp(-2\pi\ii\alpha_{i+1}\alpha'_{j+1}Q\otimes Q)=\cos\theta_{ij}\,I-\ii\sin\theta_{ij}\,Q\otimes Q,
 \qquad\theta_{ij}=2\pi\alpha_{i+1}\alpha'_{j+1}\in(0,\tfrac\pi2).
\]

\emph{Conclusion.} Suppose $\mathbf A\ne0$, and choose a nonzero block
$\mathbf A_{(i,j)}$ with $i+j$ maximal. Then $i\le j$ by \eqref{eq:finiteflags},
and $(E\mathbf A)_{(i,j)}=(\cos\theta_{ij}I-\ii\sin\theta_{ij}Q\otimes Q)\mathbf A_{(i,j)}$,
since all other contributing blocks have a larger value of $i+j$. If $i<j$, all
four entries of $\mathbf B_{(i,j)}$ vanish by \eqref{eq:finiteflags}, and the
$4\times4$ matrix is invertible, so $\mathbf A_{(i,j)}=0$. If $i=j$, the entries
of $\mathbf A_{(i,i)}$ with $f=0$ vanish, and the entries of $\mathbf B_{(i,i)}$
with $e=0$ vanish; in terms of the remaining entries this reads
$-\ii\sin\theta_{ii}\,\mathbf A_{i1,i1}=0$ and $\cos\theta_{ii}\,\mathbf A_{i0,i1}=0$,
so again $\mathbf A_{(i,i)}=0$. This contradiction shows that $\mathbf A=0$; hence
$U=0$ and $T=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rapid}(e)]
An element $w\in W_k$ is a combination of the $w_{a,b}$ with
$a,b\in\{\pm\beta_j:j\le k\}$, and the hypothesis of~(e) is that of
Lemma~\ref{lem:finitecap} with $r=k$ and $\alpha_j=\alpha'_j=\beta_j$.
\end{proof}

\subsection{Zak coordinates}\label{subsec:A-zak}
For $\Phi\in\Sc(\R^2)$ let $\widehat\Phi^{(2)}(x,n)=\int\Phi(x,y)e^{-2\pi\ii ny}\,dy$
and
\[
 \Zak^t\Phi(t)=\sum_{n\in\Z}(-1)^n\,\widehat\Phi^{(2)}\bigl(t-n-\tfrac12,n\bigr).
\]
This is a continuous linear map $\Sc(\R^2)\to\Sc(\R)$, and for $T\in\Sc'(\R)$ we
define $\Zak T\in\Sc'(\R^2)$ by $\Zak T(\Phi)=T(\Zak^t\Phi)$. For $T\in\Sc(\R)$,
$\Zak T(x,y)=\sum_n(-1)^nT(x+n+\frac12)e^{-2\pi\ii ny}$; thus $\Zak$ is the Zak
transform, recentred at the half-integers.

For a sequence $\eta=(\eta_j)_{j\ge1}$ with $0\le\eta_j\le10^{-12}$ and $\eta_j\to0$ we put
$\Xi_\eta=\{0\}\cup\{\pm\eta_j:j\ge1\}$. We fix an even function
$\chi\in C_c^\infty(-\frac14,\frac14)$ equal to $1$ on $[-10^{-6},10^{-6}]$ and,
for a distribution $S$ and $c\in\R$, we call $S_c(\psi)=S((\chi\psi)(\cdot-c))$
the \emph{cluster} of $S$ at $c$. If $S$ is locally atomic and its only atoms in
$c+\supp\chi$ lie in $c+\Xi_\eta$, then $S_c=\sum_{x\in\Xi_\eta}S(\{c+x\})\delta_x$.

\begin{lemma}\label{lem:zak}
Let $\eta,\eta'$ be as above, let $T\in\Sc'$ be supported in
$\frac12+\Xi_\eta+\Z$ with $\F T$ supported in $\frac12+\Xi_{\eta'}+\Z$, and put
\[
 V=e^{-\pi\ii y}\,\chi(x)\chi(y)\,\Zak T,\qquad g(x,y)=e^{-2\pi\ii xy}.
\]
Then $V$ is supported in $\Xi_\eta\times\Xi_{\eta'}$, and for all
$\psi\in C^\infty(\R)$ and $n\in\Z$,
\begin{align}
 V\bigl(\psi(x)\,e^{2\pi\ii(n+\frac12)y}\bigr)&=(-1)^n\,T_{n+\frac12}(\psi),\label{eq:zakphys}\\
 (gV)\bigl(e^{-2\pi\ii(n+\frac12)x}\,\psi(y)\bigr)&=\ii(-1)^n\,(\F T)_{n+\frac12}(\psi).\label{eq:zakfour}
\end{align}
Moreover, $T(\varphi)=V(G_\varphi)$ for $\varphi\in\Sc$, where
$G_\varphi(x,y)=\sum_n(-1)^n\varphi(x+n+\frac12)e^{2\pi\ii(n+\frac12)y}$. If
$T\in H_{-p}$ for an integer $p\ge0$, then
\begin{equation}\label{eq:zakorder}
 |V(q)|\le C_p\norm T_{-p}\norm q_{C^{2p}}\qquad(q\in C^\infty(\R^2)),
\end{equation}
where the $C^{2p}$ norm is taken on $\supp\chi\times\supp\chi$.
\end{lemma}

\begin{proof}
For $T\in\Sc$, Poisson summation applied to
$t\mapsto T(x+\frac12+t)e^{-2\pi\ii t(y+\frac12)}$ gives
\begin{equation}\label{eq:zakfourier}
 \Zak T(x,y)=e^{2\pi\ii(x+\frac12)(y+\frac12)}\,\Zak(\F T)(y,-x),
\end{equation}
and since both sides depend continuously on $T\in\Sc'$, \eqref{eq:zakfourier}
holds on $\Sc'$. Also $\Zak T(x,y+1)=\Zak T(x,y)$.

If $\Phi\in C_c^\infty(\R^2)$ vanishes on $N\times\R$, where $N$ is a $1$-periodic
open neighbourhood of $\Xi_\eta+\Z$, then $\Zak^t\Phi$ vanishes on $\frac12+N$,
which is a neighbourhood of $\supp T$; hence $\Zak T$ is supported in
$(\Xi_\eta+\Z)\times\R$. Applying this to $\F T$ and using \eqref{eq:zakfourier},
we see that $\Zak T$ is also supported in $\R\times(\Xi_{\eta'}+\Z)$. This gives the
support of $V$.

Let $\varrho\in C_c^\infty(-\frac34,\frac34)$ with $\varrho=1$ on $[-\frac14,\frac14]$
and $\sum_k\varrho(y+k)=1$. Then $\int\varrho(y)e^{-2\pi\ii my}\,dy=\delta_{m0}$ for
$m\in\Z$, so for $\psi\in C_c^\infty(\R)$ we have
$\Zak^t(\psi\otimes\varrho e^{2\pi\ii n\cdot})=(-1)^n\psi(\cdot-n-\frac12)$, that is,
$\Zak T(\psi\otimes\varrho e^{2\pi\ii n\cdot})=(-1)^nT(\psi(\cdot-n-\frac12))$. Since
$\chi=\varrho$ near $\Xi_{\eta'}+\Z$ and $\Zak T$ is supported in
$\R\times(\Xi_{\eta'}+\Z)$, we may replace $\varrho$ by $\chi$; with $\chi\psi$ in
place of $\psi$ this is \eqref{eq:zakphys}. For \eqref{eq:zakfour},
\eqref{eq:zakfourier} gives $gV=\ii\,e^{\pi\ii x}\chi(x)\chi(y)\,\Zak(\F T)(y,-x)$.
After the change of variables $(u,v)=(y,-x)$, and since $\chi$ is even, the left
side of \eqref{eq:zakfour} becomes
$\ii\,\Zak(\F T)\bigl((\chi\psi)(u)\,\chi(v)e^{2\pi\ii nv}\bigr)$, and the previous
argument, applied to $\F T$ (whose Fourier transform $\check T$ is supported in
$\frac12+\Xi_\eta+\Z$, because $\Xi_\eta$ is symmetric and $-\frac12\equiv\frac12$ modulo
$1$), gives \eqref{eq:zakfour}.

For $\varphi\in\Sc$ we have $T(\varphi)=\sum_nT(\chi(\cdot-n-\frac12)\varphi)$,
because $\sum_n\chi(\cdot-n-\frac12)=1$ near $\supp T$, and by \eqref{eq:zakphys}
the $n$-th term is $(-1)^nV\bigl(\varphi(x+n+\frac12)e^{2\pi\ii(n+\frac12)y}\bigr)$.
Summing gives $T(\varphi)=V(G_\varphi)$, since the series defining $G_\varphi$
converges in $C^\infty(\R^2)$.

Finally, $V(q)=T(\Zak^t\Phi)$ with $\Phi=e^{-\pi\ii y}\chi(x)\chi(y)q$. Since $\Phi$
is supported in $(-\frac14,\frac14)^2$, we have
$\Zak^t\Phi(t)=(-1)^n\widehat\Phi^{(2)}(t-n-\frac12,n)$ for $|t-n-\frac12|<\frac12$. For
$a+b\le2p$ we expand $(x+n+\frac12)^a=\sum_{l\le a}\binom aln^l(x+\frac12)^{a-l}$ and
use $n^l\widehat\Phi^{(2)}(x,n)=(2\pi\ii)^{-l}\widehat{\partial_y^l\Phi}{}^{(2)}(x,n)$
together with Parseval's identity in $y$; this gives
$\norm{t^a\partial^b\Zak^t\Phi}_{L^2}\le C\sum_{l\le a}\norm{\partial_y^l\partial_x^b\Phi}_{L^2}
\le C\norm q_{C^{2p}}$, and \eqref{eq:zakorder} follows from the norm equivalence.
\end{proof}

\subsection{Newton moments and the gauge}\label{subsec:A-moments}
Let $\eta$ be a nonincreasing sequence with $0\le\eta_j\le10^{-12}$ and $\eta_j\to0$;
zeros are allowed. Put
\begin{equation}\label{eq:newton}
\begin{gathered}
 z(t)=1-\cos2\pi t,\qquad a_j=z(\eta_j),\qquad D_i=\prod_{l\le i}(z-a_l),\\
 \phi_{i,0}=\cos(\pi t)\,D_i,\qquad\phi_{i,1}=\sin(\pi t)\,D_i\qquad(i\ge0).
\end{gathered}
\end{equation}
The function $\phi_{i,e}$ vanishes at $\pm\eta_l$ for $l\le i$. It is a
trigonometric polynomial with frequencies in $\{\pm\frac12,\dots,\pm(i+\frac12)\}$,
and its coefficients at the extreme frequencies $i+\frac12$ and $-(i+\frac12)$ are
$h_i$ and $h_i$ if $e=0$, and $-\ii h_i$ and $\ii h_i$ if $e=1$, where
$h_i=(-1)^i2^{-i-1}$. Since $D_i$ is a polynomial of degree exactly $i$ in
$\cos2\pi t$, the $\phi_{i,e}$ span the trigonometric polynomials with
half-integer frequencies.

Given two such sequences, $\eta$ for the variable $x$ and $\eta'$ for $y$, positive
weights $(\omega_i)$ and $(\omega'_j)$, and $\kappa>0$, we define, for a
distribution $U$ on $\R^2$ with compact support in $(-10^{-3},10^{-3})^2$, the
\emph{moment array}
\begin{equation}\label{eq:moments}
 M(U)_{ie,jf}=\frac{U\bigl(\phi_{i,e}(x)\,\phi'_{j,f}(y)\bigr)}{\omega_i\,\omega'_j\,\kappa^{e+f}}
 \qquad(i,j\ge0,\ e,f\in\{0,1\}),
\end{equation}
where $\phi'$ is built from $\eta'$. Write $I=\NN_0\times\{0,1\}$ and
$\mathbb H=\ell^2(I)\otimes\ell^2(I)=\ell^2(I\times I)$.

\begin{lemma}\label{lem:faithful}
If $U$ is a distribution with compact support in $(-\frac14,\frac14)^2$ such that
$U(\phi_{i,e}\otimes\phi'_{j,f})=0$ for all $i,j,e,f$, then $U=0$.
\end{lemma}

\begin{proof}
The products $\phi_{i,e}(x)\phi'_{j,f}(y)$ span the trigonometric polynomials in
$(x,y)$ with half-integer frequencies, so $e^{\pi\ii(x+y)}U$ annihilates every
$e^{2\pi\ii(mx+m'y)}$, $m,m'\in\Z$. Its periodization to $\R^2/\Z^2$ therefore
vanishes, and since its support lies inside a single period cell,
$e^{\pi\ii(x+y)}U=0$.
\end{proof}

\begin{lemma}[Flags]\label{lem:flags}
Let $\eps,\delta$ be nonincreasing sequences with values in $[0,10^{-12}]$ tending to
$0$, put
$\alpha_j=\frac12-\eps_j$ and $\alpha'_j=\frac12-\delta_j$, and let
$T\in\Ncal(L_{\alpha'},L_\alpha)$, where
$L_\alpha=\{n\pm\alpha_j:j\ge1,\ |n|\ge j\}$ as in Section~\ref{sec:blocks} (if
$\eps_j=0$, the corresponding points are half-integers). Let $V$ be as in
Lemma~\ref{lem:zak} with $\eta=\eps$ and $\eta'=\delta$, and let
$\mathbf A=M(V)$ and $\mathbf B=M(gV)$, built with $\eps$ in $x$ and $\delta$ in
$y$, for arbitrary weights and $\kappa$. Then
\begin{equation}\label{eq:flags}
 \mathbf A_{ie,jf}=0\ \ (i>j),\qquad\mathbf B_{ie,jf}=0\ \ (j>i),
\end{equation}
and, with $t_i=\tan(\pi\eps_{i+1})$ and $t'_i=\tan(\pi\delta_{i+1})$,
\begin{equation}\label{eq:diagrel}
 \mathbf A_{i1,i0}=\ii t_i\mathbf A_{i0,i1},\quad
 \mathbf A_{i1,i1}=-\frac{\ii t_i}{\kappa^2}\mathbf A_{i0,i0},\quad
 \mathbf B_{i0,i1}=-\ii t'_i\mathbf B_{i1,i0},\quad
 \mathbf B_{i1,i1}=\frac{\ii t'_i}{\kappa^2}\mathbf B_{i0,i0}.
\end{equation}
\end{lemma}

\begin{proof}
Since $n+\alpha_l=n+\frac12-\eps_l$ and $(n+1)-\alpha_l=n+\frac12+\eps_l$, the
cluster of $T$ at $n+\frac12$ is $\sum_{x\in\Xi_n}T(\{n+\frac12+x\})\delta_x$, where
\begin{equation}\label{eq:clusterset}
 \Xi_n=\{-\eps_l:\ l\le|n|\}\cup\{\eps_l:\ l\le|n+1|\};
\end{equation}
the clusters of $\F T$ are described in the same way, with $\delta$ in place of
$\eps$. Expanding $\phi'_{j,f}$ in the exponentials $e^{2\pi\ii(n+\frac12)y}$,
$-j-1\le n\le j$, and using \eqref{eq:zakphys}, we see that
$V(\phi_{i,e}\otimes\phi'_{j,f})$ is a combination of the numbers
$T_{n+\frac12}(\phi_{i,e})$ with $-j-1\le n\le j$. For these $n$ the set $\Xi_n$
contains only points $\pm\eps_l$ with $l\le j+1$, at which $\phi_{i,e}$ vanishes if
$i\ge j+1$. This proves the first part of \eqref{eq:flags}; the second follows in
the same way from \eqref{eq:zakfour}, by expanding $\phi_{i,e}(x)$ in the
exponentials $e^{-2\pi\ii(n+\frac12)x}$, $-i-1\le n\le i$.

Now let $i=j$. Then $\phi_{i,e}$ vanishes at every point of the sets $\Xi_n$ with
$-i-1\le n\le i$ except at $\eps_{i+1}\in\Xi_i$ and at $-\eps_{i+1}\in\Xi_{-i-1}$, and
these two clusters are extracted by the extreme frequencies $\pm(i+\frac12)$ of
$\phi'_{i,f}$. Put $X_+=(-1)^iT(\{i+\frac12+\eps_{i+1}\})$,
$X_-=(-1)^{i+1}T(\{-i-\frac12-\eps_{i+1}\})$, $c=\cos\pi\eps_{i+1}$,
$s=\sin\pi\eps_{i+1}$ and $D=D_i(\eps_{i+1})$. By \eqref{eq:zakphys} and the values of
the extreme coefficients,
\begin{gather*}
 V(\phi_{i,0}\otimes\phi'_{i,0})=h_icD(X_++X_-),\qquad
 V(\phi_{i,0}\otimes\phi'_{i,1})=-\ii h_icD(X_+-X_-),\\
 V(\phi_{i,1}\otimes\phi'_{i,0})=h_isD(X_+-X_-),\qquad
 V(\phi_{i,1}\otimes\phi'_{i,1})=-\ii h_isD(X_++X_-),
\end{gather*}
and the first two relations of \eqref{eq:diagrel} follow after normalization. For
$\mathbf B$ the roles of the variables are exchanged. By \eqref{eq:zakfour}, the
frequency $i+\frac12$ of $\phi_{i,e}(x)$ extracts the cluster of $\F T$ at
$-i-\frac12$, whose only point not annihilated by $\phi'_{i,f}$ is $-\delta_{i+1}$,
and the frequency $-(i+\frac12)$ extracts the cluster at $i+\frac12$, with the point
$\delta_{i+1}$. With $Y_+=\ii(-1)^i\,\F T(\{i+\frac12+\delta_{i+1}\})$ and
$Y_-=\ii(-1)^{i+1}\,\F T(\{-i-\frac12-\delta_{i+1}\})$, the same computation gives
$(gV)(\phi_{i,1}\otimes\phi'_{i,0})=\ii h_ic'D'(Y_+-Y_-)$,
$(gV)(\phi_{i,0}\otimes\phi'_{i,1})=h_is'D'(Y_+-Y_-)$,
$(gV)(\phi_{i,0}\otimes\phi'_{i,0})=h_ic'D'(Y_++Y_-)$ and
$(gV)(\phi_{i,1}\otimes\phi'_{i,1})=\ii h_is'D'(Y_++Y_-)$, where $c',s',D'$ are formed
with $\delta_{i+1}$. This gives the last two relations.
\end{proof}

\begin{lemma}[The gauge]\label{lem:gauge}
In the setting of \eqref{eq:moments}, suppose that $\omega_{i+1}=\lambda_{i+1}\omega_i$
with $0<\lambda_i\le10^{-3}$, and let $S$ be the backward shift on $\ell^2(\NN_0)$,
$(Su)_i=u_{i+1}$. Put
\[
 J=\operatorname{diag}(a_{i+1})+\operatorname{diag}(\lambda_{i+1})\,S,\qquad
 \mathsf s=\begin{pmatrix}0&\kappa(2-J)\\ J/\kappa&0\end{pmatrix}
\]
on $\ell^2(I)=\ell^2(\NN_0)\oplus\ell^2(\NN_0)$ \textup{(}parities $0$ and $1$\textup{)},
and define $J'$ and $\mathsf s'$ from $\eta'$ and $\lambda'$ in the same way. Assume
that $\norm{\mathsf s},\norm{\mathsf s'}\le\frac12$, and put
$X=\frac1{2\pi}\arcsin\mathsf s$, $X'=\frac1{2\pi}\arcsin\mathsf s'$ and
$E=\exp(-2\pi\ii X\otimes X')$. Let $K=[-10^{-2},10^{-2}]^2$, and let $U$ be a
distribution with compact support in $(-10^{-3},10^{-3})^2$ such that
$M(fU)\in\mathbb H$ and $\norm{M(fU)}_{\mathbb H}\le C\norm f_{C^N(K)}$ for all
$f\in C^\infty(\R^2)$, for some $C$ and $N$. Then $M(gU)=E\,M(U)$.
\end{lemma}

\begin{proof}
The identities
\[
 zD_i=D_{i+1}+a_{i+1}D_i,\qquad\sin(2\pi t)\cos(\pi t)=(2-z)\sin(\pi t),\qquad
 \sin(2\pi t)\sin(\pi t)=z\cos(\pi t)
\]
show that, entry by entry,
\[
 M(\sin(2\pi x)\,U)=(\mathsf s\otimes I)M(U),\qquad\text{hence}\qquad
 M(p(\sin2\pi x)\,U)=(p(\mathsf s)\otimes I)M(U)
\]
for every polynomial $p$; the entries on the right are finite sums. On $[-10^{-2},10^{-2}]$ we have
$2\pi x=\arcsin(\sin2\pi x)$, and the Taylor series of $\arcsin$ converges there in
every $C^N$ norm, since $|\sin2\pi x|<\frac1{10}$; it also converges in operator norm
at $\mathsf s$. By the assumed continuity of $f\mapsto M(fU)$ in $C^N(K)$,
$M(xU)=(X\otimes I)M(U)$; likewise $M(yU)=(I\otimes X')M(U)$, and the same holds
with $fU$ in place of $U$. The exponential series of $g$ converges in every
$C^N(K)$ norm, and that of $E$ in operator norm, so
\[
 M(gU)=\sum_n\frac{(-2\pi\ii)^n}{n!}(X\otimes X')^nM(U)=E\,M(U).
\]
\end{proof}

\emph{The kernel equation.} We use the following subspaces of $\mathbb H$,
described by the index pairs $((i,e),(j,f))$ they contain: $\mathcal H_A$, the
pairs with $i<j$ and the diagonal pairs ($i=j$) of parity $ef\in\{00,01\}$;
$\mathcal H_B$, the pairs with $i>j$ and the diagonal pairs of parity
$ef\in\{00,10\}$; $\mathcal D$ and $\mathcal G$, the diagonal pairs of parity $00$
and $11$; and $\mathcal C=\mathcal H_A\ominus\mathcal D$. Let
$P_A,P_B,P_{\mathcal D},P_{\mathcal C},P_{\mathcal G}$ be the orthogonal projections,
and $Q=I-P_B$, so that $Q\mathbb H=\mathcal C\oplus\mathcal G$. Given sequences
$(t_i)$ and $(t'_i)$, define the \emph{graph maps} $\Sigma_A$ and $\Sigma_B$ by
\[
 \Sigma_A:\ e_{i0,i0}\mapsto-\frac{\ii t_i}{\kappa^2}e_{i1,i1},\quad e_{i0,i1}\mapsto\ii t_ie_{i1,i0};
 \qquad
 \Sigma_B:\ e_{i0,i0}\mapsto\frac{\ii t'_i}{\kappa^2}e_{i1,i1},\quad e_{i1,i0}\mapsto-\ii t'_ie_{i0,i1},
\]
and zero on all other basis vectors. Then \eqref{eq:flags} and \eqref{eq:diagrel}
say exactly that $\mathbf A=(I+\Sigma_A)P_A\mathbf A$ and
$\mathbf B=(I+\Sigma_B)P_B\mathbf B$. If moreover $\mathbf B=E\mathbf A$, then,
applying $Q$ and using $QP_B=0$ and $Q\Sigma_B=\Sigma_B$, we get
$QE\mathbf A=\Sigma_BP_BE\mathbf A$, that is,
\begin{equation}\label{eq:kernelop}
 \mathcal Ta=0,\qquad
 \mathcal T=(Q-\Sigma_BP_B)\,E\,(I+\Sigma_A)\big|_{\mathcal H_A},\qquad a=P_A\mathbf A .
\end{equation}
We write $a=(u,c)$ with $u=P_{\mathcal D}a$, identified with the sequence
$(u_i)=(\mathbf A_{i0,i0})\in\ell^2(\NN_0)$, and $c=P_{\mathcal C}a$. The operator
$\mathcal T$ maps $\mathcal D\oplus\mathcal C$ to $\mathcal C\oplus\mathcal G$, and
$Q|_{\mathcal H_A}$ is the map $(u,c)\mapsto(c,0)$.

\emph{How the kernel equation is used.} The diagonal part $u\in\mathcal D$ of the
unknown is free, and its remaining part $c\in\mathcal C$ is eliminated. Since
$\mathcal T$ is a small perturbation of $Q|_{\mathcal H_A}$, the equation splits into
two components:
\[
\begin{array}{lll}
 \mathcal C\text{-component:} & \mathcal T_{\mathcal{CD}}u+\mathcal T_{\mathcal{CC}}c=0,
 \quad \mathcal T_{\mathcal{CC}}\approx I & \Longrightarrow\ c\text{ is determined by }u;\\[2pt]
 \mathcal G\text{-component:} & \mathcal T_{\mathcal{GD}}u+\mathcal T_{\mathcal{GC}}c=0
 & \Longrightarrow\ \text{one equation for }u\in\ell^2(\NN_0).
\end{array}
\]
The dimension of the space of solutions is therefore decided by the
$\mathcal G$-component alone. In Stage~1, with the weights $\omega_i=\vartheta^i$, it
becomes $\mathcal Ku=0$, where $\mathcal K$ is a perturbation of a multiple of the
backward shift, whose kernel is one-dimensional. In Stage~2, with weights that
shrink as fast as the clusters, its leading part is a positive diagonal operator,
and it forces $u=0$.

\subsection{Stage 1: at most one dimension}\label{subsec:A-stage1}
Let $\eps$ be a nonincreasing sequence with values in $[0,10^{-12}]$ tending to $0$, let
$\gamma^\eps_j=\frac12-\eps_j$, and consider
$L_{\gamma^\eps}=\{n\pm\gamma^\eps_j:\ j\ge1,\ |n|\ge j\}$. In this subsection
$\vartheta=2^{-12}$, and we use \eqref{eq:moments} with $\eta=\eta'=\eps$,
$\omega_i=\omega'_i=\vartheta^i$ and $\kappa=\vartheta^{1/2}$; thus
$\lambda_i=\vartheta$ in Lemma~\ref{lem:gauge}, and $t_i=t'_i=\tan(\pi\eps_{i+1})\le\vartheta^3$
and $a_i\le\vartheta^6$. For $T\in\M_{L_{\gamma^\eps}}$ we let $V$ be as in
Lemma~\ref{lem:zak}, $\mathbf A=M(V)$ and $\mathbf B=M(gV)$.

\begin{proposition}\label{prop:stage1}
In this setting $\mathbf A,\mathbf B\in\mathbb H$ and $\mathbf B=E\mathbf A$, and there
is a vector $\bar u=\bar u(\eps)\in\ell^2(\NN_0)$ with $\bar u_0=1$, depending only
on $\eps$, such that $u=(\mathbf A_{i0,i0})_{i\ge0}$ satisfies $u=u_0\,\bar u$ for
every $T\in\M_{L_{\gamma^\eps}}$. If $u_0=0$, then $T=0$; in particular
$\dim\M_{L_{\gamma^\eps}}\le1$. Finally $\norm{\bar u}\le\frac{11}{10}$ and
$\norm{\mathbf A}\le2|u_0|$.
\end{proposition}

\begin{proof}
\emph{Membership.} Let $\chi_0\in C_c^\infty(-10^{-3},10^{-3})$ equal $1$ near
$[-10^{-12},10^{-12}]$. For $|t|\le10^{-3}$ we have $z(t)\le2\pi^2t^2<\vartheta/4$, so
$|z(t)-a_l|<\vartheta/2$, and the Leibniz rule gives
$\norm{\chi_0\phi_{i,e}}_{C^N}\le C_N(1+i)^N(\vartheta/2)^i$. Since $V$ has compact
support, it has finite order $N$, and
$|M(fV)_{ie,jf}|\le C\norm f_{C^N}(1+i)^N(1+j)^N2^{-i-j}\kappa^{-2}$. Hence
$M(fV)\in\mathbb H$, continuously in $f\in C^N$, and Lemma~\ref{lem:gauge} gives
$\mathbf B=E\mathbf A$ (the hypothesis $\norm{\mathsf s}\le\frac12$ is verified
below). By Lemma~\ref{lem:flags} and \eqref{eq:kernelop}, $a=P_A\mathbf A$
satisfies $\mathcal Ta=0$, and $\mathbf A=(I+\Sigma_A)a$.

\emph{Estimates.} We have $\norm J\le\vartheta+\vartheta^6<2\vartheta$ and, since
$\vartheta/\kappa=\kappa$, $\norm{\mathsf s}\le\kappa(2+2\vartheta)<3\kappa$. As the
Taylor coefficients of $\arcsin$ are nonnegative,
$\norm X\le\frac1{2\pi}\arcsin(3\kappa)<\frac\kappa2$, so that
$Z_0=-2\pi\ii X\otimes X$ satisfies $\norm{Z_0}<\frac\pi2\kappa^2<2\vartheta$. Hence
\[
 \norm{E-I}<3\vartheta,\qquad\norm{E-I-Z_0}<4\vartheta^2,\qquad
 \norm{\Sigma_A},\norm{\Sigma_B}\le\vartheta^2 ,
\]
and, writing $\mathcal T-Q=Q(E-I)(I+\Sigma_A)+Q\Sigma_A-\Sigma_BP_BE(I+\Sigma_A)$ on
$\mathcal H_A$,
\begin{equation}\label{eq:TminusQ}
 \norm{\mathcal T-Q|_{\mathcal H_A}}\le3\vartheta(1+\vartheta^2)+\vartheta^2
 +\vartheta^2(1+3\vartheta)(1+\vartheta^2)<4\vartheta .
\end{equation}

\emph{The leading term.} Write $\mathcal T$ in block form with respect to
$\mathcal D\oplus\mathcal C\to\mathcal C\oplus\mathcal G$. By \eqref{eq:TminusQ},
$\mathcal T_{\mathcal{CC}}$ is invertible with $\norm{\mathcal T_{\mathcal{CC}}^{-1}}<2$,
and $\norm{\mathcal T_{\mathcal{CD}}},\norm{\mathcal T_{\mathcal{GC}}}<4\vartheta$. If
$\mathcal T(u,c)=0$, then $c=-\mathcal T_{\mathcal{CC}}^{-1}\mathcal T_{\mathcal{CD}}u$ and
$\mathcal Ku=0$, where
\[
 \mathcal K=\mathcal T_{\mathcal{GD}}-\mathcal T_{\mathcal{GC}}\mathcal T_{\mathcal{CC}}^{-1}\mathcal T_{\mathcal{CD}}
 :\ \ell^2(\NN_0)\to\ell^2(\NN_0),
\]
$\mathcal D$ and $\mathcal G$ being identified with $\ell^2(\NN_0)$ through the
diagonal index. For $u\in\mathcal D$ we have $(I+\Sigma_A)u=u+\Sigma_Au$ with
$\Sigma_Au\in\mathcal G$, and $P_{\mathcal G}u=0$, so
\[
 \mathcal T_{\mathcal{GD}}u=P_{\mathcal G}Z_0u+P_{\mathcal G}(E-I-Z_0)u+\Sigma_Au
 +P_{\mathcal G}(E-I)\Sigma_Au-P_{\mathcal G}\Sigma_BP_BE(I+\Sigma_A)u ,
\]
where the last four terms have total norm less than $7\vartheta^2\norm u$. In
$P_{\mathcal G}Z_0|_{\mathcal D}$ only the block $X_{10}$ of $X$ from parity $0$ to
parity $1$ enters: $(P_{\mathcal G}Z_0u)_i=-2\pi\ii\sum_l(X_{10})_{il}^2u_l$. Now
$\arcsin\mathsf s=\mathsf s\,h(\mathsf s^2)$ with
$h(w)=\sum_m\binom{2m}m\frac{w^m}{4^m(2m+1)}$, and $\mathsf s^2=\Psi\oplus\Psi$ with
$\Psi=J(2-J)$, so $X_{10}=Y\,h(\Psi)$ with $Y=J/(2\pi\kappa)$. From
$\norm\Psi<5\vartheta$ we get $\norm{h(\Psi)-I}<\vartheta$, and with $\norm Y<\kappa/3$
this gives $\norm{X_{10}-Y}<\kappa\vartheta/3$ and $\norm{X_{10}}<\kappa/2$. For the
entrywise squares $M\circ M$ of bounded matrices,
$\norm{M\circ M-N\circ N}\le\norm{M-N}\norm{M+N}$, so replacing $X_{10}$ by $Y$
costs less than $2\vartheta^2$; and the entrywise square of
$Y=(\vartheta S+\operatorname{diag}(a_{i+1}))/(2\pi\kappa)$ is
$(\vartheta^2S+\operatorname{diag}(a_{i+1}^2))/(4\pi^2\vartheta)$. Altogether
\begin{equation}\label{eq:schur}
 \mathcal K=c_0S+\mathcal E,\qquad c_0=-\frac{\ii\vartheta}{2\pi},\qquad
 \norm{\mathcal E}<3\vartheta^2+7\vartheta^2+2\,(4\vartheta)^2=42\vartheta^2,
\end{equation}
so that $\norm{\mathcal E}/|c_0|<270\vartheta<\frac1{10}$. The leading term of
$\mathcal K$ is thus a multiple of the backward shift.

\emph{The kernel.} Let $S^*$ be the forward shift, so that $SS^*=I$. Then
$\mathcal KS^*=c_0I+\mathcal ES^*$ is invertible. If $\mathcal Ku=0$, write
$u=u_0e_0+S^*Su$; then $u_0\mathcal Ke_0+\mathcal KS^*(Su)=0$, so
$Su=-u_0(\mathcal KS^*)^{-1}\mathcal Ke_0$ and $u=u_0\bar u$ with
\begin{equation}\label{eq:ubar}
 \bar u=e_0-S^*(\mathcal KS^*)^{-1}\mathcal Ke_0 .
\end{equation}
Since $Se_0=0$, $\norm{\mathcal Ke_0}=\norm{\mathcal Ee_0}$, and therefore
$\norm{\bar u-e_0}\le\norm{\mathcal E}/(|c_0|-\norm{\mathcal E})<\frac1{10}$. If
$u_0=0$, then $u=0$, hence $c=0$, $a=0$ and $\mathbf A=0$, so that $V=0$ by
Lemma~\ref{lem:faithful}; by \eqref{eq:zakphys} all clusters of $T$ vanish, and
$T=0$ because $T$ is supported in $\frac12+\Xi_\eps+\Z$. Finally,
$\norm c\le8\vartheta\norm u$, so
$\norm{\mathbf A}\le(1+\vartheta^2)(1+8\vartheta)\frac{11}{10}|u_0|<2|u_0|$.
\end{proof}

\begin{lemma}\label{lem:stage1shift}
In the setting of Proposition~\ref{prop:stage1}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item there is an absolute constant $C_*$ with
$\norm{\bar u(\eps)-e_0}\le C_*\sup_j\eps_j$;
\item for $h\ge0$ let $\eps^{[h]}=(\eps_{h+1},\eps_{h+2},\dots)$; then
$(u_{h+i})_{i\ge0}=u_h\,\bar u(\eps^{[h]})$, and the restriction of $\mathbf A$ to
the index pairs with $\max(i,j)\ge h$ has norm at most $2|u_h|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For the zero sequence, $J=\vartheta S$ annihilates $e_0$, so $X$ annihilates
$e_{(0,0)}$, $E$ fixes $e_{00,00}$, and $\Sigma_A=\Sigma_B=0$; hence
$\mathcal Te_{00,00}=Qe_{00,00}=0$, and $\mathcal K(0)e_0=0$. In general
$\norm{J(\eps)-J(0)}\le2\pi^2\sup_j\eps_j^2$ and
$\norm{\Sigma_A},\norm{\Sigma_B}\le4\sup_j\eps_j/\vartheta$. The operators $X$,
$E$, $\mathcal T$, $\mathcal T_{\mathcal{CC}}^{-1}$ and $\mathcal K$ are obtained from
$J$, $\Sigma_A$ and $\Sigma_B$ by norm-convergent power series, products and
inverses whose arguments stay in fixed balls, so
$\norm{\mathcal K(\eps)-\mathcal K(0)}\le C\sup_j\eps_j$ with an absolute constant $C$.
By \eqref{eq:ubar}, $\norm{\bar u(\eps)-e_0}\le\norm{(\mathcal KS^*)^{-1}}
\norm{(\mathcal K(\eps)-\mathcal K(0))e_0}\le C_*\sup_j\eps_j$.

(ii) The operators $J$ and $\mathsf s$, and hence $X$, $E$, $\Sigma_A$, $\Sigma_B$ and
$\mathcal T$, have the following property: each entry of the image involves only
entries at indices that are at least as large, coordinatewise. Consequently the
subarray $(\mathbf A_{(h+i)e,(h+j)f})_{i,j\ge0}$ satisfies \eqref{eq:flags},
\eqref{eq:diagrel} and $\mathbf B=E\mathbf A$ for the sequence $\eps^{[h]}$, with the
same weights, and its diagonal of parity $00$ is $(u_{h+i})_{i\ge0}$. The proof of
Proposition~\ref{prop:stage1} used only these relations, so
$(u_{h+i})=u_h\bar u(\eps^{[h]})$. For the second assertion, let $U_h$ be the set of
index pairs with $\max(i,j)\ge h$. By the same property, the restriction to $U_h$
of the equation $\mathcal T_{\mathcal{CC}}c=-\mathcal T_{\mathcal{CD}}u$ involves only
$c|_{U_h}$ and $(u_l)_{l\ge h}$, and the compression of $\mathcal T_{\mathcal{CC}}$ to
$U_h$ is within $4\vartheta$ of the identity. Hence
$\norm{c|_{U_h}}\le8\vartheta\norm{(u_l)_{l\ge h}}\le9\vartheta|u_h|$, and
$\norm{\mathbf A|_{U_h}}\le(1+\vartheta^2)(\frac{11}{10}+9\vartheta)|u_h|<2|u_h|$.
\end{proof}

\subsection{Stage 2: exclusion at low Hermite order}\label{subsec:A-stage2}
In this subsection $\rho=10^{-12}$ and $\kappa=\rho^{1/4}$. Let $\eps$ and $\delta$
be nonincreasing sequences of positive numbers tending to $0$, and let the weights
be
\[
 \omega_i=\prod_{l\le i}\lambda_l,\qquad\omega'_j=\prod_{l\le j}\lambda'_l,
 \qquad\text{where}\quad\eps_l\le\lambda_l\le\min\{\rho,64\eps_l\},\quad
 \delta_l\le\lambda'_l\le\min\{\rho,64\delta_l\}.
\]
These weights shrink as fast as the clusters do.

\begin{proposition}[Weighted contraction]\label{prop:contraction}
Let $\mathbf A\in\mathbb H$ satisfy \eqref{eq:flags} and \eqref{eq:diagrel}, with
$t_i=\tan\pi\eps_{i+1}$ and $t'_i=\tan\pi\delta_{i+1}$, and suppose that
$\mathbf B=E\mathbf A$ satisfies them as well, where $E$ is the operator of
Lemma~\ref{lem:gauge} for the present weights. Then $\mathbf A=0$.
\end{proposition}

\begin{proof}
Here $J=D_\lambda J_1$ with $D_\lambda=\operatorname{diag}(\lambda_{i+1})$ and
$J_1=S+\operatorname{diag}(a_{i+1}/\lambda_{i+1})$; since $a_l\le2\pi^2\eps_l^2$ and
$\lambda_l\ge\eps_l$, we have $\norm{J_1}<2$ and $\norm J<2\rho$. Hence
$\norm{\mathsf s}<3\kappa$, the operator $\Psi=J(2-J)$ has norm less than $5\rho$,
and
\[
 X=\frac1{2\pi}\,\mathsf s\,h(\mathsf s^2)
 =\begin{pmatrix}0&\kappa U_1\\ D_\lambda V_1/\kappa&0\end{pmatrix},\qquad
 X^2=\begin{pmatrix}\Upsilon&0\\0&\Upsilon\end{pmatrix},\qquad\Upsilon=D_\lambda W_1,
\]
with $U_1=(2-J)h(\Psi)/2\pi$, $V_1=J_1h(\Psi)/2\pi$ and
$W_1=J_1(2-J)h(\Psi)^2/4\pi^2$, all of norm less than $1$; in particular
$\norm X\le\kappa$ and $\norm\Upsilon\le\rho$. The same holds for $X'$, with
$\lambda'$. Consequently $\norm{E-I}\le e^{2\pi\kappa^2}-1<7\sqrt\rho$, and
$\norm{\Sigma_A},\norm{\Sigma_B}\le\tan(\pi\rho)/\kappa^2<4\sqrt\rho$. As in
\eqref{eq:TminusQ},
\[
 \norm{\mathcal T-Q|_{\mathcal H_A}}\le d_0:=16\sqrt\rho .
\]

The key point is that the diagonal entries of parity $11$ of $(E-I)\mathbf A$
carry the factor $\lambda_{i+1}\lambda'_{i+1}$:
\begin{equation}\label{eq:rowfactor}
 P_{\mathcal G}(E-I)=\kappa^{-2}D_{\lambda\lambda'}Z,\qquad\norm Z<8,
\end{equation}
where $D_{\lambda\lambda'}=\operatorname{diag}(\lambda_{i+1}\lambda'_{i+1})$. Indeed, in
$(X\otimes X')^n$ an output of parity $11$ arises, in the first factor, through
the block $D_\lambda V_1\Upsilon^q/\kappa$ (from parity $0$) if $n=2q+1$, and
through $\Upsilon^q=D_\lambda W_1\Upsilon^{q-1}$ (from parity $1$) if $n=2q\ge2$, and
similarly in the second factor. In both cases the diagonal factors $D_\lambda$ and
$D_{\lambda'}$ appear on the left, and summing the exponential series gives
\eqref{eq:rowfactor} with
$\norm Z\le\sum_{q\ge0}\frac{(2\pi)^{2q+1}\rho^{2q}}{(2q+1)!}
+\kappa^2\sum_{q\ge1}\frac{(2\pi)^{2q}\rho^{2q-2}}{(2q)!}<8$.

Now let $a=(u,c)$ satisfy $\mathcal Ta=0$, as in \eqref{eq:kernelop}. The
$\mathcal C$-component of this equation gives $\norm c\le d_0(1-d_0)^{-1}\norm u$.
For the $\mathcal G$-component, note that $P_{\mathcal G}a=0$,
$P_{\mathcal G}\Sigma_A=-\ii\operatorname{diag}(t_i/\kappa^2)P_{\mathcal D}$,
$P_{\mathcal D}\Sigma_A=0$ and
$P_{\mathcal G}\Sigma_BP_B=\ii\operatorname{diag}(t'_i/\kappa^2)P_{\mathcal D}$. Writing
$E=I+(E-I)$ we obtain the exact identity
\[
 P_{\mathcal G}\mathcal T=-\ii D_0P_{\mathcal D}+\mathcal R,\qquad
 D_0=\operatorname{diag}\Bigl(\frac{t_i+t'_i}{\kappa^2}\Bigr),
\]
\[
 \mathcal R=P_{\mathcal G}(E-I)(I+\Sigma_A)
 -\ii\operatorname{diag}\bigl(t'_i/\kappa^2\bigr)P_{\mathcal D}(E-I)(I+\Sigma_A).
\]
The diagonal operator $D_0$ has positive entries but an unbounded inverse.
However, $t_i\ge\pi\eps_{i+1}\ge\pi\lambda_{i+1}/64$, similarly for $t'_i$, and
$\lambda\lambda'/(\lambda+\lambda')\le\rho/2$, so
\[
 \frac{\lambda_{i+1}\lambda'_{i+1}}{t_i+t'_i}\le\frac{64\rho}{2\pi}<11\rho ,
\]
and by \eqref{eq:rowfactor} the composition $D_0^{-1}\mathcal R$ is bounded, with
\[
 \norm{D_0^{-1}\mathcal R}\le(88\rho+7\sqrt\rho)(1+4\sqrt\rho)<8\sqrt\rho=:e_0 .
\]
The equation $P_{\mathcal G}\mathcal Ta=0$ reads $\ii D_0u=\mathcal Ra$. Dividing
coordinatewise, $u=-\ii D_0^{-1}\mathcal Ra$, so that
$\norm u\le e_0(\norm u+\norm c)\le e_0(1-d_0)^{-1}\norm u$. Since $e_0<1-d_0$, we
get $u=0$, then $c=0$, $a=0$ and $\mathbf A=(I+\Sigma_A)a=0$.
\end{proof}

\begin{lemma}\label{lem:shrinkmember}
Let $\eps$ be as in \eqref{eq:blockparams}, let $m\ge0$ be an integer with
$3m<b/(b-1)$, let $T\in\M_{L_\gamma}$, and let $V$ be as in Lemma~\ref{lem:zak}
with $\eta=\eta'=\eps$. Suppose that $|V(q)|\le C\norm q_{C^m}$ for all
$q\in C^\infty(\R^2)$. Then, for the weights $\lambda=\lambda'=\eps$, $M(fV)\in\mathbb H$
and $\norm{M(fV)}_{\mathbb H}\le C'\norm f_{C^m}$ for all $f\in C^\infty(\R^2)$.
\end{lemma}

\begin{proof}
We first show that $V$ has no transversal derivatives along the isolated lines
$x=\pm\eps_l$. Let $x_0=\pm\eps_l$ and let $\psi\in C_c^\infty$ equal $1$ near $x_0$,
with support meeting $\Xi_\eps$ only at $x_0$. The distribution $\psi(x)V$ has
compact support in the line $\{x_0\}\times\R$, so
$\psi(x)V=\sum_{r\le N}\delta_{x_0}^{(r)}\otimes S_r$ for some compactly supported
distributions $S_r$ on $\R$ \cite[Section~2.3]{Hor03}. By \eqref{eq:zakphys}, the
value of this distribution at $\varphi(x)e^{2\pi\ii(n+\frac12)y}$ depends on $\varphi$
only through $\varphi(x_0)$, because the clusters of $T$ are combinations of point
masses. Hence $S_r(e^{2\pi\ii(n+\frac12)\cdot})=0$ for all $n$ and $r\ge1$, and since
$\supp S_r\subset(-\frac14,\frac14)$, this forces $S_r=0$ for $r\ge1$. Thus
$\psi(x)V=\delta_{x_0}\otimes S_0$, and $D_i(x)\psi(x)V=0$ if $D_i(x_0)=0$. The same
argument, applied to $gV$ with \eqref{eq:zakfour}, handles the lines $y=\pm\eps_l$.
Consequently $D_i(x)D_j(y)V$ is supported in $\Xi^{>i}\times\Xi^{>j}$, where
$\Xi^{>i}=\{0\}\cup\{\pm\eps_l:l>i\}\subset[-\eps_{i+1},\eps_{i+1}]$.

For $i\ge1$ let $\chi_i\in C_c^\infty$ equal $1$ near $[-\eps_{i+1},\eps_{i+1}]$ and
be supported in $|t|<\frac12(\eps_i+\eps_{i+1})$, with
$\norm{\chi_i^{(r)}}_\infty\le C_r(\eps_i-\eps_{i+1})^{-r}$, and let $\chi_0$ be as in
Stage~1. Then
$(fV)(\phi_{i,e}\otimes\phi_{j,f})=V\bigl(f\cdot(\chi_i\phi_{i,e}\otimes\chi_j\phi_{j,f})\bigr)$.
On the support of $\chi_i$ we have $z(t)\le a_i$, so $|z(t)-a_l|\le a_l\le2\pi^2\eps_l^2$
for $l\le i$, and differentiating one of the factors of $D_i$ costs at most a
factor $C\eps_i^{-2}$. Hence
\[
 \norm{\chi_i\phi_{i,e}}_{C^m}\le C_m(1+i)^m(\eps_i-\eps_{i+1})^{-m}\eps_i^{-2m}\,
 20^i\prod_{l\le i}\eps_l^2 ,
\]
and $|M(fV)_{ie,jf}|\le C\norm f_{C^m}\kappa^{-2}\beta_i\beta_j$ with
$\beta_i=(1+i)^m(\eps_i-\eps_{i+1})^{-m}\eps_i^{-2m}20^i\prod_{l\le i}\eps_l$. Since
$\eps_i-\eps_{i+1}\ge\eps_i/2$ and
$\sum_{l\le i}\log\eps_l=-d(b^{i+1}-b)/(b-1)-i\log16$,
\[
 \log\beta_i\le-d\Bigl(\frac b{b-1}-3m\Bigr)b^i+O(1+i),
\]
so that $(\beta_i)\in\ell^2$ when $3m<b/(b-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rapid}(b)]
Let $1\le p\le P$ and $T\in\M_{L_\gamma}\cap H_{-p}$. By \eqref{eq:zakorder}, $V$
satisfies the hypothesis of Lemma~\ref{lem:shrinkmember} with $m=2p$, and
$3m=6p<6P+1=b/(b-1)$. Hence the moment arrays for the weights
$\lambda=\lambda'=\eps$ lie in $\mathbb H$, continuously in the multiplier, and
Lemma~\ref{lem:gauge} gives $\mathbf B=E\mathbf A$; by Lemma~\ref{lem:flags} the
hypotheses of Proposition~\ref{prop:contraction} hold, with $\delta=\eps$ (note that
$\eps_1\le\rho$). Thus $\mathbf A=0$, so $V=0$ by Lemma~\ref{lem:faithful}, and $T=0$
by \eqref{eq:zakphys}.
\end{proof}

\subsection{Stage 3: existence and admission}\label{subsec:A-stage3}
For $N\ge0$ let $\eps^{(N)}=(\eps_1,\dots,\eps_{N},0,0,\dots)$, and let
$L^{(N)}=L_{\gamma^{\eps^{(N)}}}$ in the notation of Section~\ref{subsec:A-stage1}:
\[
 L^{(N)}=\{n\pm\gamma_j:\ j\le N,\ |n|\ge j\}\cup\{n+\tfrac12:\ n\ge N\text{ or }n\le-N-1\}.
\]
Thus $L^{(N)}$ consists of the points of $L_\gamma$ with phase index at most $N$,
together with the half-integers outside $[-N+\frac12,N-\frac12]$.

\begin{lemma}\label{lem:endpoint}
$\M_{L^{(N)}}$ is spanned by a crystalline measure $T_{N}$ with $\F T_{N}=-\ii T_{N}$
and $\check T_{N}=-T_{N}$, normalized so that its moment array in the weights of
Section~\ref{subsec:A-stage1} has $u_0=\mathbf A_{00,00}=1$.
\end{lemma}

\begin{proof}
For $N=0$ the set $L^{(0)}$ consists of the half-integers, $\M_{L^{(0)}}=\C w_{1/2,1/2}$
by Lemma~\ref{lem:finitephase}, and the assertions below about $w_{1/2,1/2}$ apply
directly; so let $N\ge1$. Let $\mathcal A=\{\pm\gamma_j:j\le N\}\cup\{\frac12\}$, a set of $2N+1$ numbers that
are pairwise incongruent modulo $1$. By Lemma~\ref{lem:finitephase}, every
$T\in\M_{L^{(N)}}$ is a combination $\sum_{a,b\in\mathcal A}c_{a,b}w_{a,b}$, and such
a combination belongs to $\M_{L^{(N)}}$ if and only if neither it nor its Fourier
transform has mass at the $2N^2+2N$ points of $(\mathcal A+\Z)\setminus L^{(N)}$.
These are $4N^2+4N<(2N+1)^2$ linear conditions, so $\M_{L^{(N)}}\ne\{0\}$.

Let $T=\sum c_{a,b}w_{a,b}\in\M_{L^{(N)}}$ with $c_{1/2,1/2}=0$. The masses of $T$ at
the half-integers $n+\frac12$ are $\sum_{b\ne1/2}c_{1/2,b}e^{2\pi\ii nb}$, a
combination of $2N$ distinct characters which vanishes for the $2N$ consecutive
values $-N\le n\le N-1$; hence $c_{1/2,b}=0$ for all $b$. By \eqref{eq:Fwab} the
masses of $\F T$ at the points $n+\frac12$ are
$\sum_{a\ne1/2}c_{a,1/2}e^{-2\pi\ii a(n+1/2)}$, and the same argument gives
$c_{a,1/2}=0$. Then $T$ satisfies the hypotheses of Lemma~\ref{lem:finitecap} with
$r=N$ and $\alpha_j=\alpha'_j=\gamma_j$, so $T=0$. Thus $T\mapsto c_{1/2,1/2}$ is
injective on $\M_{L^{(N)}}$, and $\dim\M_{L^{(N)}}=1$.

Since $L^{(N)}$ is symmetric, $\M_{L^{(N)}}$ is invariant under $\F$ and under the
reflection $T\mapsto\check T$. By \eqref{eq:Fwab}, $\F w_{1/2,1/2}=-\ii w_{1/2,1/2}$,
and $\check w_{1/2,1/2}=w_{-1/2,-1/2}=-w_{1/2,1/2}$, while neither operation maps any
other $w_{a,b}$, $a,b\in\mathcal A$, to a multiple of $w_{1/2,1/2}$; comparing the
coefficients of $w_{1/2,1/2}$ gives $\F T=-\ii T$ and $\check T=-T$ for
$T\in\M_{L^{(N)}}$. Finally, Proposition~\ref{prop:stage1} applies to $\eps^{(N)}$, so
a nonzero element of $\M_{L^{(N)}}$ has $u_0\ne0$, and we may normalize $u_0=1$.
\end{proof}

\begin{lemma}\label{lem:momentdecay}
Let $V_{N}$ be the distribution of Lemma~\ref{lem:zak} for $T_{N}$, and let the
$\phi_{i,e}$ be built from $\eps^{(N)}$. Then, for all $N$, $i,j\ge0$ and $e,f$,
\[
 |V_{N}(\phi_{i,e}\otimes\phi_{j,f})|\le2\,\vartheta^{i+j}C_*^{m}\prod_{l\le m}\eps_l,
 \qquad m=\max(i,j),
\]
where $C_*$ is the constant of Lemma~\ref{lem:stage1shift}.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:stage1shift}, applied to $\eps^{(N)}$,
$|u_{h+1}|=|u_h|\,|\bar u(\eps^{(N),[h]})_1|\le C_*\eps^{(N)}_{h+1}|u_h|$, so that
$|u_h|\le C_*^h\prod_{l\le h}\eps_l$, and every entry of $\mathbf A$ with
$\max(i,j)=m$ is bounded by $2|u_m|$. Undoing the normalization
\eqref{eq:moments}, with $\kappa\le1$, gives the claim.
\end{proof}

To convert these moment bounds into bounds for $V_{N}(f)$ with $f$ smooth, we
interpolate $f$ on the grid that supports $V_{N}$. We use $C^{r,r}$ norms, which
control the partial derivatives $\partial_x^\alpha\partial_y^{\alpha'}$ with
$\alpha,\alpha'\le r$.

\begin{lemma}\label{lem:divdiff}
Let $t_1>t_2>\dots>t_n\ge0$ with $t_{l+1}\le\frac12t_l$, let $L\ge1$, and let
$G\in C^L([0,t_1])$. Then, for all $s$ and $i$ with $s+i\le n$, the divided
differences of $G$ satisfy
\[
 |G[t_s,\dots,t_{s+i}]|\le\frac{4^i\norm G_{C^L}}{\prod_{l=s}^{s+i-L-1}t_l},
\]
an empty product being $1$.
\end{lemma}

\begin{proof}
For $i\le L$ this is the mean value bound $|G[t_s,\dots,t_{s+i}]|\le\norm{G^{(i)}}_\infty/i!$.
For $i>L$ we use
$G[t_s,\dots,t_{s+i}]=(G[t_s,\dots,t_{s+i-1}]-G[t_{s+1},\dots,t_{s+i}])/(t_s-t_{s+i})$
and $t_s-t_{s+i}\ge\frac12t_s$, and argue by induction on $i$. The second term
contributes at most $2\cdot4^{i-1}\norm G_{C^L}/\prod_{l=s}^{s+i-L-1}t_l$, and so
does the first, because its bound
$2\cdot4^{i-1}\norm G_{C^L}/(t_s\prod_{l=s}^{s+i-L-2}t_l)$ is at most this, as
$t_s\ge t_{s+i-L-1}$.
\end{proof}

\begin{lemma}\label{lem:parity}
Let $L\ge1$ and $c=\frac1{100}$. Every $f\in C^{2L+1,2L+1}([-c,c]^2)$ can be written
on $[-c,c]^2$ as $f(x,y)=\sum_{e,e'\in\{0,1\}}s_e(x)s_{e'}(y)G_{ee'}(z(x),z(y))$,
with $s_0=\cos\pi\cdot$, $s_1=\sin\pi\cdot$ and
$\norm{G_{ee'}}_{C^{L,L}([0,z(c)]^2)}\le C_L\norm f_{C^{2L+1,2L+1}}$.
\end{lemma}

\begin{proof}
In one variable, write $f=f_0+f_1$ with $f_0$ even and $f_1$ odd. Then $f_0/s_0$ is
even and of class $C^{2L+1}$, and $f_1/s_1=(f_1(x)/x)(x/\sin\pi x)$ is even and of
class $C^{2L}$, since $f_1(x)/x=\int_0^1f_1'(\sigma x)\,d\sigma$. An even function
$v\in C^{2L}([-c,c])$ is of the form $v(x)=W(x^2)$ with
$\norm W_{C^L([0,c^2])}\le C\norm v_{C^{2L}}$, as one sees by induction from
$W'(x^2)=v'(x)/2x=\frac12\int_0^1v''(\sigma x)\,d\sigma$. Finally $z(x)=2\sin^2\pi x$ is
a function of $x^2$ with nonvanishing derivative at $0$, so it is a smooth
change of variables. In two variables we apply these operations in each variable
separately; they are linear and commute with differentiation in the other
variable.
\end{proof}

\begin{proposition}\label{prop:uniform}
Let $L\ge1$ be an integer with $b^L>4$. Then $\sup_{N}\norm{T_{N}}_{-(2L+2)}<\infty$.
\end{proposition}

\begin{proof}
Let $f\in C^\infty(\R^2)$, and write $f=\sum s_e(x)s_{e'}(y)G_{ee'}(z(x),z(y))$ as in
Lemma~\ref{lem:parity}. The distribution $V_{N}$ is a finite combination of point
masses at the points of $\Xi_{\eps^{(N)}}\times\Xi_{\eps^{(N)}}$: indeed $T_{N}$ is a
combination of combs $w_{a,b}$, and Poisson summation in $y$ shows that $\Zak w_{a,b}$
is a sum of point masses on $(a-\frac12+\Z)\times(b+\frac12+\Z)$. The
$z$-coordinates are $a_1>\dots>a_{N}>a_{N+1}=0$, and $a_{l+1}\le\frac12a_l$ by
\eqref{eq:smalltail}. On these points $G_{ee'}$ coincides with its tensor Newton
interpolant $\sum_{i,j\le N}N^{ee'}_{ij}D_i(x)D_j(y)$, where $N^{ee'}_{ij}$ is the
divided difference of $G_{ee'}$ at the nodes $a_1,\dots,a_{i+1}$ in the first
variable and $a_1,\dots,a_{j+1}$ in the second; and $s_eD_i=\phi_{i,e}$. Applying
Lemma~\ref{lem:divdiff} in each variable, and Lemma~\ref{lem:parity},
\[
 |N^{ee'}_{ij}|\le\frac{C\,16^{\max(i,j)}\norm f_{C^{2L+1,2L+1}}}{\Pi_{(i-L)_+}\,\Pi_{(j-L)_+}},
 \qquad\Pi_q=\prod_{l\le q}a_l .
\]
Since $a_l<1$, $\Pi_q$ decreases with $q$; with $m=\max(i,j)$ and
Lemma~\ref{lem:momentdecay} we obtain
\[
 |V_{N}(f)|\le\sum_{e,e'}\sum_{i,j}|N^{ee'}_{ij}|\,|V_{N}(\phi_{i,e}\otimes\phi_{j,e'})|
 \le C\norm f_{C^{2L+1,2L+1}}\sum_{m\ge0}(2m+1)(16C_*)^m
 \frac{\prod_{l\le m}\eps_l}{\Pi_{(m-L)_+}^2}.
\]
Since $a_l\ge8\eps_l^2$, the logarithm of the $m$-th term is at most
$\sum_{l\le m}\log\eps_l-4\sum_{l\le m-L}\log\eps_l+O(1+m)
=-\frac{d\,b^{m+1}}{b-1}(1-4b^{-L})+O(1+m)$, and the series converges because
$b^L>4$. Thus $|V_{N}(f)|\le C\norm f_{C^{2L+1,2L+1}([-c,c]^2)}$, uniformly in $N$.

Now let $\varphi\in\Sc$ and $r=2L+1$. By Lemma~\ref{lem:zak},
$T_{N}(\varphi)=V_{N}(G_\varphi)$, and for $\alpha,\alpha'\le r$,
\[
 |\partial_x^\alpha\partial_y^{\alpha'}G_\varphi(x,y)|\le\sum_n\bigl(2\pi(|n|+1)\bigr)^{\alpha'}
 \sup_{|x|\le c}|\varphi^{(\alpha)}(x+n+\tfrac12)|
 \le C\sum_{\sigma\le1}\norm{(1+|x|)^{\alpha'+1}\varphi^{(\alpha+\sigma)}}_{L^2},
\]
by the Sobolev inequality on unit intervals and the Cauchy--Schwarz inequality.
Since $(\alpha'+1)+(\alpha+1)\le2(r+1)$, the norm equivalence bounds the right side
by $C\norm\varphi_{r+1}$. Hence $|T_{N}(\varphi)|\le C\norm\varphi_{2L+2}$ for all $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rapid}(a) and~(c)]
Let $L=9P$. Then $b^L=(1+\frac1{6P})^{9P}\ge(\frac76)^9>4$, by the monotonicity of
$(1+1/x)^x$. By Proposition~\ref{prop:uniform}, a subsequence of $(T_{N})$
converges weakly in $H_{-(2L+2)}$ to some $T$; hence $T_{N}\to T$ and
$\F T_{N}\to\F T$ in $\Sc'$ along the subsequence. Let $I$ be a bounded open
interval. For large $N$, $L^{(N)}\cap I=L_\gamma\cap I$, because the half-integers in
$L^{(N)}$ have modulus at least $N+\frac12$ and the points of $L_\gamma$ in $I$ have
bounded phase index. The distributions on $I$ that are combinations of the point
masses at the finitely many points of $L_\gamma\cap I$ form a finite-dimensional,
hence closed, subspace. Therefore $T$ and $\F T$ are locally atomic on $L_\gamma$,
and $T\in\M_{L_\gamma}$. By Lemma~\ref{lem:zak},
$1=u_0=V_{N}(\cos\pi x\cos\pi y)=T_{N}(\Phi_0)$ with
$\Phi_0=\Zak^t\bigl(e^{-\pi\ii y}\chi(x)\chi(y)\cos\pi x\cos\pi y\bigr)\in\Sc$, so
$T(\Phi_0)=1$ and $T\ne0$; moreover $\F T=-\ii T$ and $\check T=-T$, by
Lemma~\ref{lem:endpoint}. By Proposition~\ref{prop:stage1}, applied to $\eps$
itself, $\dim\M_{L_\gamma}\le1$. Hence $\M_{L_\gamma}=\C T\subset H_{-(18P+2)}$,
which proves~(a) and~(c).
\end{proof}

\subsection{Stage 4: the head}\label{subsec:A-stage4}
Recall that $\gamma'=(\beta_1,\dots,\beta_k,\gamma_1,\gamma_2,\dots)$. Let
\[
 p_k(x)=\prod_{j\le k}\bigl(z(x)-z(\beta_j)\bigr)=\sum_{|l|\le k}c_le^{2\pi\ii lx},
\]
a real even trigonometric polynomial with $c_{\pm k}=(-\frac12)^k$, whose zeros are
exactly the points of $\{\pm\beta_j:j\le k\}+\Z$, all of them simple. Put
$A_kT=p_kT$ and $B_kT=\F^{-1}(p_k\F T)=\sum_lc_l\tau_lT$. Since $p_k$ is
$1$-periodic, $A_k$ and $B_k$ commute, and since $p_k$ is even, $\F A_k=B_k\F$
and $\F B_k=A_k\F$. Let $\mathcal R=A_kB_k$, so that $\F\mathcal R=\mathcal R\F$. We
write $\Lambda^{\mathrm{tail}}=\{n\pm\gamma_j:\ |n|\ge k+j\}$, the part of $L_{\gamma'}$
with phases $\gamma_j$.

\begin{lemma}\label{lem:forward}
$\mathcal R$ maps $\M_{L_{\gamma'}}$ injectively into $\M_{L_\gamma}$, and
$\norm{\mathcal RT}_{-p}\le C_p\norm T_{-p}$ for every integer $p\ge0$.
\end{lemma}

\begin{proof}
The bound follows from Section~\ref{subsec:A-hermite}. Let $T\in\M_{L_{\gamma'}}$.
The measure $A_kT$ has no mass on $\{\pm\beta_j\}+\Z$, so it is locally atomic on
$\Lambda^{\mathrm{tail}}$, and $B_k$ translates it by integers $l$ with $|l|\le k$.
Since $|n-l|\ge j$ when $|n|\ge k+j$, $\mathcal RT=B_kA_kT$ is locally atomic on
$L_\gamma$. Since $\F T\in\M_{L_{\gamma'}}$ and $\F\mathcal RT=\mathcal R\F T$, the same
holds for $\F\mathcal RT$. Thus $\mathcal RT\in\M_{L_\gamma}$.

Suppose that $\mathcal RT=0$, and put $H=A_kT$, so that $B_kH=0$. For a phase
$\pm\gamma_j$ let $t(n)$ be the mass of $H$ at $n\pm\gamma_j$. Then
$\sum_lc_lt(n+l)=0$ for all $n$, a recurrence of order $2k$ with nonzero extreme
coefficients, and $t(n)=0$ for $|n|\le k$, because $|n|<k+j$. Hence $t=0$ and
$H=0$, i.e.\ $T$ is supported in $\{\pm\beta_j\}+\Z$. Then
$B_k\F T=\F A_kT=0$, and the same recurrence argument shows that $\F T$ has no
mass at the points $n\pm\gamma_j$, so $\F T$ is also supported in
$\{\pm\beta_j\}+\Z$. By Lemma~\ref{lem:finitephase}, $T\in W_k$, and $T$ satisfies
the hypothesis of Theorem~\ref{thm:rapid}(e), since $L_{\gamma'}$ does not contain
the points $n\pm\beta_j$ with $|n|<j$. Hence $T=0$.
\end{proof}

\begin{lemma}\label{lem:green}
Let $D=\sum_{|l|\le k}c_l\tau_l$, where $\sum_lc_lw^l$ has $2k$ simple zeros on the
unit circle. There are bounded sequences $(g^+_t)_{t\ge k}$ and $(g^-_t)_{t\le-k}$
such that, as formal Laurent series,
\[
 \Bigl(\sum_lc_lw^l\Bigr)\Bigl(\sum_{t\ge k}g^+_tw^t\Bigr)=1=
 \Bigl(\sum_lc_lw^l\Bigr)\Bigl(\sum_{t\le-k}g^-_tw^t\Bigr).
\]
Let $\chi_++\chi_-=1$ be a smooth partition of unity with $\chi_+=0$ on
$(-\infty,-\frac14]$ and $\chi_+=1$ on $[\frac14,\infty)$, and put
\[
 \mathcal QH=\sum_{t\le-k}g^-_t\,\tau_t(\chi_+H)+\sum_{t\ge k}g^+_t\,\tau_t(\chi_-H)
 \qquad(H\in\Sc').
\]
Then $\mathcal Q$ is continuous on $\Sc'$, $D\mathcal Q=I$, $\mathcal Q$ commutes with
multiplication by $1$-periodic smooth functions, and
$\norm{\mathcal QH}_{-(p+1)}\le C_p\norm H_{-p}$ for every integer $p\ge0$.
\end{lemma}

\begin{proof}
Let $q(w)=w^k\sum_lc_lw^l$, a polynomial of degree $2k$ with $q(0)\ne0$ and
simple zeros on the unit circle. By partial fractions, the Taylor coefficients of
$1/q$ at $0$ and its Laurent coefficients at $\infty$ are bounded; after the shift
by $w^k$ they give $g^+$ and $g^-$. The translates $\tau_t(\chi_+H)$, $t\le-k$, are supported in
$[|t|-\frac14,\infty)$, and the $\tau_t(\chi_-H)$, $t\ge k$, in
$(-\infty,\frac14-t]$, so both sums are locally finite, and $D\mathcal QH=\chi_+H+\chi_-H=H$
by the two formal identities. Multiplication by a $1$-periodic function commutes
with integer translations and with multiplication by $\chi_\pm$. The transpose of
$\mathcal Q$ is
$\mathcal Q^t\varphi=\chi_+\sum_{t\le-k}g^-_t\varphi(\cdot-t)+\chi_-\sum_{t\ge k}g^+_t\varphi(\cdot-t)$.
For the first sum, the term $x^a\chi_+^{(\sigma)}(x)\varphi^{(b-\sigma)}(x+|t|)$, with
$a+b\le2p$, is supported where $x\ge-\frac14$; there, with $y=x+|t|$, we have
$1+|x|\le C(1+|y|)$ and $1+|t|\le C(1+|y|)$, so its $L^2$ norm is at most
$C(1+|t|)^{-2}\norm{(1+|y|)^{a+2}\varphi^{(b-\sigma)}}_{L^2}\le C(1+|t|)^{-2}\norm\varphi_{p+1}$
by the norm equivalence. Summing over $t$, and treating the second sum in the
same way, gives $\norm{\mathcal Q^t\varphi}_p\le C\norm\varphi_{p+1}$; this proves the
continuity of $\mathcal Q$ and, by duality, the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rapid}(d)]
By Lemma~\ref{lem:forward} it remains to show that every $H\in V_p(L_\gamma)$ is
$\mathcal RT$ for some $T\in V_{p+2}(L_{\gamma'})$. Let $\mathcal Q_B$ be the operator of
Lemma~\ref{lem:green} for $D=B_k$, and $\mathcal Q_A=\F^{-1}\mathcal Q_B\F$. Since
$\F A_k\F^{-1}=B_k$, we have $B_k\mathcal Q_B=I$ and $A_k\mathcal Q_A=I$; moreover
$\mathcal Q_A$ commutes with $B_k=\F^{-1}p_k\F$, because $\mathcal Q_B$ commutes with
multiplication by $p_k$. Put $T_0=\mathcal Q_A\mathcal Q_BH\in H_{-(p+2)}$. Then
\[
 A_kT_0=\mathcal Q_BH,\qquad B_kT_0=\mathcal Q_AB_k\mathcal Q_BH=\mathcal Q_AH,\qquad
 \mathcal RT_0=A_k\mathcal Q_AH=H .
\]
Since $L_\gamma$ has no points in $[-\frac12,\frac12]$, $\chi_\pm H$ is the restriction
of $H$ to $\{\pm x>0\}$. An atom of $H$ at $n\pm\gamma_j$ with $n\ge j$ is moved by
$\mathcal Q_B$ to the points $n+|t|\pm\gamma_j$, $t\le-k$, and an atom with $n\le-j$ to
the points $n-t\pm\gamma_j$, $t\ge k$; all of these lie in $\Lambda^{\mathrm{tail}}$.
Thus $\mathcal Q_BH$ is locally atomic on $\Lambda^{\mathrm{tail}}$, and so is
$\F\mathcal Q_AH=\mathcal Q_B\F H$, since $\F H\in\M_{L_\gamma}$.

From $p_kT_0=\mathcal Q_BH$ we read off the support of $T_0$. Away from the zeros of
$p_k$, $T_0=p_k^{-1}\mathcal Q_BH$ is locally atomic on $\Lambda^{\mathrm{tail}}$. Near a
zero $x_0\in\{\pm\beta_j\}+\Z$, the right-hand side vanishes, because
$\Lambda^{\mathrm{tail}}$ lies within $\eps_1$ of the half-integers and
$\beta_j\le\frac12-\frac1{4k}$; since $x_0$ is a simple zero of $p_k$, $T_0$ is a
multiple of $\delta_{x_0}$ near $x_0$. Thus $T_0$ is locally atomic on
$\Lambda^{\mathrm{tail}}\cup(\{\pm\beta_j\}+\Z)$, and the same argument, applied to
$p_k\F T_0=\F B_kT_0=\F\mathcal Q_AH$, shows that so is $\F T_0$. The only points of
this set outside $L_{\gamma'}$ are the points $n\pm\beta_j$ with $|n|<j$, which give
$4k^2$ coordinates on the two sides. By Theorem~\ref{thm:rapid}(e) and
$\dim W_k=4k^2$, the map recording the masses of $w\in W_k$ and of $\F w$ at these
points is bijective, so there is a unique $w\in W_k$ with the same masses there as
$T_0$ and $\F T_0$; it depends linearly on these masses, which are bounded by
$C\norm{T_0}_{-(p+2)}$. Since $A_kw=B_kw=0$, the distribution $T=T_0-w$ belongs to
$\M_{L_{\gamma'}}\cap H_{-(p+2)}$, $\mathcal RT=H$, and
$\norm T_{-(p+2)}\le C\norm H_{-p}$.
\end{proof}

%% file: countable_crystalline_measures_v3 2/appB_lift.tex
\section{Proof of Lemma~\ref{lem:lift}}\label{app:lift}

\begin{proof}
Conjugating by $e^{-\pi\ii x/\varpi}$ turns the antiperiodic difference operator
$\tau_\varpi+I$ into a nonzero multiple of the ordinary difference operator
$\tau_\varpi-I$, so it suffices to treat $(\tau_\varpi-I)^{\Delta+1}U=0$ on the
$\varpi$-periodic open set $\R\setminus\Pi$. There, the distribution
$Y=(\tau_\varpi-I)^\Delta U/(\Delta!\,\varpi^\Delta)$ is $\varpi$-periodic.
Choose $\chi_\varpi\in C_c^\infty$ with $\sum_{n\in\Z}\chi_\varpi(x+n\varpi)=1$, and let
$v_\Delta$ be the periodization $\sum_n\tau_{n\varpi}$ of
$\chi_\varpi\,(\tau_\varpi-I)^{\Delta}U/(\Delta!\,\varpi^\Delta)$. It is a $\varpi$-periodic
tempered distribution which agrees with $Y$ on $\R\setminus\Pi$. Since
$(\tau_\varpi-I)^\Delta(x^\Delta v)=\Delta!\,\varpi^\Delta v$ for $\varpi$-periodic $v$,
the distribution $U-x^\Delta v_\Delta$ satisfies
$(\tau_\varpi-I)^{\Delta}(U-x^\Delta v_\Delta)=0$ on $\R\setminus\Pi$. We descend in the
degree, undo the conjugation, and put $W=U-\sum_rx^rv_r$, which vanishes on
$\R\setminus\Pi$.

All operations used are translations by at most $24p$, multiplication by a
compactly supported smooth function, periodization, modulation, and
multiplication by $x^r$. The transpose of periodization is
$\varphi\mapsto\chi_\varpi(x)\sum_n\varphi(x+n\varpi)$, whose local derivatives are
bounded by Schwartz seminorms with weight $2$, uniformly for
$\varpi\in[\frac12,2]$; by the norm equivalence of Section~\ref{sec:prelim},
periodization loses at most three Hermite orders, and multiplication by $x^r$
loses at most $r+1$. The total loss is at most
$6p+\sum_{r=0}^{12p}(r+4)=72p^2+60p+4<m_p$. The constants are independent of $\Pi$
and of the spacing of its points; in particular no division by a flat
annihilating function occurs.
\end{proof}

%% file: countable_crystalline_measures_v3 2/appC_sec5.tex
\section{Proofs of the technical results of Section~\ref{sec:exhaustion}}\label{app:sec5}

\subsection{Separation and selectors}

\begin{proof}[Proof of Lemma~\ref{lem:separation}]
Pairs with $|x-y|\ge1$ satisfy \eqref{eq:crosssep} with $c_s=1$. For $K\ge0$
consider the pairs with $\ell\ne\ell'$, $2^K\le1+|x|<2^{K+1}$ and $|x-y|<1$, and
write $x=t_\ell u$, $y=t_{\ell'}v$ with $u\in C_i$, $v\in C_{i'}$. Then
$|u|,|v|\le2^{K+3}$, so $i,i'\le K+3$, and by Proposition~\ref{prop:block}(iv) the
number of possible quadruples $(\ell,u,\ell',v)$ is at most $C K^216^K$. For each
of them we bound the probability that $|t_\ell u-t_{\ell'}v|<\delta$. If $i\ne i'$,
condition on all scales except $s_i$; the map $s_i\mapsto t_\ell u$ has derivative
of modulus at least $|u|/4\ge\frac18$ on $[1,2]$, so the probability is at most
$16\delta$. If $i=i'$, then $\ell'=\ell^*$ and $t_\ell u-t_{\ell'}v=\pm(s_iu'-v'/s_i)$
with $\{u',v'\}=\{u,v\}$; if $u'$ and $v'$ have opposite signs this has modulus at
least $|u'|\ge\frac12$, and otherwise its derivative in $s_i$ has modulus at
least $|u'|\ge\frac12$, so the probability is at most $4\delta$ for
$\delta<\frac14$. With $\delta_K=2^{-6K}$ the probability that some pair in the
$K$-th window violates $|x-y|\ge\delta_K$ is at most $CK^216^K2^{-6K}$, which is
summable. By the Borel--Cantelli lemma, almost surely only finitely many windows
contain a violation; in the remaining finitely many windows there are finitely
many pairs, and each exact coincidence $t_\ell u=t_{\ell'}v$ has probability
zero by the same derivative bounds. Since $2^{-6K}\ge(1+|x|)^{-6}$ in the $K$-th
window, \eqref{eq:crosssep} follows.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:selectors}]
Let $X=\bigcup_{\ell\in E}\Gamma_\ell$ and $Y=\Lambda\setminus X$. Let
$(\psi_K)_{K\ge0}$ be a smooth partition of unity with $\psi_K$ supported in
$\{2^{K-1}\le1+|x|\le2^{K+1}\}$ ($K\ge1$) and $|\psi_K^{(j)}|\le C_j2^{-jK}$. By
\eqref{eq:crosssep}, points of $X$ and of $Y$ in $\{1+|x|\le2^{K+2}\}$ are at
distance at least $c_s2^{-6(K+3)}=8r_K$, where $r_K=c_s2^{-6(K+3)}/8$. Let $\phi$ be
a nonnegative mollifier supported in $[-1,1]$ with $\int\phi=1$,
$\phi_r=r^{-1}\phi(\cdot/r)$, and let $f_K$ be the convolution of $\phi_{r_K}$ with
the indicator function of the $2r_K$-neighbourhood of $X$. Then, in
$\{1+|x|\le2^{K+1}\}$, $f_K=1$ near $X$ and $f_K=0$ near $Y$, and
$|f_K^{(j)}|\le\norm{\phi_{r_K}^{(j)}}_{L^1}\le C_jr_K^{-j}$; this bound does not
depend on the number of points. Put $\chi_E=\sum_K\psi_Kf_K$. Near a point of $X$
every term with $\psi_K\ne0$ has $f_K=1$, so $\chi_E=1$; similarly $\chi_E=0$ near
$Y$. The Leibniz rule gives the derivative bounds. For \eqref{eq:selector}, by
duality it suffices to show $\norm{\chi_E\varphi}_p\le C_{p,s}\norm\varphi_{6p}$.
For $a+b\le2p$,
$\norm{x^a\partial^b(\chi_E\varphi)}_{L^2}\le C\sum_{j\le b}
\norm{(1+|x|)^{a+6j}\partial^{b-j}\varphi}_{L^2}$, and
$a+6j+(b-j)\le a+b+5b\le12p$; by the norm equivalence of
Section~\ref{sec:prelim} this is at most $C\norm\varphi_{6p}$.
\end{proof}

\subsection{Sublevel sets and nonresonance}

\begin{lemma}\label{lem:sublevel}
Let $q\ge1$ and let $f$ be a complex polynomial in $(\sigma_1,\dots,\sigma_q)$ of
degree at most $2$ in each variable, one of whose coefficients has modulus at
least $\delta>0$. Then, for $u>0$,
\[
 \bigl|\{\sigma\in[1,2]^q:\ |f(\sigma)|\le u\}\bigr|\le C_q\min\{1,(u/\delta)^{1/(2q)}\},
\]
with $C_q$ depending only on $q$.
\end{lemma}

\begin{proof}
Replacing $f$ by its real or imaginary part and $\delta$ by $\delta/\sqrt2$, we
may assume $f$ real. Let $q=1$, and let $S$ be the sublevel set, of measure
$\lambda>0$. Using the distribution function of $S$ one finds
$\sigma_0<\sigma_1<\sigma_2$ in $S$ with $\sigma_{j+1}-\sigma_j\ge\lambda/4$.
By Lagrange interpolation at these points, every coefficient of $f$ is at most
$192u/\lambda^2$ in modulus, so $\lambda\le(192u/\delta)^{1/2}$. For $q\ge2$
write $f=\sum_{e=0}^2f_e(\sigma')\sigma_q^e$ with $\sigma'=(\sigma_1,\dots,\sigma_{q-1})$;
some $f_{e_0}$ has a coefficient of modulus at least $\delta$. For
$0<\tau\le\delta$, the set where $|f_{e_0}(\sigma')|\le\tau$ has measure at most
$C_{q-1}(\tau/\delta)^{1/(2q-2)}$ by induction, and for the other $\sigma'$ the
section of the sublevel set has measure at most $(192u/\tau)^{1/2}$. If
$u<\delta$, the choice $\tau=\delta(u/\delta)^{(q-1)/q}$ and Fubini's theorem give
the bound with $C_q=C_{q-1}+\sqrt{192}$; if $u\ge\delta$ there is nothing to prove.
(Much sharper multidimensional sublevel estimates are known, see \cite{CCW99};
this crude bound suffices here.)
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:nonres}]
Write $z=t_\ell(n+\theta)$ with $\ell=(i,\sigma)$, and $y=t_{\ell'}u$ with $u\in C_{i'}$.
Multiplying $y+\omega_k-z$ by $\prod_{j\le M}s_j$, and by $s_{i'}$ if $i'>M$, gives
a polynomial $f$ in at most $M+1$ of the scales, of degree at most $2$ in each.
We claim that, if $(y,k)$ is not expected, some coefficient of $f$ has modulus at
least $\min\{d_M,1\}$. The term $-t_\ell(n+\theta)$ and the term $k_{i,\sigma}t_\ell$
of $\omega_k$ produce the same monomial, and no other term does: the terms of
$\omega_k$ attached to other coordinates, and the term $y$ if $\ell'\ne\ell$, have
a different degree in $s_i$ or in $s_{i'}$. Hence if $\ell'\ne\ell$ this
coefficient is $k_{i,\sigma}-n-\theta$, of modulus at least the distance from
$\theta$ to $\Z$, which is at least $d_M$. If $\ell'=\ell$ and some coordinate of
$k$ other than $k_{i,\sigma}$ is nonzero, that integer is the coefficient of its
own monomial. Otherwise $y+\omega_k-z=t_\ell(n'+k_{i,\sigma}-n+\theta'-\theta)$ with
$u=n'+\theta'$; this is a nonzero integer multiple of $t_\ell$ if $\theta'=\theta$
(the pair being unexpected), and has coefficient of modulus at least $d_M$ if
$\theta'\ne\theta$. This proves the claim. Since $\prod s_j\le2^{M+1}$,
Lemma~\ref{lem:sublevel} gives, for each unexpected tuple,
$\mathbb P(|y+\omega_k-z|<\varepsilon)\le C_{M+1}
(2^{M+1}\varepsilon/\min\{d_M,1\})^{1/(2M+2)}$.

Fix a dyadic $L$. Only base atoms $u$ with $|t_{\ell'}u|\le|z|+|\omega_k|+1$ can
give $|y+\omega_k-z|<1$; there are $O_M((1+L)^2\log(2+L))$ of them, uniformly over
all continuations with $R_i\ge2^i$, and there are $O_M((1+L)^{2M})$ vectors $k$
and $O_M(1)$ targets. With $\varepsilon=c_M(1+L)^{-\beta_M}$ we have
$\varepsilon^{1/(2M+2)}=c_M^{1/(2M+2)}(1+L)^{-(2M+6)}$, so the probability of a
violation at level $L$ is $O_M(c_M^{1/(2M+2)}(1+L)^{-4}\log(2+L))$. Summing over
dyadic $L$ and choosing $c_M$ small enough gives the claim.
\end{proof}

For $L\ge1$ put $\varrho_M(L)=\min\{1,c_M(3+2L)^{-\beta_M}\}/10$. On $\mathsf A_M$,
every unexpected distance with $\norm k_\infty\le L$ is at least $10\varrho_M(L)$,
since a dyadic $L'$ with $L\le L'<2L+1$ may be used in \eqref{eq:nonres}. The
event $\mathsf A_M$ depends on the whole set $\Lambda$, but its probability bound
and $c_M$ do not depend on the radii chosen later.

\subsection{Translation and phase errors}

\begin{lemma}\label{lem:translation}
Let $m,\Delta,N\ge1$ and $M'\ge1$. For $\nu\le N$ let $\varpi_\nu\in[\frac12,2]$ and
let $v_{\nu,0},\dots,v_{\nu,\Delta}\in H_{-m}$ satisfy
$\tau_{\varpi_\nu}v_{\nu,r}=-v_{\nu,r}$; put
$\mathcal A=\max_{\nu,r}\norm{v_{\nu,r}}_{-m}$ and
$V=\sum_\nu\sum_{r\le\Delta}x^rv_{\nu,r}$. Let $\varphi\in C_c^\infty$ with
$\supp\varphi\subset[-M',M']$. For $h\ge1$ let $h_\nu\in[0,2\varpi_\nu)$ with
$h-h_\nu\in2\varpi_\nu\Z$. Then
\[
 \Bigl|h^{-\Delta}V\bigl(\varphi(\cdot-h)\bigr)-\sum_\nu v_{\nu,\Delta}\bigl(\varphi(\cdot-h_\nu)\bigr)\Bigr|
 \le Ch^{-1}\mathcal A\norm\varphi_{C^{2m}},
\]
and, for $v\in H_{-m}$ and $|a|,|a'|\le4$,
$|v(\varphi(\cdot-a))-v(\varphi(\cdot-a'))|\le C|a-a'|\,\norm v_{-m}\norm\varphi_{C^{2m+1}}$,
where $C$ depends only on $m,\Delta,N,M'$.
\end{lemma}

\begin{proof}
We have $v(x^r\varphi(x-h))=(\tau_hv)((x+h)^r\varphi)=\sum_{i\le r}\binom ri
h^{r-i}(\tau_hv)(x^i\varphi)$, and $\tau_hv_{\nu,r}=\tau_{h_\nu}v_{\nu,r}$ because
$v_{\nu,r}$ is $2\varpi_\nu$-periodic. Multiplying by $h^{-\Delta}$, the terms with
$r=\Delta$, $i=0$ give $\sum_\nu v_{\nu,\Delta}(\varphi(\cdot-h_\nu))$, and all other
terms carry a factor $h^{r-i-\Delta}\le h^{-1}$. Each of them is bounded by
$\binom ri\norm{v_{\nu,r}}_{-m}\norm{(x-h_\nu)^i\varphi(x-h_\nu)}_m\le
C\mathcal A\norm\varphi_{C^{2m}}$, since the norm $\norm\cdot_m$ of a function
supported in a fixed compact set is bounded by its $C^{2m}$ norm. The second
estimate follows from $\norm{\varphi(\cdot-a)-\varphi(\cdot-a')}_m\le
|a-a'|\sup_{|t|\le4}\norm{\varphi'(\cdot-t)}_m$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:parameters}}
\begin{table}[!ht]
\centering\small
\begin{tabular}{lll}
\hline
Parameter & depends on & used in\\
\hline
$R_{M+1}$ & all parameters of stage $M$ & (P4)\\
$c_s,\ C_{j,s},\ C_{p,s}$ & $s$ (fixed at the end) & Lemmas \ref{lem:separation}, \ref{lem:selectors}\\
$d_M,\ c_M,\ \beta_M$ & $R_1,\dots,R_M$ & Lemma \ref{lem:nonres}\\
$L_M,\ d_M^A$ & $c_M,\ \beta_M,\ g_1,\dots,g_M$ & (P1), Step 1\\
$\gamma_M,\ d_M^J$ & $R_1,\dots,R_M$ & (P2), Step 3\\
$\kappa_{M,j},\ J_M$ & $k_1,\dots,k_M$ & (P3), Step 2\\
$m_p,\ N_p$ & $p$ & Lemmas \ref{lem:lift}, \ref{lem:translation}\\
$\underline h_M,\ \eta_M$ & partition, $k_M$ & (P3), Step 2\\
$\overline h_M$ & $\underline h_M,\ \eta_M,\ R_1,\dots,R_M$ & (P3)\\
\hline
\end{tabular}
\caption{The parameters of the construction.}\label{tab:parameters}
\end{table}

The choices are made recursively in $M$; the choices at stage $M$ depend only on
$R_1,\dots,R_M$, never on an element of $\M_\Lambda$ or on radii chosen later.

\emph{Separation of the periodic sets.} For every pair of labels the sets
$\widetilde K_\ell$ and $\widetilde K_{\ell'}$ are disjoint for almost every $s$: a
coincidence $x/t_\ell=x'/t_{\ell'}$ with $x\in K_i+\Z$, $x'\in K_{i'}+\Z$ (both
nonzero) is a nontrivial equation in one scale, and there are countably many of
them. Let $\mathcal D_M(s)$ be the minimal distance between the sets
$\widetilde K_\ell\cap[-M-3,M+3]$, $\ell$ of index $\le M$; it is a Borel function of
$(s_1,\dots,s_M)$ and is almost surely positive. Choose $\gamma_M\in(0,1/M]$ with
$\mathbb P(\mathcal D_M<\gamma_M)\le2^{-M-4}$, let $\mathsf B_M=\{\mathcal D_M\ge\gamma_M\}$,
and put $d_M^J=\gamma_M/10$.

\emph{Partition and translation budgets.} Choose a smooth partition of unity
$(\kappa_{M,j})_{j\le J_M}$ of $[-M,M]$ by functions whose supports have diameter
less than $\min\{1/M,\min_{i\le M}1/(100k_i)\}$. Then choose $\underline h_M\ge M+1$
and $\eta_M\in(0,1/(1000k_M)]$ so that, by Lemma~\ref{lem:translation} with
$m=m_p$, $N=2M$ and $M'=M$, the left-hand side of \eqref{eq:translation} is at
most $2^{-M}\mathcal A/(1+J_M)$ whenever $h\ge\underline h_M$ and
$h-a_\ell\in2\varpi_\ell\Z+[-\eta_M,\eta_M]$, for every $p\le M$; this is possible
because $\norm{\kappa_{M,j}\psi}_{C^{2m_p+1}}\le C_M\norm\psi_{C^{N_p}}$.

\emph{Kronecker nets.} For almost every $s$ the $2M$ numbers $t_\ell/2$, $\ell$ of
index $\le M$, are linearly independent over $\mathbb Q$, since an integer
relation becomes a nontrivial polynomial equation after clearing denominators.
Then, by Kronecker's theorem, the image of the half-line $[\underline h_M,\infty)$
under $h\mapsto(h\bmod2\varpi_\ell)_\ell$ is dense in the torus
$\prod_\ell\R/2\varpi_\ell\Z$. Let $\mathcal H_M(s,\overline h)$ be the covering radius
of the image of $[\underline h_M,\overline h]$; it is a Borel function, nonincreasing
in $\overline h$, and tends to $0$ almost surely. Choose $\overline h_M$ with
$\mathbb P(\mathcal H_M(\cdot,\overline h_M)>\eta_M/4)\le2^{-M-4}$, and let $\mathsf C_M$
be the complementary event.

\emph{Nonresonance and the Fourier tail.} Let $c_M$, $\beta_M$ and $\mathsf A_M$ be
as in Lemma~\ref{lem:nonres}. Choose $L_M\ge M$ so large that \eqref{eq:fouriertail}
holds for every $p\le M$ and every bump $f$ of radius $\varrho_M(L_M)$ centred at a
target, and put $d_M^A=\varrho_M(L_M)$. This is possible because the $H_p$ norm of
such a bump grows at most like a fixed power of $L_M$, while the coefficients
$A_M(k)$ decay faster than any power.

\emph{The next radius.} Choose an integer
$R_{M+1}\ge\max\{2^{M+1},2R_M,6(\overline h_M+M+2)\}$ so large that
\eqref{eq:budgetA}--\eqref{eq:budgetJ} hold for every $p\le M$. The families of
test functions in \eqref{eq:budgetA} and \eqref{eq:budgetJ} are bounded in $\Sc$
uniformly for $(s_1,\dots,s_M)\in[1,2]^M$; in \eqref{eq:budgetB}, integration by
parts with the fixed number $N_p$ of derivatives gives uniform polynomial decay of
the Fourier transforms, with enough margin for the $H_{6p}$ norm. Since all
parameters of stage $M$ are already fixed, each left-hand side tends to zero
uniformly as $R\to\infty$. Constants depending on $M$ are paid for by a larger
radius, never by more regularity of a fixed test function. We start with $R_1=2$.

\emph{The good set.} Let $\Omega_0$ be the event of full measure on which
\eqref{eq:crosssep} holds and all the sets $\widetilde K_\ell$ are pairwise
disjoint, and put
$\Omega=\Omega_0\cap\bigcap_{M\ge1}(\mathsf A_M\cap\mathsf B_M\cap\mathsf C_M)$. Then
$\mathbb P(\Omega)\ge1-3\sum_M2^{-M-4}=13/16$. The bound for $\mathsf A_M$ applies
to the finally chosen sequence of radii because it holds for every continuation.
On $\mathsf A_M$ the first part of (P1) holds with $d_M^A=\varrho_M(L_M)$; (P2)
holds on $\mathsf B_M$; and (P3) holds on $\mathsf C_M$, since a covering radius at
most $\eta_M/4$ provides the required $h$. The constants $c_s$, $C_{j,s}$ and
$C_{p,s}$ of Lemmas~\ref{lem:separation} and~\ref{lem:selectors} depend on $s$;
they enter only as fixed multiplicative factors in estimates that tend to zero as
$M\to\infty$, and the deterministic choices above do not depend on them.
\qed

%% file: countable_crystalline_measures_v3 2/appE_lean.tex
\section{The formal developments}\label{app:lean}

The existence statements of Theorems~\ref{thm:D} and~\ref{thm:A} have formal
counterparts in Lean~4 on top of Mathlib, with all dependencies pinned to fixed commits: the existence statement of
Theorem~\ref{thm:D}(i), for Fourier quasicrystals, in the development \cite{Mar26},
recorded in Palomar as \cite{PalStr}; and the existence statement of
Theorem~\ref{thm:A}(i), for all crystalline measures and without the symmetry of
$\Lambda$, in the development \cite{MS26}, recorded in Palomar as \cite{Pal26}. A Palomar record certifies that the formal proof of the statement of
record has been machine-checked; as the registry itself states, it does not certify
novelty, nor that the formal statement matches an informal one. We therefore record
the relevant data and describe each statement of record explicitly. According to
the two records, the proofs were rechecked during registration by the kernel
checkers \texttt{nanoda} and \texttt{con-ron}, and copies of the source and
dependency repositories at the verified commits are retained in Palomar's archive.

\subsection*{The Fourier quasicrystals of Theorem~\ref{thm:D}}
The development \cite{Mar26} was registered in Palomar on 8 October 2026
\cite{PalStr}.
\begin{itemize}[leftmargin=2em]
\item Toolchain: \texttt{leanprover/lean4:v4.35.0-rc3}, with Mathlib and the
other dependencies pinned in \texttt{lake-manifest.json}.
\item Statement of record: the theorem \texttt{strongCardinalClaim} in the file
\texttt{Challenge.lean}, proved in \texttt{Solution.lean} from the theorem
\path{exists_stronglyTemperedMeyerSpace_rank_aleph0} of the module
\texttt{OriginalClassicalStrongCountable}.
\item Build and check: \texttt{lake exe cache get Challenge.lean Solution.lean},
then \texttt{lake build Challenge Solution} and \texttt{python3 scripts/check.py}.
A configuration file restricts the axioms
of the main theorem to \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.
\end{itemize}
In the notation of this paper the statement of record asserts: there is
$\Lambda\subset\R$ meeting every bounded interval in a finite set such that
$\dim_\C\M^{\mathrm{str}}_\Lambda=\aleph_0$. Here $\M^{\mathrm{str}}_\Lambda$ is defined
as the linear span of the tempered distributions $T$ such that $T$ and $\F T$ are
given on compactly supported Schwartz functions by local atomic formulas on
$\Lambda$ whose coefficients $a_x$ satisfy $\sum_{x\in\Lambda}|a_x|(1+|x|)^{-N}<\infty$
for some $N$ (possibly different for $T$ and $\F T$), and the statement includes that
this span consists exactly of such $T$. Since $X_N(\Lambda)\subseteq X_{N+1}(\Lambda)$,
this is the space $\bigcup_NX_N(\Lambda)$ of Section~\ref{subsec:strong}. The
Fourier transform is that of Mathlib, with kernel $e^{-2\pi\ii x\xi}$.

The statement of record concerns the rank only: it does not identify a basis, and
the finite dimension of every layer $X_N(\Lambda)$, although proved in the
development, is not part of it. The formal witness is a union of a coarse cone and of
blocks of the kind used in Section~\ref{sec:fqcount}, with the same slope $\beta$
(Section~\ref{subsec:beta}), the same scale $c=2^{1/4}$ and the same Lee--Yang
factors $p_a$. It differs from the set of Theorem~\ref{thm:fqcount} in the choice of
the remaining data: the sheet number of a block at the prime $m$ is the least $s$ with
$2m^4\le s^3$, the parameters are taken in disjoint dyadic intervals, and the formal
proof follows the corresponding, less simplified, route. The radii are obtained from
a compactness statement, as in Lemma~\ref{lem:compact}, and are then selected by
classical choice (Remark~\ref{rem:fqcount}). Thus the set $\Lambda$ of
Theorem~\ref{thm:fqcount}, parts~(ii) and~(iii) of Theorem~\ref{thm:D} and
Proposition~\ref{prop:finiteunion} as stated here are not part of this formal
statement. The following table indicates, by module name (in the directory
\texttt{MeyerGeneralProblem/Cardinal/Strong}), where the formal proof establishes
analogues of some of the main steps; since the two routes differ in their
parameters, the correspondence is only approximate.

\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.3\textwidth}>{\raggedright\arraybackslash}p{0.64\textwidth}}
\hline
Paper & Modules\\
\hline
Lemma~\ref{lem:beta} & \texttt{ParityContinuants}, \texttt{ParityLimit},
 \texttt{ParityBarrier}, \texttt{QuarterPhase}\\
Lemma~\ref{lem:strongorder} & \texttt{ReturnMassGrowth}\\
Proposition~\ref{prop:noreturn} & \texttt{OriginalStrongNoReturn},
 \texttt{OriginalNoReturnGeometry}\\
Lemma~\ref{lem:splitting} & \texttt{ScheduledOriginalChartLocalSplitting},
 \texttt{ScheduledOriginalGlobalSplitting}\\
Lemma~\ref{lem:compact}, Theorem~\ref{thm:fqcount} & \texttt{OriginalClassicalAdaptiveRadii},
 \texttt{OriginalClassicalLayerExhaustion},
 \texttt{ScheduledOriginalIndependentSources},
 \texttt{OriginalClassicalStrongCountable}\\
\hline
\end{tabular}
\end{center}

\subsection*{The crystalline measures of Theorem~\ref{thm:A}}
The development \cite{MS26} consists of roughly four hundred files. It was submitted
to Palomar on 30 September 2026 \cite{Pal26}.
\begin{itemize}[leftmargin=2em]
\item Toolchain: \texttt{leanprover/lean4:v4.35.0-rc3}.
\item Statement of record: the theorem \texttt{exhaustiveCardinalClaim} in the
file \texttt{Challenge.lean}, proved in \texttt{Solution.lean}.
\item Build and check: as above, with the same restriction on the axioms of the
main theorem.
\end{itemize}
In the notation of this paper the statement of record asserts: there is
$\Lambda\subset\R$ meeting every bounded interval in a finite set such that
$\dim_\C\M_\Lambda=\aleph_0$, such that membership in $\M_\Lambda$, defined as the
annihilator of the Schwartz functions vanishing on $\Lambda$ together with the
analogous condition for the Fourier transform, is equivalent to the two local
atomic formulas, and such that for some sequence $(g_n)$ every element of
$\M_\Lambda$ is a unique finite linear combination of the $g_n$. Tempered
distributions and the Fourier transform are those of Mathlib.

Of the results on the spaces $\M_\Lambda$ in Sections~\ref{sec:blocks}--\ref{sec:fq},
the symmetry of $\Lambda$, parts (ii)--(iii) of Theorem~\ref{thm:A},
Theorem~\ref{thm:B}, Section~\ref{sec:pairs} and
Section~\ref{sec:fq} are not part of this formal statement. The following table
indicates, by module name (in the directory
\texttt{MeyerGeneralProblem/Cardinal/Adaptive}), where the main steps of the
proof for the profile $P_i=i$ are formalised. It is meant as a guide for the
reader; the statement of record is the one described above.

\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.3\textwidth}>{\raggedright\arraybackslash}p{0.64\textwidth}}
\hline
Paper & Modules\\
\hline
Theorem~\ref{thm:rapid}(a)--(c) & \texttt{ActualSmallTailUniqueness}, \texttt{SeamCompleteKernel},
 \texttt{EndpointUniformAdmission}, \texttt{RapidNativeAdmission},
 \texttt{RapidNativeExclusion}, \texttt{RapidCompleteLine}\\
Theorem~\ref{thm:rapid}(d) & \texttt{CriticalHeadInverse}, \texttt{CriticalForwardMap},
 \texttt{CriticalGreenInverse}, \texttt{BlockTailEquivalence}\\
Lemma~\ref{lem:holes}, Theorem~\ref{thm:rapid}(e) & \texttt{FiniteHoleExchange},
 \texttt{ActualHoleExchange}, \texttt{ConcreteHoleCarriers}, \texttt{FiniteHeadExhaustion}\\
Proposition~\ref{prop:block} & \texttt{HighOrderGapLines}\\
Lemmas~\ref{lem:separation}, \ref{lem:selectors} & \texttt{SectorSeparation},
 \texttt{QuantitativeSectorSeparation}, \texttt{SmoothSelectors}, \texttt{ActualSourceSplitting}\\
Lemmas~\ref{lem:sublevel}, \ref{lem:nonres} & \texttt{PolynomialSublevel},
 \texttt{QuadraticSublevel}, \texttt{CatalogueNonresonance}, \texttt{CatalogueEvents}\\
Lemmas~\ref{lem:lift}, \ref{lem:translation} & \texttt{AntiperiodicLift},
 \texttt{PeriodicLift}, \texttt{SinglePhaseLift}, \texttt{LeadingTranslationErrors},
 \texttt{PhaseTranslationErrors}\\
Proposition~\ref{prop:parameters} & \texttt{StagePhaseParameters}, \texttt{TorusPhaseNets},
 \texttt{FiniteSmoothPartition}, \texttt{ActualRecursion}, \texttt{ActualGoodScales},
 \texttt{ProbabilityBudget}\\
Sections~\ref{subsec:phaseconv}--\ref{subsec:recovery} & \texttt{ActualConvolutionVanishing},
 \texttt{PolynomialSupportDescent}, \texttt{ActualPolynomialSupport},
 \texttt{ActualAtomRecovery}, \texttt{IsolatedMassRecovery}\\
Theorem~\ref{thm:exhaust}, Corollary~\ref{cor:exhaust} & \texttt{ConstructedFiniteExhaustion},
 \texttt{ConstructedGenerators}, \texttt{SectorIndependentFamily},
 \texttt{ConstructedAlgebraicBasis}, \texttt{ConstructedNativeUpperBound}\\
\hline
\end{tabular}
\end{center}

%% file: countable_crystalline_measures_v3 2/main.bbl
\begin{thebibliography}{BBRSS25}
\raggedright
\small

\bibitem[Adv23]{Adv23}
A.~Adve, \emph{Density criteria for Fourier uniqueness phenomena in $\R^d$},
preprint, \href{https://arxiv.org/abs/2306.07475}{arXiv:2306.07475} (2023).

\bibitem[AKM25]{AKM25}
C.~Alfes, P.~Kiefer and J.~Maz\'a\v{c}, \emph{Measures, modular forms, and summation
formulas of Poisson type}, Comm. Math. Phys. \textbf{406} (2025), no.~6,
Paper No.~137. \href{https://doi.org/10.1007/s00220-025-05313-6}{doi:10.1007/s00220-025-05313-6}.

\bibitem[ACV24]{ACV24}
L.~Alon, A.~Cohen and C.~Vinzant, \emph{Every real-rooted exponential polynomial
is the restriction of a Lee--Yang polynomial}, J. Funct. Anal. \textbf{286}
(2024), no.~2, Paper No.~110226.
\href{https://doi.org/10.1016/j.jfa.2023.110226}{doi:10.1016/j.jfa.2023.110226}.

\bibitem[AKKV25]{AKKV25}
L.~Alon, M.~Kummer, P.~Kurasov and C.~Vinzant, \emph{Higher dimensional Fourier
quasicrystals from Lee--Yang varieties}, Invent. Math. \textbf{239} (2025),
no.~1, 321--376.
\href{https://doi.org/10.1007/s00222-024-01307-8}{doi:10.1007/s00222-024-01307-8}.

\bibitem[AV24]{AV24}
L.~Alon and C.~Vinzant, \emph{Gap distributions of Fourier quasicrystals with
integer weights via Lee--Yang polynomials}, Rev. Mat. Iberoam. \textbf{40}
(2024), no.~6, 2203--2250. \href{https://doi.org/10.4171/RMI/1485}{doi:10.4171/RMI/1485}.

\bibitem[BG13]{BG13}
M.~Baake and U.~Grimm, \emph{Aperiodic Order. Vol.~1: A Mathematical
Invitation}, Encyclopedia Math. Appl. 149, Cambridge Univ. Press, Cambridge,
2013. \href{https://doi.org/10.1017/CBO9781139025256}{doi:10.1017/CBO9781139025256}.

\bibitem[BSS23]{BSS23}
M.~Baake, T.~Spindeler and N.~Strungaru, \emph{On eigenmeasures under Fourier
transform}, J. Fourier Anal. Appl. \textbf{29} (2023), Paper No.~65.
\href{https://doi.org/10.1007/s00041-023-10045-z}{doi:10.1007/s00041-023-10045-z}.

\bibitem[BS23]{BS23}
M.~Baake and N.~Strungaru, \emph{A note on tempered measures}, Colloq. Math.
\textbf{172} (2023), 15--30.
\href{https://doi.org/10.4064/cm8796-7-2022}{doi:10.4064/cm8796-7-2022}.

\bibitem[BBRSS25]{BBRSS25}
D.~Berghaus, A.~Bondarenko, D.~Radchenko, K.~Seip and Q.~Sun, \emph{The basis
functions of Fourier interpolation}, preprint,
\href{https://arxiv.org/abs/2512.18677}{arXiv:2512.18677} (2025).

\bibitem[BRS23]{BRS23}
A.~Bondarenko, D.~Radchenko and K.~Seip, \emph{Fourier interpolation with zeros
of zeta and $L$-functions}, Constr. Approx. \textbf{57} (2023), 405--461.
\href{https://doi.org/10.1007/s00365-022-09599-w}{doi:10.1007/s00365-022-09599-w}.

\bibitem[BS26]{BS26}
A.~Bondarenko and K.~Seip, \emph{Fourier-invariant functions with dense zero
sets}, preprint, \href{https://arxiv.org/abs/2608.13468}{arXiv:2608.13468} (2026).

\bibitem[BF26]{BF26}
P.~Boyvalenkov and S.~Favorov, \emph{Growth of masses of crystalline measures},
Studia Math. \textbf{290} (2026), 109--119.
\href{https://doi.org/10.4064/sm250325-8-1}{doi:10.4064/sm250325-8-1}.

\bibitem[CCW99]{CCW99}
A.~Carbery, M.~Christ and J.~Wright, \emph{Multidimensional van der Corput and
sublevel set estimates}, J. Amer. Math. Soc. \textbf{12} (1999), 981--1015.
\href{https://doi.org/10.1090/S0894-0347-99-00309-4}{doi:10.1090/S0894-0347-99-00309-4}.

\bibitem[Coh24]{Coh24}
H.~Cohn, \emph{From sphere packing to Fourier interpolation}, Bull. Amer. Math.
Soc. (N.S.) \textbf{61} (2024), no.~1, 3--22.
\href{https://doi.org/10.1090/bull/1813}{doi:10.1090/bull/1813}.

\bibitem[Cór89]{Cor89}
A.~Córdoba, \emph{Dirac combs}, Lett. Math. Phys. \textbf{17} (1989), 191--196.
\href{https://doi.org/10.1007/BF00401584}{doi:10.1007/BF00401584}.

\bibitem[Dys09]{Dys09}
F.~Dyson, \emph{Birds and frogs}, Notices Amer. Math. Soc. \textbf{56} (2009),
no.~2, 212--223.

\bibitem[Eid36]{Eid36}
M.~Eidelheit, \emph{Zur Theorie der Systeme linearer Gleichungen}, Studia Math.
\textbf{6} (1936), 139--148.
\href{https://doi.org/10.4064/sm-6-1-139-148}{doi:10.4064/sm-6-1-139-148}.

\bibitem[Fav16]{Fav16}
S.~Yu.~Favorov, \emph{Fourier quasicrystals and Lagarias' conjecture}, Proc.
Amer. Math. Soc. \textbf{144} (2016), 3527--3536.
\href{https://doi.org/10.1090/proc/12979}{doi:10.1090/proc/12979}.

\bibitem[Fav21]{Fav21}
S.~Yu.~Favorov, \emph{Uniqueness theorems for Fourier quasicrystals and
temperate distributions with discrete support}, Proc. Amer. Math. Soc.
\textbf{149} (2021), 4431--4440.
\href{https://doi.org/10.1090/proc/15546}{doi:10.1090/proc/15546}.

\bibitem[Fav23]{Fav23}
S.~Yu.~Favorov, \emph{Temperate distributions with locally finite support and
spectrum on Euclidean spaces}, Israel J. Math. \textbf{255} (2023), 705--728.
\href{https://doi.org/10.1007/s11856-022-2450-z}{doi:10.1007/s11856-022-2450-z}.

\bibitem[Fav24a]{Fav24a}
S.~Yu.~Favorov, \emph{Almost periodic distributions and crystalline measures},
Mat. Stud. \textbf{61} (2024), no.~1, 97--108.
\href{https://doi.org/10.30970/ms.61.1.97-108}{doi:10.30970/ms.61.1.97-108}.

\bibitem[Fav24b]{Fav24b}
S.~Yu.~Favorov, \emph{A crystalline measure that is not a Fourier
quasicrystal}, Anal. Math. \textbf{50} (2024), no.~2, 455--462.
\href{https://doi.org/10.1007/s10476-024-00031-y}{doi:10.1007/s10476-024-00031-y}.

\bibitem[Gon23]{Gon23}
F.~Gon\c{c}alves, \emph{A classification of Fourier summation formulas and
crystalline measures}, preprint,
\href{https://arxiv.org/abs/2312.11185}{arXiv:2312.11185} (2023; v3, 2026).

\bibitem[GV25]{GV25}
F.~Gon\c{c}alves and G.~Vedana, \emph{A complete classification of Fourier
summation formulas on the real line}, preprint,
\href{https://arxiv.org/abs/2504.02741}{arXiv:2504.02741} (2025).

\bibitem[Gui59]{Gui59}
A.~P.~Guinand, \emph{Concordance and the harmonic analysis of sequences}, Acta
Math. \textbf{101} (1959), 235--271.
\href{https://doi.org/10.1007/BF02559556}{doi:10.1007/BF02559556}.

\bibitem[HW08]{HW08}
G.~H.~Hardy and E.~M.~Wright, \emph{An Introduction to the Theory of Numbers},
6th ed., revised by D.~R.~Heath-Brown and J.~H.~Silverman, Oxford University Press,
Oxford, 2008.

\bibitem[Har77]{Har77}
R.~Hartshorne, \emph{Algebraic Geometry}, Grad. Texts in Math. \textbf{52},
Springer, New York, 1977.
\href{https://doi.org/10.1007/978-1-4757-3849-0}{doi:10.1007/978-1-4757-3849-0}.

\bibitem[H\"or03]{Hor03}
L.~H\"ormander, \emph{The Analysis of Linear Partial Differential Operators I},
reprint of the second (1990) edition, Classics in Mathematics, Springer, Berlin,
2003.
\href{https://doi.org/10.1007/978-3-642-61497-2}{doi:10.1007/978-3-642-61497-2}.

\bibitem[KM58]{KM58}
J.-P.~Kahane and S.~Mandelbrojt, \emph{Sur l'équation fonctionnelle de Riemann et
la formule sommatoire de Poisson}, Ann. Sci. École Norm. Sup. (3) \textbf{75}
(1958), 57--80. \href{https://doi.org/10.24033/asens.1066}{doi:10.24033/asens.1066}.

\bibitem[Kol16]{Kol16}
M.~N.~Kolountzakis, \emph{Fourier pairs of discrete support with little
structure}, J. Fourier Anal. Appl. \textbf{22} (2016), no.~1, 1--5.
\href{https://doi.org/10.1007/s00041-015-9416-z}{doi:10.1007/s00041-015-9416-z}.

\bibitem[Kul21]{Kul21}
A.~Kulikov, \emph{Fourier interpolation and time-frequency localization}, J.
Fourier Anal. Appl. \textbf{27} (2021), Paper No.~58.
\href{https://doi.org/10.1007/s00041-021-09861-y}{doi:10.1007/s00041-021-09861-y}.

\bibitem[KNS25]{KNS25}
A.~Kulikov, F.~Nazarov and M.~Sodin, \emph{Fourier uniqueness and
non-uniqueness pairs}, J. Math. Phys. Anal. Geom. \textbf{21} (2025), no.~1,
84--130. \href{https://doi.org/10.15407/mag21.01.04}{doi:10.15407/mag21.01.04}.

\bibitem[KS20]{KS20}
P.~Kurasov and P.~Sarnak, \emph{Stable polynomials and crystalline measures},
J. Math. Phys. \textbf{61} (2020), no.~8, 083501.
\href{https://doi.org/10.1063/5.0012286}{doi:10.1063/5.0012286}.

\bibitem[Lac73]{Lac73}
H.~E.~Lacey, \emph{The Hamel dimension of any infinite dimensional separable
Banach space is $c$}, Amer. Math. Monthly \textbf{80} (1973), 298.
\href{https://doi.org/10.2307/2318458}{doi:10.2307/2318458}.

\bibitem[Lag00]{Lag00}
J.~C.~Lagarias, \emph{Mathematical quasicrystals and the problem of
diffraction}, in: Directions in Mathematical Quasicrystals (M.~Baake and
R.~V.~Moody, eds.), CRM Monogr. Ser. 13, Amer. Math. Soc., Providence, RI, 2000,
61--93. \href{https://doi.org/10.1090/crmm/013/03}{doi:10.1090/crmm/013/03}.

\bibitem[LO13]{LO13}
N.~Lev and A.~Olevskii, \emph{Measures with uniformly discrete support and
spectrum}, C. R. Math. Acad. Sci. Paris \textbf{351} (2013), 599--603.
\href{https://doi.org/10.1016/j.crma.2013.09.007}{doi:10.1016/j.crma.2013.09.007}.

\bibitem[LO15]{LO15}
N.~Lev and A.~Olevskii, \emph{Quasicrystals and Poisson's summation formula},
Invent. Math. \textbf{200} (2015), no.~2, 585--606.
\href{https://doi.org/10.1007/s00222-014-0542-z}{doi:10.1007/s00222-014-0542-z}.

\bibitem[LO16]{LO16}
N.~Lev and A.~Olevskii, \emph{Quasicrystals with discrete support and spectrum},
Rev. Mat. Iberoam. \textbf{32} (2016), no.~4, 1341--1352.
\href{https://doi.org/10.4171/RMI/920}{doi:10.4171/RMI/920}.

\bibitem[LO17]{LO17}
N.~Lev and A.~Olevskii, \emph{Fourier quasicrystals and discreteness of the
diffraction spectrum}, Adv. Math. \textbf{315} (2017), 1--26.
\href{https://doi.org/10.1016/j.aim.2017.05.015}{doi:10.1016/j.aim.2017.05.015}.

\bibitem[LR21a]{LR21a}
N.~Lev and G.~Reti, \emph{Poisson summation formulas involving the
sum-of-squares function}, Israel J. Math. \textbf{246} (2021), 403--421.
\href{https://doi.org/10.1007/s11856-021-2252-8}{doi:10.1007/s11856-021-2252-8}.

\bibitem[LR21b]{LR21b}
N.~Lev and G.~Reti, \emph{Crystalline temperate distributions with uniformly
discrete support and spectrum}, J. Funct. Anal. \textbf{281} (2021), no.~4,
Paper No.~109072.
\href{https://doi.org/10.1016/j.jfa.2021.109072}{doi:10.1016/j.jfa.2021.109072}.

\bibitem[Lys25]{Lys25}
T.~K.~Lysen, \emph{Critical and asymmetric Fourier uniqueness pairs}, preprint,
\href{https://arxiv.org/abs/2509.17600}{arXiv:2509.17600} (2025).

\bibitem[Mac45]{Mac45}
G.~W.~Mackey, \emph{On infinite-dimensional linear spaces}, Trans. Amer. Math.
Soc. \textbf{57} (1945), 155--207.
\href{https://doi.org/10.1090/S0002-9947-1945-0012204-1}{doi:10.1090/S0002-9947-1945-0012204-1}.

\bibitem[Mar26]{Mar26}
J.~Martin, \emph{A strongly tempered Meyer space of countably infinite Hamel
dimension}, Lean~4 formalization, GitHub repository (2026),
\url{https://github.com/balancedscorpion/countably-infinite-dimension-strong-meyer-spaces},
commit \texttt{4d3163a}.

\bibitem[MS26]{MS26}
J.~Martin and L.~Shen, \emph{A complete crystalline-measure space of countably
infinite Hamel dimension}, Lean~4 formalization, GitHub repository (2026),
\url{https://github.com/balancedscorpion/countably-infinite-dimension-meyer-spaces},
commit \texttt{0de6196}.

\bibitem[MRS26]{MRS26}
J.~Maz\'a\v{c}, C.~Richard and N.~Strungaru, \emph{On almost periodicity in
crystalline measures}, preprint,
\href{https://arxiv.org/abs/2605.23884}{arXiv:2605.23884} (2026).

\bibitem[MV92]{MV92}
R.~Meise and D.~Vogt, \emph{Einführung in die Funktionalanalysis}, Vieweg,
Braunschweig, 1992; English transl.: \emph{Introduction to Functional
Analysis}, Oxford Grad. Texts Math. 2, Clarendon Press, Oxford, 1997.

\bibitem[Mey16]{Mey16}
Y.~F.~Meyer, \emph{Measures with locally finite support and spectrum}, Proc.
Natl. Acad. Sci. USA \textbf{113} (2016), no.~12, 3152--3158.
\href{https://doi.org/10.1073/pnas.1600685113}{doi:10.1073/pnas.1600685113}.

\bibitem[Mey17a]{Mey17a}
Y.~Meyer, \emph{Measures with locally finite support and spectrum}, Rev. Mat.
Iberoam. \textbf{33} (2017), no.~3, 1025--1036.
\href{https://doi.org/10.4171/RMI/962}{doi:10.4171/RMI/962}.

\bibitem[Mey17b]{Mey17b}
Y.~Meyer, \emph{Guinand's measures are almost periodic distributions}, Bull.
Hellenic Math. Soc. \textbf{61} (2017), 11--20.

\bibitem[Mey21]{Mey21}
Y.~F.~Meyer, \emph{Crystalline measures and mean-periodic functions}, Trans. R.
Norw. Soc. Sci. Lett. \textbf{2021}, no.~2, 5--30.

\bibitem[Mey22]{Mey22}
Y.~Meyer, \emph{Mesures cristallines et applications [d'après P.~Kurasov,
N.~Lev, A.~Olevskii, P.~Sarnak et M.~Viazovska]}, Séminaire Bourbaki, exposé
no.~1194 (avril 2022), Astérisque 438 (2023).
\href{https://doi.org/10.24033/ast.1195}{doi:10.24033/ast.1195}.

\bibitem[Mey23]{Mey23}
Y.~Meyer, \emph{Multidimensional crystalline measures}, Trans. R. Norw. Soc. Sci.
Lett. \textbf{2023}, no.~1.

\bibitem[Mey23b]{Mey23b}
Y.~Meyer, \emph{Crystalline measures in two dimensions}, Publ. Mat. \textbf{67}
(2023), 469--480.
\href{https://doi.org/10.5565/publmat6712310}{doi:10.5565/publmat6712310}.

\bibitem[Mey23c]{Mey23c}
Y.~Meyer, \emph{Curved model sets and crystalline measures}, in: Theoretical
Physics, Wavelets, Analysis, Genomics, Appl. Numer. Harmon. Anal., Birkh\"auser,
Cham, 2023, 389--407.
\href{https://doi.org/10.1007/978-3-030-45847-8_17}{doi:10.1007/978-3-030-45847-8\_17}.

\bibitem[OU20a]{OU20a}
A.~Olevskii and A.~Ulanovskii, \emph{A simple crystalline measure}, preprint,
\href{https://arxiv.org/abs/2006.12037}{arXiv:2006.12037} (2020).

\bibitem[OU20b]{OU20b}
A.~Olevskii and A.~Ulanovskii, \emph{Fourier quasicrystals with unit masses},
C. R. Math. Acad. Sci. Paris \textbf{358} (2020), no.~11--12, 1207--1211.
\href{https://doi.org/10.5802/crmath.142}{doi:10.5802/crmath.142}.

\bibitem[Pal26a]{PalSSR}
Palomar record \texttt{PALOMAR-2026-08-25-000001}, version~1: J.~Martin and
L.~Shen, Lean formalization of the classification of crystalline measures on the
shifted square-root sets $\{\pm\sqrt{n+\theta}:n\ge0\}$ (theorems
\texttt{shiftedSquareRootClassification} and
\texttt{shiftedSquareRootDimensionFormula}), registered 25 August 2026,
\url{https://palomar-registry.org/entry?id=PALOMAR-2026-08-25-000001&version=1}.

\bibitem[Pal26b]{Pal26}
Palomar record \texttt{PALOMAR-2026-09-30-000036}, version~1, of the formal
development \cite{MS26} (theorem \texttt{exhaustiveCardinalClaim}), submitted
30 September 2026,
\url{https://palomar-registry.org/entry?id=PALOMAR-2026-09-30-000036&version=1}.

\bibitem[Pal26c]{PalStr}
Palomar record \texttt{PALOMAR-2026-10-08-000002}, version~1, of the formal
development \cite{Mar26} (theorem \texttt{strongCardinalClaim}), registered
8 October 2026,
\url{https://palomar-registry.org/entry?id=PALOMAR-2026-10-08-000002&version=1}.

\bibitem[RV19]{RV19}
D.~Radchenko and M.~Viazovska, \emph{Fourier interpolation on the real line},
Publ. Math. Inst. Hautes Études Sci. \textbf{129} (2019), 51--81.
\href{https://doi.org/10.1007/s10240-018-0101-z}{doi:10.1007/s10240-018-0101-z}.

\bibitem[RS22]{RS22}
J.~P.~G.~Ramos and M.~Sousa, \emph{Fourier uniqueness pairs of powers of
integers}, J. Eur. Math. Soc. \textbf{24} (2022), no.~12, 4327--4351.
\href{https://doi.org/10.4171/JEMS/1194}{doi:10.4171/JEMS/1194}.

\bibitem[RS23]{RS23}
J.~P.~G.~Ramos and M.~Sousa, \emph{Perturbed interpolation formulae and
applications}, Anal. PDE \textbf{16} (2023), no.~10, 2327--2384.
\href{https://doi.org/10.2140/apde.2023.16.2327}{doi:10.2140/apde.2023.16.2327}.

\bibitem[RSt22]{RSt22}
J.~P.~G.~Ramos and M.~Stoller, \emph{Perturbed Fourier uniqueness and
interpolation results in higher dimensions}, J. Funct. Anal. \textbf{282} (2022),
Paper No.~109448.
\href{https://doi.org/10.1016/j.jfa.2022.109448}{doi:10.1016/j.jfa.2022.109448}.

\bibitem[RS80]{RS80}
M.~Reed and B.~Simon, \emph{Methods of Modern Mathematical Physics I: Functional
Analysis}, 2nd ed., Academic Press, New York, 1980.

\bibitem[RiS17]{RiS17}
C.~Richard and N.~Strungaru, \emph{Pure point diffraction and Poisson
summation}, Ann. Henri Poincaré \textbf{18} (2017), no.~12, 3903--3931.
\href{https://doi.org/10.1007/s00023-017-0620-z}{doi:10.1007/s00023-017-0620-z}.

\bibitem[Sim71]{Sim71}
B.~Simon, \emph{Distributions and their Hermite expansions}, J. Math. Phys.
\textbf{12} (1971), 140--148.
\href{https://doi.org/10.1063/1.1665472}{doi:10.1063/1.1665472}.

\bibitem[Sto21]{Sto21}
M.~Stoller, \emph{Fourier interpolation from spheres}, Trans. Amer. Math. Soc.
\textbf{374} (2021), 8045--8079.
\href{https://doi.org/10.1090/tran/8440}{doi:10.1090/tran/8440}.

\bibitem[SZ26]{SZ26}
O.~Szehr and R.~Zarouf, \emph{Projected inner-function dynamics and crystalline
measures of Meyer--Blaschke type}, preprint,
\href{https://arxiv.org/abs/2607.19026}{arXiv:2607.19026} (2026).

\bibitem[Tse26]{Tse26}
A.~Tselishchev, \emph{A new example of crystalline-type measure with unit masses
and an application to tiling of the real line by translates of a function},
preprint, \href{https://arxiv.org/abs/2608.09354}{arXiv:2608.09354} (2026).

\bibitem[Via18]{Via18}
M.~Viazovska, \emph{Sharp sphere packings}, in: Proceedings of the
International Congress of Mathematicians (Rio de Janeiro, 2018), Vol.~II,
World Sci. Publ., Hackensack, NJ, 2018, 455--466.
\href{https://doi.org/10.1142/9789813272880_0063}{doi:10.1142/9789813272880\_0063}.

\bibitem[Via23]{Via23}
M.~Viazovska, \emph{On discrete Fourier uniqueness sets in Euclidean space}, in:
Proceedings of the International Congress of Mathematicians 2022, Vol.~1, EMS
Press, Berlin, 2023, 270--283.
\href{https://doi.org/10.4171/icm2022/207}{doi:10.4171/icm2022/207}.

\end{thebibliography}
